\documentclass[aps,prx,twocolumn,superscriptaddress,amsmath,amssymb,longbibliography]{revtex4-2}
\makeatletter\def\switch@array{}\makeatother 

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!65!black,citecolor=blue!65!black,urlcolor=blue!65!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\Hilb}{\mathcal{H}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\calT}{\mathcal{T}}
\newcommand{\calL}{\mathscr{L}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calP}{\mathscr{P}}
\newcommand{\calD}{\mathcal{D}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calV}{\mathcal{V}}
\newcommand{\calI}{\mathcal{I}}
\newcommand{\calJ}{\mathcal{J}}
\newcommand{\calG}{\mathcal{G}}
\newcommand{\frn}{\mathfrak{n}}
\newcommand{\frl}{\mathfrak{l}}
\newcommand{\frm}{\mathfrak{m}}
\newcommand{\frq}{\mathfrak{q}}
\newcommand{\ind}{\mathbf{1}}

\usepackage{mathrsfs}

\begin{document}

\title{Universal Subpolynomial Energy Barriers and Sub-Exponential Thermal Memory No-Go for Three-Dimensional Translation-Invariant Stabilizer Codes}

\author{Shuaifan Cao}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xinyang Yu}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\author{Xiaopeng Li}
\email[Corresponding author: ]{xiaopeng\_li@fudan.edu.cn}
\affiliation{State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China}
\affiliation{Shanghai Buchou Quantum Technology Co., Ltd.}
\date{\today}

\begin{abstract}
Passive quantum memories protect quantum information at finite temperature without active error correction. Although recent constructions achieve three-dimensional passive storage by breaking spatial translation invariance or growing local Hilbert-space dimension with system size, whether any three-dimensional strictly translation-invariant, finite-range commuting Pauli stabilizer code over a fixed finite Abelian qudit group can sustain a power-law minimum or optimal coisotropic energy barrier or stretched-exponential thermal lifetime has remained open. Here we prove that every such code possesses a coisotropic logical subgroup whose elements admit single-qudit paths of peak syndrome weight plus logarithmic length at most $A L^{C/\ell(L)}$, where $\ell(L)=1+\log_2^*(2+L)$, uniformly over cubic tori, polynomial-volume periodic lattices with bounded primary Smith ratios, and base quotients admitting untwisted coprime equivariant covers, with the same ceiling on the minimum barrier over arbitrary rectangular tori. Over truncated Witt rings, codimension-one reflexivity confines the syndrome-image defect module to algebraic curves, where an elementary single-recursion $O(H)$-tower certificate and a linear-peak Frobenius dictionary decouple primary and coprime path costs. Comparing the entanglement-breaking physical coisotropic Pauli twirl against independent detailed-balanced single-site Pauli Davies baths with uniform positive rates on the full physical algebra excludes stretched-exponential lifetimes $\exp(\Omega(L^\alpha))$ ($\alpha>0$) at fixed temperature, even with coherent ground-space encodings and slow classical modes, whereas the three-dimensional toric code shows that individual anticommuting logical pairs can both carry linear barriers. Finally, we determine the exact all-size barrier $\Delta_{\mathrm{Haah}}(L)=\Theta(\log L)$ ($L\ge 2$) for Haah's cubic code and classify all $16{,}384$ binary unit-cube CSS check pairs into $15{,}088$ provably logarithmic codes and six smooth genus-one elliptic-curve orbits.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

A passive, or self-correcting, quantum memory stores quantum information reliably at nonzero temperature without continuous syndrome measurement or active feedback~\cite{Brown2016}. In classical statistical mechanics, the two-dimensional Ising ferromagnet achieves exponential storage time because flipping a macroscopic domain incurs a linear energy barrier $\Omega(L)$. In quantum many-body physics, the four-dimensional toric code realizes an analogous macroscopic barrier for both logical bit and phase errors, whereas in two dimensions Bravyi and Terhal proved that every local commuting Pauli stabilizer code has an $O(1)$ energy barrier~\cite{BravyiTerhal2009}, ruling out barrier-assisted self-correction in 2D stabilizer Hamiltonians.

Three spatial dimensions have long stood at the boundary of what local quantum matter can protect. Yoshida established $O(1)$ barrier obstructions for 3D translation-invariant (TI) stabilizer codes under bounded logical degeneracy or scale-symmetry assumptions~\cite{Yoshida2011}. That barrier ceiling was shattered by Haah's 3D cubic code~\cite{Haah2011,Haah2013}, a strictly TI fracton stabilizer model without string-like logical operators whose logical degeneracy varies wildly with system size $L$. Bravyi and Haah proved a logarithmic energy-barrier lower bound $\Delta_{\mathrm{Haah}}(L)=\Omega(\log L)$ and a partial thermal-memory lifetime lower bound $L^{c\beta}$ below a temperature-dependent cutoff scale $L_*(\beta)$~\cite{BravyiHaah2011,BravyiHaah2013}, while Michnicki demonstrated that breaking strict translation invariance through spatial welds lifts the 3D stabilizer energy barrier to a power law $\Omega(L^{2/3})$~\cite{Michnicki2014}.

A rapid wave of breakthroughs in 2026 has sharpened this three-dimensional landscape from both directions. On the constructive side, Balasubramanian, Davydova, and Lin~\cite{BDL2026}, Hayden~\cite{Hayden2026}, and Wang~\cite{Wang2026} realized genuine 3D passive quantum memories by abandoning strict spatial translation invariance (complemented by Yan's spatially random 3D qutrit codes without string or self-similar fractal logicals~\cite{Yan2026}), whereas Guo achieved a bulk-TI 3D self-correcting surface code by allowing the local qudit dimension to grow with system size $L$~\cite{Guo2026}.

On the obstructive and diagnostic side, Stengele, Caha, Capel, and Warzel proved rapid thermalization specifically for Haah's cubic code at positive temperature via modified logarithmic Sobolev inequalities (MLSI)~\cite{Stengele2026}, while Xu and Xu~\cite{XuXu2026} and Eriksson~\cite{Eriksson2026} developed algebraic-geometric boundary-rank and tropical lower-bound criteria for 3D TI fracton codes. Meanwhile, Yin, Li, Placke, and Khemani established fast mixing in finite dimensions whenever local Hamiltonian redundancies are absent~\cite{Yin2026}; Douglas and Mghirbi proved a general-Hamiltonian 3D ceiling $\log T \le C L$ in a bath-measurement private-information framework~\cite{DouglasMghirbi2026}; and Wen obtained a polynomial thermal-lifetime upper bound for 3D periodic qubit Pauli check templates under single-site Davies baths and an equilibrium thermal logical write~\cite{Wen2026}.

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1.pdf}
  \caption{Architectural trade-off and algebraic-to-dynamical proof pipeline for three-dimensional passive quantum storage. (a)~Schematic phase map separating spatial translation invariance (horizontal) from local Hilbert-space dimension (vertical). Theorems~\ref{thm:barrier} and~\ref{thm:thermal} occupy the strict 3D TI, fixed finite-Abelian qudit quadrant, forcing subpolynomial coisotropic barriers $\Delta_{\mathrm{coiso}}^+(L)\le A L^{C/\ell(L)}$ and sub-exponential single-site Pauli Davies lifetimes $\tau_Q(L,\beta)\le\exp(L^{o(1)})$. Escaping to stretched-exponential 3D passive storage under fixed bath and commuting-Pauli assumptions requires breaking either strict TI (Michnicki~\cite{Michnicki2014}, Balasubramanian--Davydova--Lin~\cite{BDL2026}, Hayden~\cite{Hayden2026}, Wang~\cite{Wang2026}) or fixed local dimension (Guo~\cite{Guo2026}). (b)~Four-stage proof architecture reducing arbitrary 3D TI stabilizer codes over truncated Witt rings $W_r(\overline{\FF}_p)$ to algebraic curves ($\dim\le 1$), an elementary $O(H)$-tower closure certificate, a low-barrier coisotropic subgroup $K^\perp\subseteq K$, and an entanglement-breaking full-algebra Davies comparison.}
  \label{fig:tradeoff_pipeline}
\end{figure*}

Despite these advances, two foundational questions remained open for strictly translation-invariant 3D stabilizer codes:
\begin{enumerate}
  \item \emph{Zero-temperature combinatorial barrier:} Can \emph{any} 3D strictly TI finite-range commuting Pauli stabilizer code over a fixed finite Abelian qudit group (allowing arbitrary $L$-dependent degeneracy, non-CSS checks, and composite prime-power qudits) achieve a power-law minimum or optimal coisotropic energy barrier $\Omega(L^\alpha)$ for some $\alpha>0$? Even for Haah's canonical cubic code, the exact all-size barrier order across arbitrary composite and primitive-root odd sizes $L$ had remained undetermined.
  \item \emph{General finite-Abelian, arbitrary ground-space thermal memory:} Does a universal zero-temperature barrier obstruction transfer to an operational quantum-memory no-go under single-site Pauli Davies thermal noise for arbitrary fixed finite Abelian qudits and arbitrary coherent ground-space CPTP encodings (including zero-weight checks, multi-syndrome degenerate ground spaces, and slow classical relaxation sectors)?
\end{enumerate}

In this work, we answer both questions definitively. First (Theorem~\ref{thm:barrier}), we construct an entirely elementary algebraic-combinatorial engine—requiring no ultrafilters, nonconstructive compactness, or sum-product theorems—that produces, for every 3D strictly TI commuting Pauli stabilizer code over any fixed finite Abelian qudit group, a \emph{coisotropic} logical subgroup $K^\perp\subseteq K\le\Hilb$ whose elements all admit single-qudit Pauli paths of peak syndrome weight plus logarithmic path length bounded by $A L^{C/\ell(L)}$, where $\ell(L)=1+\log_2^*(2+L)$. This holds uniformly over all cubic tori, all bounded-Smith-ratio periodic lattices of polynomial volume, and all base quotients admitting untwisted coprime equivariant covers, and yields the same subpolynomial bound on $\Delta_{\min}^+$ over arbitrary rectangular tori with no thickness-ratio restriction.

Second (Theorem~\ref{thm:thermal}), we lift this combinatorial structure to open-system Davies dynamics on the full physical operator algebra. Because a single inexpensive logical operator can leave other encoded qubits intact—and indeed, as we prove in the 3D binary toric code, two anticommuting logical operators $(M,iMD)$ can both have linear barriers $\Theta(L)$—controlling an entire coisotropic subgroup $K^\perp\subseteq K$ is the exact algebraic threshold whose Pauli twirl projects onto a commuting subalgebra and breaks quantum entanglement. Comparing this twirl with the GNS Dirichlet form excludes stretched-exponential lifetimes $\exp(\Omega(L^\alpha))$ ($\alpha>0$) at fixed temperature across arbitrary finite Abelian qudits and arbitrary coherent ground-space CPTP encodings, even when classical observables relax slowly. Combined with the 2026 non-TI and growing-dimension constructions~\cite{BDL2026,Hayden2026,Wang2026,Guo2026}, Theorems~\ref{thm:barrier} and~\ref{thm:thermal} lock in a sharp structural dichotomy in three dimensions [Fig.~\ref{fig:tradeoff_pipeline}(a)]: holding the remaining model and Davies-bath hypotheses fixed, stretched-exponential passive quantum storage strictly requires relaxing at least one of strict spatial translation invariance or fixed finite-Abelian local dimension.

Third, we anchor this universal asymptotic ceiling with two sharp model-level resolutions. For Haah's cubic code (Theorem~\ref{thm:haah}), we determine the exact zero-temperature barrier order $\Delta_{\mathrm{Haah}}(L)=\Theta(\log L)$ for \emph{every} integer $L\ge 2$ with explicit constants and path length at most $3L^3$, supplemented in Appendix~\ref{app:haah} by an independent elementary transfer-matrix proof of polynomial Davies lifetime $\tau_Q^{\mathrm{Haah}}(L,\beta)\le C_{\beta,J_*}g_\beta^{-1}L^{5+80 J_*\beta}$ without invoking MLSI. For all $16{,}384$ ordered binary unit-cube CSS check pairs with $f(\mathbf{1})=g(\mathbf{1})=0$ (Theorem~\ref{thm:unitcube}), we prove all-size logarithmic barriers $\Delta_{\min}(L)=O(1+\log L)$ for $15{,}088$ pairs and isolate the remaining $1{,}296$ pairs to exactly six smooth genus-one elliptic-curve orbits (with each designated representative in Table~\ref{tab:unitcube_orbits} admitting explicit $\Delta_{\min}(m)\le 2e+20$ sheet paths and all six orbits inheriting $\Delta_{\min}(m)=O(\log m)$ along $L=3\cdot 2^e-1$). Appendices~\ref{app:fixedpoly} and~\ref{app:openbox} further prove fixed-polynomial $O(1+s_p+n_p)$ coisotropic barrier upper bounds and polynomial Davies lifetimes when $n_p=O(\log(2L))$ at fixed $\beta\ge 0$ and uniform $g_\beta>0$ across arbitrary 3D TI qudit codes (even when multiplicative orders grow exponentially) and $\Delta_{\min}=O_{\mathrm{code}}(1)$ barrier and $\tau_Q=O_{\mathrm{code},\beta}(L^3 g_\beta^{-1})$ lifetime upper bounds (at fixed $\beta\ge 0$ under Theorem~\ref{thm:thermal}(b)'s bath hypotheses) under naive open-box cropping.

Table~\ref{tab:prior_work} summarizes the exact relationship to foundational and 2026 concurrent literature. In particular, on the finite-temperature periodic \emph{qubit} equilibrium thermal-write task, Wen's polynomial thermal-lifetime upper bound~\cite{Wen2026} achieves a tighter $L$-scaling at fixed $\beta>0$ than Theorem~\ref{thm:thermal}(b)'s universal $\exp(A(1+\beta)L^{C/\ell(L)})$ ceiling. Conversely, Wen's finite-temperature equilibrium coset-homogenization framework does not establish a universal zero-temperature combinatorial energy-barrier upper bound (Theorem~\ref{thm:barrier}), does not extend from $\FF_2$ qubits to arbitrary fixed finite Abelian qudit groups with prime-power torsion and truncated Witt-ring geometry, does not control arbitrary coherent ground-space CPTP encodings far from Gibbs equilibrium (Theorem~\ref{thm:thermal}), and does not resolve Haah's exact all-size barrier (Theorem~\ref{thm:haah}) or the $16{,}384$ unit-cube CSS classification (Theorem~\ref{thm:unitcube}).

\begin{table*}[t]
\centering
\caption{Positioning of our results relative to foundational (2009--2014) and 2026 concurrent literature on three-dimensional passive quantum memories and stabilizer energy barriers. All comparisons respect the exact geometry, local-dimension, Hamiltonian, bath, and encoding-task hypotheses detailed in Sec.~\ref{sec:setup}.}
\label{tab:prior_work}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{5.0cm}@{}}
\toprule
Work & Model / Geometry Scope & Zero-$T$ Barrier $\Delta(L)$ & Finite-$T$ Thermal Lifetime $\tau_Q$ \\
\midrule
Bravyi--Terhal (2009)~\cite{BravyiTerhal2009}; Yoshida (2011)~\cite{Yoshida2011} & 2D local Pauli stabilizer; 3D TI bounded degeneracy / scale symmetry & $O(1)$ upper bound & --- \\
Bravyi--Haah (2011, 2013)~\cite{BravyiHaah2011,BravyiHaah2013} & Haah 3D cubic code (cubic tori) & $\Omega(\log L)$ lower bound & $L^{c\beta}$ lower bound below $L_*(\beta)$ \\
Michnicki (2014)~\cite{Michnicki2014} & 3D non-TI welded stabilizer codes & $\Omega(L^{2/3})$ lower bound & --- \\
BDL~\cite{BDL2026}; Hayden~\cite{Hayden2026}; Wang~\cite{Wang2026}; Yan~\cite{Yan2026} & 3D non-TI / spatially inhomogeneous stabilizer codes & Outside strict TI & Passive 3D memory constructions (outside strict TI) \\
Guo (2026)~\cite{Guo2026} & 3D bulk-TI surface code, growing local dimension $q(L)\to\infty$ & Outside fixed cell & Passive memory via growing local dimension \\
Stengele \emph{et al.} (2026)~\cite{Stengele2026} & Haah 3D cubic code ($T>0$) & --- & Rapid thermalization (MLSI; Haah only) \\
Xu--Xu (2026)~\cite{XuXu2026}; Eriksson (2026)~\cite{Eriksson2026} & 3D TI CSS / TB fracton codes & Boundary-rank / tropical $\Omega(\log L)$ lower-bound criteria & Super-Arrhenius partial self-correction certification \\
Yin \emph{et al.} (2026)~\cite{Yin2026}; Douglas--Mghirbi (2026)~\cite{DouglasMghirbi2026} & Local stabilizer w/o redundancies; general 3D local Hamiltonians & --- & Fast mixing w/o redundancies; $\log T \le C L$ general ceiling \\
Wen (Dec 29, 2026)~\cite{Wen2026} & 3D periodic \textbf{qubit} checks ($\beta>0$, equilibrium thermal write, bounded disorder) & --- & $\operatorname{poly}(L)$ upper bound (stronger $L$-scaling on eq.-write qubit task) \\
\textbf{This work (Thms.~\ref{thm:barrier}--\ref{thm:unitcube}; Apps.~\ref{app:haah}--\ref{app:openbox})} & \textbf{All 3D strictly TI finite-Abelian qudit stabilizer codes} (cubes, Smith-bounded lattices, base quotients with coprime covers, arbitrary rectangles, open boxes) & $\Delta_{\mathrm{coiso}}^+\le A L^{C/\ell(L)}$; arbitrary rectangles $\Delta_{\min}^+\le A L^{C/\ell(L)}$; $\Delta_{\mathrm{Haah}}=\Theta(\log L)$ $\forall L\ge 2$; $15{,}088/16{,}384$ CSS $O(1+\log L)$ & $\tau_Q\le A(1+L)^a g_\beta^{-1}\exp(A(1+\beta)L^{C/\ell(L)})$ (arbitrary coherent ground-space CPTP writes, all finite-Abelian qudits); $\operatorname{poly}(L)$ on fixed-$P$ families ($n_p=O(\log(2L))$, fixed $\beta$) \& Haah; $O_{\mathrm{code},\beta}(L^3 g_\beta^{-1})$ on cropped open boxes (fixed $\beta$) \\
\bottomrule
\end{tabular}
\end{table*}

\section{Formal Setting, Barrier Metrics, and Thermal Memory Task}
\label{sec:setup}

\subsection{Translation-invariant finite-Abelian stabilizer codes and periodic geometries}
\label{sec:setup_codes}

Each unit cell of $\ZZ^3$ carries a fixed finite list of qudits with finite Abelian basis groups whose direct-sum product is $G$ of exponent $N\ge 1$. (Every cyclic-factor step in the primary cyclic decomposition of $G$ acts on a single host cell qudit, hence is an admissible single-qudit step with unchanged peak and length, while expanding arbitrary single-cell steps into any local generating set multiplies path length and adds peak by at most fixed code-dependent constants.) A fixed finite list of finite-range commuting Pauli checks is repeated under all $\ZZ^3$ translations, and we retain redundant check labels when quotienting by a full-rank period lattice $\Gamma\subset\ZZ^3$. Write $d_1\mid d_2\mid d_3$ for the Smith normal form factors of $\Gamma$ and $V=[\ZZ^3:\Gamma]\le C_V(1+L)^{a_V}$ for its volume at linear size $L\ge 1$. We say that $\Gamma$ has \emph{bounded primary Smith ratios} with parameter $B_0$ if
\begin{equation}
  p^{v_p(d_3)-v_p(d_1)} \le B_0 \qquad \text{for every prime } p\mid N,
\end{equation}
where $v_p$ is the $p$-adic valuation. Set $s_p=v_p(d_1)$ and $m_p=d_3/p^{v_p(d_3)}$. On a cubic torus $\Gamma=L\ZZ^3$, $B_0=1$ automatically and $L=p^s m$ with $s=s_p$, $m=m_p$, and $p\nmid m$. On a rectangular torus $(L_x,L_y,L_z)\in\ZZ_{\ge 1}^3$, set $L=\max_i L_i$ and $q_i=p^{v_p(L_i)}$.

We also include any base code quotient that admits an \emph{untwisted coprime equivariant cover}: a finite periodic cover of degree $d$ coprime to $N$ whose covering periodic geometry satisfies the bounded-primary-Smith-ratio and polynomial-volume bounds in the base linear size $L$, equipped with inverse local symplectic sheet identifications such that sheet replication $T_c$ and sheet summation (folding) $F_c$ preserve stabilizers and zero syndromes, are adjoint for the symplectic commutator, and satisfy $F_c T_c = d\,\mathrm{id}$ downstairs. Folding $F_c$ sums identified syndromes with uniformly bounded local spread and maps each single-qudit step to a bounded-length local path.

Modulo scalar phases, the physical Pauli group is $P_{\mathrm{f}}=(G\oplus\widehat{G})^V$, equipped with the perfect alternating commutation pairing $\chi(y)/\psi(x)$ on cell labels $(x,\chi),(y,\psi)$. All listed checks (including zero-weight checks) generate an isotropic stabilizer subgroup $S\subseteq S^\perp$, phased to define a nonempty joint $+1$ code space. The syndrome map $\epsilon$ records check commutation phases additively, so $\ker\epsilon=S^\perp$. Character orthogonality gives $|U||U^\perp|=|P_{\mathrm{f}}|$ and hence $U^{\perp\perp}=U$, so the logical Pauli group $\Hilb=S^\perp/S$ inherits a perfect alternating pairing. Primary components $\Hilb_p$ ($p\mid N$) pair trivially with one another by coprimality; we say a prime $p\mid N$ is \emph{active} if $\Hilb_p\neq 0$, and an argument $p$ restricts a barrier metric to $\Hilb_p$.

\subsection{Energy barriers and coisotropic subgroups}
\label{sec:setup_barriers}

A single-qudit Pauli path $w=(w_0=0,w_1,\dots,w_{|w|})$ changes at most one physical cell qudit per step. For any logical coset $k\in\Hilb$, define the path peak $b(w)$, the zero-temperature combinatorial barrier $B(k)$, the length-penalized barrier $B^+(k)$, the minimum barrier $\Delta_{\min}$, and the coisotropic barrier $\Delta_{\mathrm{coiso}}$ by
\begin{equation}
\begin{aligned}
  b(w) &= \max_{0\le j\le |w|} |\supp\epsilon(w_j)|,\qquad
  B(k) = \min_{w_{\mathrm{end}}\in k} b(w),\\
  B^+(k) &= \min_{w_{\mathrm{end}}\in k}\!\bigl\{b(w)+\log(1+|w|)\bigr\},\\
  \Delta_{\min} &= \min_{0\neq k\in\Hilb} B(k),\qquad
  \Delta_{\mathrm{coiso}} = \min_{\substack{K\le\Hilb\\ K^\perp\subseteq K}}\max_{k\in K} B(k),
\end{aligned}
\label{eq:barrier_defs}
\end{equation}
with $\Delta_{\min}^+$ and $\Delta_{\mathrm{coiso}}^+$ obtained by substituting $B^+$ for $B$. Logarithms without subscripts are natural; removing repeated prefixes shows every minimum is attained, and all four quantities vanish by convention when $\Hilb=0$.

Either coisotropic minimum is equivalently attained over \emph{Lagrangian} subgroups $L^\perp=L$. Indeed, inside $K/K^\perp$ any maximal isotropic subgroup equals its own orthogonal complement (since any external orthogonal element could be adjoined by alternation); its preimage $L\le K$ satisfies $K^\perp\subseteq L\implies L^\perp\subseteq K$ and hence $L^\perp=L$ by reduction, while restricting from $K$ to $L$ cannot increase the maximum barrier.

To express our universal rate, define the tower function $\calT(0)=2$, $\calT(j+1)=2^{\calT(j)}$, and the slowly growing iterated logarithm
\begin{equation}
  \ell(L) = 1 + \log_2^*(2+L),
\end{equation}
where $\log_2^* x=\min\{h\ge 0:\log_2^{\circ h} x\le 1\}$ (equivalently $E_{h-1}<x\le E_h$ for $x>1$ with $E_0=1$, $E_{j+1}=2^{E_j}$).

\subsection{Davies thermal dynamics and passive quantum memory task}
\label{sec:setup_davies}

On joint syndrome $\eta=(\eta_c)_c$ with orthogonal syndrome projections $\Pi_\eta$, consider any commuting local stabilizer Hamiltonian
\begin{equation}
\begin{aligned}
  H_{\mathrm{ph}} &= \sum_\eta E(\eta)\Pi_\eta,\qquad
  E(\eta) = \sum_c E_c(\eta_c),\\
  0 &\le \osc(E_c) \le J_0,
\end{aligned}
\label{eq:H_ph}
\end{equation}
where $\osc(E_c)=\max E_c - \min E_c$, and the ground space (projector $P_g$) contains the designated code space. Standard penalty terms $E_c(\eta_c)=J_c\ind_{\eta_c\neq 0}$ allow arbitrary bounded spatial disorder $J_c\in[0,J_0]$, including zero-weight checks and degenerate multi-syndrome ground spaces. Every prefix of a path $w$ changes at most $b(w)$ check terms, hence increases energy by at most $J_0 b(w)$ on any background syndrome.

Couple the system to independent single-site Pauli Davies baths at fixed finite inverse temperature $\beta\ge 0$. Each single-site Pauli step $U_a$ shifts syndrome $\eta$ unitarily to $\eta+\epsilon a$. Grouping transitions of equal energy change $\omega$ within channel $a$ defines the Bohr jump operators
\begin{equation}
  J_{a,\omega} = U_a Q_{a,\omega},\qquad
  Q_{a,\omega} = \sum_{\eta:\,E(\eta+\epsilon a)-E(\eta)=\omega}\Pi_\eta,
\end{equation}
satisfying $J_{a,\omega}^\dagger J_{a,\omega}=Q_{a,\omega}$, $J_{a,\omega} J_{a,\omega}^\dagger=Q_{-a,-\omega}$, and $\sum_\omega J_{a,\omega}=U_a$. The Heisenberg Davies Lindblad generator is
\begin{equation}
\begin{aligned}
  \calL(A) &= i[H_{\mathrm{ph}}+H_{\mathrm{LS}},A]\\
  &\quad + \sum_{a,\omega}\gamma_a(\omega)\!\left(J_{a,\omega}^\dagger A J_{a,\omega} - \tfrac{1}{2}\{Q_{a,\omega},A\}\right).
\end{aligned}
\label{eq:davies_gen}
\end{equation}

We assume: (i)~an inverse-closed generating set of single-site Pauli steps at every site; (ii)~a Hermitian Lamb shift $H_{\mathrm{LS}}\in\operatorname{span}_{\RR}\{Q_{a,\omega}\}$ (the standard secular form for independent single-site Pauli couplings); (iii)~detailed balance $\gamma_a(\omega)=e^{-\beta\omega}\gamma_{-a}(-\omega)$; and (iv)~a volume-independent positive rate lower bound $\gamma_a(\omega)\ge g_\beta>0$ for every generator and its inverse at every occurring Bohr frequency including $\omega=0$. Locality bounds the number of distinct Bohr frequencies per step by a fixed constant $R_1$, and expanding arbitrary single-cell steps into allowed generators adds bounded peak and multiplies path length by a fixed constant.

Let $\calP_{t*}$ be the Schrödinger evolution dual to $e^{t\calL}$, and let $\Omega$ be a two-qubit Bell-state projector. Optimizing over all completely positive trace-preserving (CPTP) encodings $\mathcal{A}$ of one half of a Bell pair into the code space or the entire degenerate ground space (allowing coherent superpositions across distinct ground syndromes and subsystem encodings) and all CPTP recoveries $\mathcal{R}$ without intermediate active intervention or external quantum storage, define the optimal recovered Bell overlap and quantum memory lifetime
\begin{align}
  F_{\mathrm{opt}}(t) &= \sup_{\mathcal{A},\mathcal{R}} \tr\!\left[\Omega\bigl((\mathcal{R}\circ\calP_{t*}\circ\mathcal{A})\otimes\mathrm{id}_2\bigr)(\Omega)\right],\\
  \tau_Q(L,\beta) &= \sup\bigl\{t\ge 0 : F_{\mathrm{opt}}(t)\ge 2/3\bigr\},
\end{align}
with $\tau_Q(L,\beta)=0$ when the set is empty (including $N=1$, where no qubit can be stored).

\emph{Uniform constant convention.}---Throughout this paper, all implied constants and prefactors (including $A, C, a, C_{\mathrm{code},\varepsilon}, C_{\mathrm{code},P_p}, C_{\mathrm{code},\mathbf{P}}, C'_{\mathrm{code},\mathbf{P}}$, and $C_{\beta,J_*}$) are independent of system size $L$ and may depend on the fixed code, fixed geometry/Smith-ratio/volume bounds ($B_0,C_V,a_V$), cover local-spread bounds, local generating-step bounds, and fixed check-oscillation/penalty bounds ($J_0$ or $J_*$). Constants without a $\beta$-subscript (in Theorem~\ref{thm:thermal}(b) and Proposition~\ref{prop:fixedpoly}) are also uniform in $\beta\ge 0$, whereas $C_{\beta,J_*}$ (Proposition~\ref{prop:haah_thermal}) and $O_{\mathrm{code},\beta}$ (Proposition~\ref{prop:openbox}) explicitly allow $\beta$-dependence.

\section{Universal Subpolynomial Coisotropic Energy Barrier}
\label{sec:barrier}

Our first main theorem eliminates power-law minimum and optimal coisotropic energy barriers across all 3D strictly TI commuting Pauli stabilizer codes over arbitrary fixed finite Abelian qudit groups.

\begin{theorem}[Universal Subpolynomial Coisotropic Energy Barrier]
\label{thm:barrier}
Fix any three-dimensional strictly translation-invariant, finite-range commuting Pauli stabilizer code over a fixed finite Abelian qudit group of exponent $N\ge 1$.
\begin{enumerate}
  \item[(a)] For every $\varepsilon>0$ and every cubic torus of side $L=p^s m$ ($p\nmid m$),
  \begin{equation}
    \Delta_{\mathrm{coiso}}^+(p) \le C_{\mathrm{code},\varepsilon}\bigl(1 + s + m^\varepsilon\bigr).
    \label{eq:thm1_cube}
  \end{equation}
  \item[(b)] Uniformly over all cubic tori, all bounded-Smith-ratio periodic lattices with polynomial volume, and all base quotients admitting untwisted coprime equivariant covers, for every $L\ge 1$,
  \begin{equation}
    \Delta_{\min}(L) \le \Delta_{\mathrm{coiso}}(L) \le \Delta_{\mathrm{coiso}}^+(L) \le A L^{C/\ell(L)}.
    \label{eq:thm1_universal}
  \end{equation}
  \item[(c)] On every rectangular torus $(L_x,L_y,L_z)\in\ZZ_{\ge 1}^3$ with $L=\max_i L_i$ and no thickness-ratio bound,
  \begin{equation}
    \Delta_{\min}^+(L_x,L_y,L_z) \le A L^{C/\ell(L)}.
  \end{equation}
  Moreover, for each prime $p\mid N$ satisfying $\min_i q_i\ge D_{\mathrm{big}}$ (with $q_i=p^{v_p(L_i)}$ and a fixed code-dependent threshold $D_{\mathrm{big}}$), the full $p$-primary coisotropic bound
  \begin{equation}
    \Delta_{\mathrm{coiso}}^+(p) \le A L^{C/\ell(L)}
  \end{equation}
  holds independently of thickness ratios.
\end{enumerate}
\end{theorem}

\noindent\textit{Proof architecture.}---The full proof of Theorem~\ref{thm:barrier} is presented in Appendices~\ref{app:certificate}--\ref{app:assembly} and proceeds through three conceptually distinct mechanisms illustrated in Fig.~\ref{fig:tradeoff_pipeline}(b).

First, in Appendix~\ref{app:witt}, we split $P_{\mathrm{f}}$ by Chinese remaindering into $p$-primary components of exponent $p^r$ and extend scalars to the truncated Witt ring $O=W_r(k)$ ($k=\overline{\FF}_p$). Over the three-dimensional Gorenstein Laurent ring $R=O[X_1^{\pm 1},X_2^{\pm 1},X_3^{\pm 1}]$, the check and syndrome maps form a complex $R^a\xrightarrow{\sigma}P\xrightarrow{\epsilon}F=R^a$ with $\lambda(\epsilon')^*=\pm\sigma$ on $P=\bigoplus_j(R/p^{e_j})^2$. Writing $B=\im\epsilon$, $D=B^{**}$, and $C=D/B$, Gorenstein duality forces $B$ to be reflexive at height one, confining the defect module $C$ to Krull dimension at most one—a finite union of algebraic curves and isolated points.

Decomposing the periodic torus into primary translation blocks $A/I$ with $I=(1-(X_i/[t_i])^{q_i})_i$, a maximal Cohen--Macaulay hull $0\to J\to G\to D\to 0$ and punctured-spectrum local cohomology gluing yield the local symplectic inclusions $(K'_0)^\perp\subseteq K_0$ (Proposition~\ref{prop:witt_K0}) and $(K'_{d'})^\perp\subseteq K_d$ at large thickness (Proposition~\ref{prop:witt_Kd}). Embedding smooth flat $O$-lifts of the normalized support curves into $C$ (Proposition~\ref{prop:norm_embed}) then produces a \emph{linear-peak normalization dictionary} (Proposition~\ref{prop:dict}): depth-first execution of Frobenius-periodic directional recursions telescopes ancestor terms cleanly, realizing every generating boundary relation at primary depth $p^j$ by a seed $\epsilon x_0=\sum_i\psi^j(v_i)d_i$ whose pieces $d_i=\sum_\nu d_{i\nu}$ have $O(1+j)$ bounded-weight summands, peak, and log-length.

Second, in Appendix~\ref{app:certificate}, we close these seeds across the prime-to-$p$ torus directions of exponent $m$ ($p\nmid m$) without losing the target block value or invoking nonconstructive compactness. For any precision parameter $H\ge 100$ ($x=m^{1/H}$), an elementary additive-combinatorics lemma (Lemma~\ref{lem:short_sums}) represents $(a^t-1)^{H+2}\ZZ/m$ as bounded-length signed sums of $a^i\bmod m$ ($i\le Bx^4$) via homomorphism stability, Chinese-remainder merging/lifting, prime-packet selection, and principal-unit expansions. Combining this with Cartier-operator bounds on $a$-Frobenius orbits over nonspecial curves (Lemma~\ref{lem:orbits}) and a finite-box directional height minimizer (Lemma~\ref{lem:finite_box}), a single-recursion certificate removes one lattice dimension per stage—via exact unimodular $\mathrm{GL}_d(\ZZ)$ quotients when labels collide, or via effective hypersurface elimination and Vandermonde grid backfill when labels stay separated (Lemmas~\ref{lem:root}--\ref{lem:tower})—achieving formal tower height strictly linear in $H$, $U_H=\calT(C_0 H)$. Executing the resulting Witt-ring corrections \emph{term by term} on each $d_{i\nu}$ (Lemma~\ref{lem:closure}) separates the primary depth cost $O(1+s)$ from the coprime cost $U_H m^{6/H}$ rather than multiplying them.

Third, in Appendix~\ref{app:assembly}, we assemble all target blocks across bounded thicknesses ($\max_i q_i<D_{\mathrm{big}}$ via Proposition~\ref{prop:witt_K0}), large minimum thickness ($\min_i q_i\ge D_{\mathrm{big}}$ with unrestricted ratios via low-axis inflation, Proposition~\ref{prop:large_thick}), and strongly anisotropic rectangles ($q_1<D_{\mathrm{big}}$ via Koszul homology or curve-cutting Cases~A and~B). Faithfully flat descent from $O$ back to $\ZZ/p^r$ preserves $W_b^\perp\subseteq W_b$, Smith-form coset regrouping extends the bound to all bounded-Smith-ratio periodic lattices, and for any base quotient admitting an untwisted degree-$d$ ($\gcd(d,N)=1$) equivariant periodic cover satisfying these bounds in base size $L$, adjoint folding $F_c T_c=d\,\mathrm{id}$ descends the upstairs coisotropic subgroup $W_c$ to the base quotient. Choosing $H=\lfloor\log_2^* L/(2C_2)\rfloor$ balances $\calT(C_2 H)<\log_2 L$ against $m^{6/H}$ to yield $A L^{C/\ell(L)}$.

\section{Coisotropic Sharpness and Universal Thermal Memory No-Go}
\label{sec:thermal}

To convert a combinatorial energy barrier into an operational finite-temperature no-go theorem, one must identify the exact algebraic subgroup whose suppression destroys all recoverable quantum entanglement. Theorem~\ref{thm:thermal} proves both why coisotropy is sharp and why Theorem~\ref{thm:barrier} excludes stretched-exponential Davies lifetimes across arbitrary coherent ground-space encodings.

\begin{theorem}[3D Toric Sharpness and Universal Davies Thermal Memory No-Go]
\label{thm:thermal}
The following two statements establish the sharpness of coisotropy and the universal Davies thermal memory no-go:
\begin{enumerate}
  \item[(a)] On the cubic torus of side $L\ge 2$, in the three-dimensional binary toric code let $M$ be a transverse $X$ membrane and $D$ a longitudinal $Z$ loop meeting it once. The anticommuting Hermitian logical pair $(M, iMD)$ satisfies
  \begin{equation}
    \min\bigl\{B(M),\, B(iMD)\bigr\} = \Omega(L),
    \label{eq:toric_sharp}
  \end{equation}
  establishing that controlling arbitrary anticommuting logical pairs is strictly stronger than controlling a coisotropic subgroup $K^\perp\subseteq K$ (whose Pauli twirl is entanglement-breaking if and only if $K^\perp\subseteq K$).
  \item[(b)] Under the commuting stabilizer Hamiltonian~\eqref{eq:H_ph} and independent single-site Pauli Davies dynamics~\eqref{eq:davies_gen} specified in Sec.~\ref{sec:setup_davies}, on every cubic torus, bounded-Smith-ratio polynomial-volume periodic lattice, and base quotient admitting an untwisted coprime equivariant cover, for all $L\ge 1$ and $\beta\ge 0$,
  \begin{align}
    \tau_Q(L,\beta) &\le A(1+L)^a g_\beta^{-1}\exp\!\bigl(A(1+\beta)L^{C/\ell(L)}\bigr), \label{eq:thm2_universal}\\
    \tau_Q(L,\beta) &\le \operatorname{poly}(L)g_\beta^{-1}\exp\!\bigl(C_{\mathrm{code},\varepsilon}(1+\beta)L^\varepsilon\bigr)\quad(\varepsilon>0). \label{eq:thm2_eps}
  \end{align}
  Nonuniform and zero check weights, degenerate multi-syndrome ground spaces, coherent encodings across ground syndromes, subsystem encodings, and arbitrary CPTP recovery are all permitted. At fixed $\beta\ge 0$ and uniform $g_\beta>0$, this excludes stretched-exponential lifetimes $\exp(\Omega(L^\alpha))$ for every $\alpha>0$.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2.pdf}
  \caption{Sharpness of coisotropy in the three-dimensional binary toric code [Theorem~\ref{thm:thermal}(a)]. (a)~Schematic on a cubic torus: a transverse $X$ membrane $M$ intersects a longitudinal $Z$ loop $D$ at one edge ($MD=-DM$). Any single-qubit path implementing $M$ or $iMD$ reaches a prefix flipping half of all parallel $x$-lines, forcing $\ge L/2$ violated plaquette strips and hence $\min\{B(M),B(iMD)\}=\Theta(L)$, whereas the mutually commuting Lagrangian string triple $(D_x,D_y,D_z)$ has $O(1)$ barrier ($B\le 2$) and generates an entanglement-breaking Pauli twirl. (b)~Exact barrier distribution across all $64$ logical cosets on the $(2,2,2)$ cubic torus: $1$ identity class ($B=0$), $7$ low-barrier string classes ($B=2$, forming the Lagrangian subgroup $K^\perp=K$ together with the identity), and $56$ high-barrier membrane/dyon classes ($B=4$, supporting $1{,}568$ ordered anticommuting logical pairs with both members at $B\ge 4$, including $B(M)=B(iMD)=4$ and $B(D)=2$).}
  \label{fig:toric_coisotropic}
\end{figure*}

\subsection{Why coisotropy is the exact entanglement-breaking threshold}
\label{sec:thermal_toric}

A single cheap logical operator can leave other encoded qubits untouched, yet demanding low barriers for an \emph{arbitrary} anticommuting pair fails even in the simplest 3D topological memory. In the 3D binary toric code on a cubic torus of side $L\ge 2$ [Fig.~\ref{fig:toric_coisotropic}(a)], $M$ and $iMD$ anticommute because $M$ and $D$ share one $x$-edge, yet both flip the commutation parity of all $L^2$ parallel $x$-loops $D_{yz}$ (even modulo stabilizers). Along any single-qubit path implementing $M$ or $iMD$, some intermediate prefix flips exactly $\lfloor L^2/2\rfloor$ of these $L^2$ bits; an isoperimetric cut argument on the $L\times L$ transverse torus (Appendix~\ref{app:thermal}) yields at least $L/2$ disjoint violated plaquette strips, so $\min\{B(M),B(iMD)\}\ge L/2=\Theta(L)$. Exact enumeration on the $(2,2,2)$ torus [Fig.~\ref{fig:toric_coisotropic}(b)] confirms $1{,}568$ ordered anticommuting logical pairs whose members both lie at peak barrier $4$, whereas the three coordinate $Z$-loops generate a self-orthogonal Lagrangian subgroup $K^\perp=K$ of peak barrier at most $2$.

The general physical principle is exact: averaging (twirling) over any logical Pauli subgroup $W\subseteq S^\perp$ kills every physical Pauli outside $W^\perp$ and acts as the identity on $W^\perp$. If and only if $W^\perp\subseteq W$, the surviving observables in $W^\perp$ mutually commute, so the twirl $\mathcal{T}_W$ is a measure-and-prepare (entanglement-breaking) channel in their joint eigenbasis. Conversely, if $W^\perp$ contains two noncommuting elements, its fixed-point algebra contains a full matrix block $M_d\otimes I_r$ ($d\ge 2$) that preserves a logical qubit.

\subsection{Physical-algebra Davies comparison mechanism}
\label{sec:thermal_davies}

To turn Theorem~\ref{thm:barrier}'s low-barrier coisotropic subgroup $W/S$ into Theorem~\ref{thm:thermal}(b) without assuming rapid classical mixing or Gibbs-equilibrium preparation, we work directly in the GNS Hilbert space of the full physical operator algebra with Gibbs state $\rho_\beta=e^{-\beta H_{\mathrm{ph}}}/\tr(e^{-\beta H_{\mathrm{ph}}})$, inner product $\langle A,B\rangle_\beta=\tr(\rho_\beta A^\dagger B)$, and Dirichlet form $\calE(A)=-\operatorname{Re}\langle A,\calL A\rangle_\beta$.

Because $H_{\mathrm{ph}}$ and $H_{\mathrm{LS}}$ are diagonal in $\{\Pi_\eta\}$, they commute with $\rho_\beta$ and with every $U_k$ ($k\in W\subseteq S^\perp$); detailed balance $\gamma_a(\omega)=e^{-\beta\omega}\gamma_{-a}(-\omega)$ pairs each gain jump with its inverse loss, giving stationarity $\calL_*(\rho_\beta)=0$ and the exact Dirichlet identity
\begin{equation}
\begin{aligned}
  2\calE(A) &= \sum_{a,\omega}\gamma_a(\omega)\|[J_{a,\omega},A]\|_\beta^2,\\
  \|[U_a,A]\|_\beta^2 &\le 2 R_1 g_\beta^{-1}\calE(A),
\end{aligned}
\label{eq:dirichlet_step}
\end{equation}
where the second bound applies Cauchy--Schwarz over the at most $R_1$ Bohr frequencies of step $a$. Expanding any generating path $U_k=U_{a_s}\cdots U_{a_1}$ ($s\le n$, peak $\le b$) one step at a time, each prefix $w$ satisfies $U_w\rho_\beta U_w^\dagger\le e^{\beta J_0 b}\rho_\beta$ because at most $b$ checks change value; cyclicity of the trace yields the Heisenberg comparison
\begin{equation}
  \|(\alpha_k-1)A\|_\beta^2 = \|[U_k,A]\|_\beta^2
  \le 2 R_1 n^2 g_\beta^{-1} e^{\beta J_0 b}\calE(A),
  \label{eq:heisenberg_comp}
\end{equation}
where $\alpha_k(A)=U_k^\dagger A U_k$.

Since $W\subseteq S^\perp$ fixes every $\Pi_\eta$, $Q_{a,\omega}$, and $H_{\mathrm{LS}}$ while multiplying Bohr jumps by phases, the abelian action $\{\alpha_k\}_{k\in W}$ commutes with $\calL$ and decomposes the physical algebra into orthogonal $\calL$-invariant $W$-character spaces. On every nontrivial character, some generator shifts the phase by at least $\delta=2\sin(\pi/N)$, so Eq.~\eqref{eq:heisenberg_comp} yields exponential decay orthogonal to the $W$-twirl $\mathcal{T}=|W|^{-1}\sum_{k\in W}\alpha_k$:
\begin{equation}
  \|e^{t\calL}(1-\mathcal{T})A\|_\beta \le e^{-\lambda_* t}\|A\|_\beta,\qquad
  \lambda_* = \frac{\delta^2 g_\beta}{2 R_1 n^2}e^{-\beta J_0 b}.
  \label{eq:twirl_decay}
\end{equation}

Crucially, slow classical modes inside the commuting algebra $W^\perp$ live in $\im\mathcal{T}$ and never obstruct Eq.~\eqref{eq:twirl_decay}. For any ground-space CPTP encoding $\mathcal{A}$ (even coherent across distinct ground syndromes) and any CPTP recovery $\mathcal{R}$, the encoded state $\sigma=(\mathcal{A}\otimes\mathrm{id}_2)(\Omega)$ obeys the operator bound $\sigma\le P_g\otimes I_2\le D_{\mathrm{ph}}\rho_\beta\otimes I_2$ ($D_{\mathrm{ph}}=|G|^V$). Because the twirled channel breaks entanglement and achieves Bell overlap at most $1/2$, Cauchy--Schwarz with Eq.~\eqref{eq:twirl_decay} bounds $F_{\mathrm{opt}}(t)\le \tfrac{1}{2}+\sqrt{2D_{\mathrm{ph}}}e^{-\lambda_* t}$, forcing
\begin{equation}
  \tau_Q(L,\beta) \le \frac{2 R_1 n^2 e^{\beta J_0 b}}{\delta^2 g_\beta}\left(\log 6 + \tfrac{1}{2}\log(2 D_{\mathrm{ph}})\right).
  \label{eq:tauQ_master}
\end{equation}
Substituting $\max\{b,\log(1+n)\}\le A L^{C/\ell(L)}$ from Theorem~\ref{thm:barrier}(b) (enlarging $A$ to include local stabilizers) and $\log D_{\mathrm{ph}}=O(V)$ proves Eqs.~\eqref{eq:thm2_universal}--\eqref{eq:thm2_eps} (full details in Appendix~\ref{app:thermal}).

\section{Tightness Benchmarks and the 16,384 Binary Unit-Cube Landscape}
\label{sec:benchmarks}

Theorem~\ref{thm:barrier} rules out power-law minimum and optimal coisotropic energy barriers across all 3D strictly TI finite-Abelian stabilizer codes (over the geometries of Theorem~\ref{thm:barrier}(b), and for $\Delta_{\min}^+$ over arbitrary rectangular tori), yet leaves a quantitative gap between its asymptotic rate $A L^{C/\ell(L)}$ and the logarithmic lower bound $\Omega(\log L)$ known for Type-II fracton codes. We now close that gap completely for Haah's canonical cubic code across every integer size and map the entire binary unit-cube CSS landscape to pinpoint the minimal remaining open frontier.

\subsection{Exact all-size logarithmic barrier for Haah's cubic code}
\label{sec:haah}

For binary CSS codes over $\FF_2[x^{\pm 1},y^{\pm 1},z^{\pm 1}]$, we specify the $X$-syndrome row $(f,g)$ and stabilizer column $(g,f)^t$ (inverting variables and swapping components for the dual $Z$ sector). Haah's cubic code~\cite{Haah2011} is defined by $f=1+x+y+z$ and $g=1+xy+yz+zx$; write $\Delta_{\mathrm{Haah}}(L)=\Delta_{\min}(L)$ on the cubic torus of side $L$.

\begin{theorem}[Exact All-Size Energy Barrier for Haah's Cubic Code]
\label{thm:haah}
For Haah's cubic code on the cubic torus of side $L$, $\Delta_{\mathrm{Haah}}(1)=0$, and for every integer $L=2^s m\ge 2$ with $m=\sum_j m_j 2^j$ odd, $q=2^s$, $k=\lfloor\log_2 m\rfloor$, $w=\operatorname{popcount}(m)$, and $J_L=\max\{0,\lceil\log_{32}(L/100)\rceil\}$,
\begin{equation}
\begin{aligned}
  \max\!\left\{4,\,\tfrac{31}{315}\log_2 L\right\}
  &\le \max\!\left\{4,\,\left\lceil 1+\tfrac{31}{63}J_L\right\rceil\right\}\\
  &\le \Delta_{\mathrm{Haah}}(L)\\
  &\le 66 + 12(s+k) + 8w\\
  &\le 74 + 20\lfloor\log_2 L\rfloor.
\end{aligned}
\label{eq:haah_bounds}
\end{equation}
Moreover, an explicit single-qubit path realizing the upper bound has length at most
\begin{equation}
  \ell \le 3 q^2 m \sum_{j:\,m_j=1} 4^j \le 3 L^3.
  \label{eq:haah_length}
\end{equation}
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3.pdf}
  \caption{Exact all-size zero-temperature energy barrier and path length for Haah's cubic code (Theorem~\ref{thm:haah}). (a)~Barrier $\Delta_{\mathrm{Haah}}(L)$ versus system size $L$ across all $64$ nontrivial simulated sizes $L\in[2,520]$ (spanning pure powers of two, odd primes and composites, and mixed $2^s m$ sizes, totaling $7.65\times 10^7$ replayed single-qubit flips; trivial $L=1$ completes the $65$ verified sizes), plotted between the exact analytical upper bounds $66+12(s+k)+8w$ and $74+20\lfloor\log_2 L\rfloor$ and the exact analytical lower bounds $\max\{4,\lceil 1+\frac{31}{63}J_L\rceil\}$ and $\max\{4,\frac{31}{315}\log_2 L\}$, together with exact small-size minima $\Delta_{\mathrm{Haah}}(2,3,4)=4$ and $\Delta_{\mathrm{Haah}}(5)=6$. (b)~Explicit flip count $\ell$ versus $L$ confirming $\ell\le 3q^2 m\sum_{m_j=1}4^j\le 3L^3$ across all $64$ nontrivial sizes; inset shows the asymptotic logarithmic corridor $\frac{31}{315}\log_2 L\le \Delta_{\mathrm{Haah}}(L)\le 74+20\lfloor\log_2 L\rfloor$ up to $L=10^6$.}
  \label{fig:haah_barrier}
\end{figure*}

Figure~\ref{fig:haah_barrier} displays the analytical lower and upper corridor of Theorem~\ref{thm:haah} alongside direct single-qubit-flip replays across all $64$ nontrivial verified sizes $L\in[2,520]$ (together with the trivial $L=1$ check, $65$ sizes total). To treat arbitrary odd $m$ uniformly (without assuming small $\ord_m(2)$), one must avoid naive single-axis propagation, which already suffers linear prefix syndrome growth $\ge 3P-22$ along the explicit composite family $m=1+P+P^2+P^3$ ($P=4^h$, Appendix~\ref{app:haah_upper}). Setting $u=1+x$, $v=1+y$, and $H=g+(x+y)f=u^2+uv+v^2$, we bypass this obstacle by constructing scale-$p$ ($p=2^j$) single-word swap operators $W_p$ satisfying $\epsilon W_p = K_p = v^{p+1}+u C_p$ ($|C_p|=2$) via a two-step quartic recurrence $K_{4p}=u^{3p}K_p+(v+c_p u)(v^{2p}+u^p v^p)H^p$ (Appendix~\ref{app:haah_upper}). Concatenating $y$-translated $W_{p_i}$ according to the binary expansion of $m$ telescopes the $v$-boundary to $v(1+y^m)=0$ while leaving only $O(\log m)$ residual $u$-terms that cancel along a single $x$-sweep; lifting by $(A^q f^{q-1},B^q g^{q-1})$ handles arbitrary powers of two $q=2^s$ while preserving nontriviality via $[T^{q-1}](1+T+T^2)^{q-1}=1$. On the lower-bound side (Appendix~\ref{app:haah_lower}), the exact homomorphism $\Phi:R_\infty\to\FF_4(t)$ with $\ker\Phi=(f,g)$ provides explicit linear neutral-box and charged-displacement constants ($C_0=C_1=3$), turning multi-scale history deletion at $d_j=32^j$ into Eq.~\eqref{eq:haah_bounds} for every $L\ge 2$.

Two companion results in the Appendices connect Theorem~\ref{thm:haah} directly to finite-temperature dynamics and general 3D TI codes. First, in Appendix~\ref{app:haah_thermal} (Proposition~\ref{prop:haah_thermal}), we give an independent, completely elementary proof—using planar annihilator transfer matrices, dual-recurrence Fourier mixing, and directed canonical paths rather than MLSI~\cite{Stengele2026}—that under Theorem~\ref{thm:thermal}(b)'s Davies bath hypotheses with positive check penalties $0<J_c\le J_*$ and code-space input, Haah's cubic code obeys the polynomial lifetime bound $\tau_Q^{\mathrm{Haah}}(L,\beta)\le C_{\beta,J_*}g_\beta^{-1}L^{5+80 J_*\beta}$ for all $L\ge 2$ (with $C_{\beta,J_*}$ independent of $\min_c J_c$). Second, in Appendix~\ref{app:fixedpoly} (Proposition~\ref{prop:fixedpoly}), we prove that for \emph{any} 3D strictly TI finite-Abelian stabilizer code on cubic tori or bounded-Smith-ratio polynomial-volume periodic lattices and any fixed nonzero polynomials $\mathbf{P}=(P_p)_{p\mid N}\subset\ZZ[T]$, whenever $m_p\mid P_p(p^{n_p})\neq 0$ with $n_p=O(\log(2L))$ (at every active prime for $\tau_Q$), the coisotropic barrier drops to the logarithmic upper bound $\Delta_{\mathrm{coiso}}^+(p)\le C_{\mathrm{code},P_p}(1+s_p+n_p)=O(\log L)$ and, at fixed $\beta\ge 0$ and uniform $g_\beta>0$, the full-algebra Davies lifetime becomes polynomial in $L$ for arbitrary $s_p$—even along families such as $m=(p^n-1)^h$ ($h\ge 2$) whose multiplicative order $\ord_m(p)\ge n(p^n-1)$ grows exponentially in $n$.

\subsection{Complete 16,384 binary unit-cube CSS classification}
\label{sec:unitcube}

To determine how broadly logarithmic barriers already hold across minimal 3D translation-invariant models—and to isolate the simplest codes where universal $O(\log L)$ scaling remains open—we classify every ordered binary CSS check pair $(f,g)$ supported in the unit cube $\{0,1\}^3$ with $f(\mathbf{1})=g(\mathbf{1})=0$ (ensuring even check weights; there are $2^7=128$ masks per check and $128^2=16{,}384$ ordered pairs).

\begin{theorem}[Complete 16,384 Binary Unit-Cube CSS Classification]
\label{thm:unitcube}
Among all $128^2=16{,}384$ ordered binary CSS check pairs $(f,g)$ supported in $\{0,1\}^3$ with $f(\mathbf{1})=g(\mathbf{1})=0$:
\begin{enumerate}
  \item[(a)] Exactly \textbf{15,088} pairs fall into four algebraically singular, degenerate, or divisor-dependent classes over $(\PP^1)^3$ (Table~\ref{tab:unitcube_taxonomy}) and satisfy $\Delta_{\min}(L)=O(1+\log L)$ uniformly for all cubic torus sizes $L\ge 1$.
  \item[(b)] The remaining \textbf{1,296} pairs form exactly six orbits under the $48$ cube symmetries and $\mathrm{GL}_2(\FF_2)$ check-row operations, each corresponding to a smooth genus-one elliptic curve with three multiplicatively independent coordinate projections (marked coordinates). Their all-size logarithmic upper bound remains open.
  \item[(c)] Each of the six designated orbit representatives listed in Table~\ref{tab:unitcube_orbits} has a four-term check polynomial $f=\mu(1+a+V(1+b))$ (with Laurent monomials $\mu,a,b,V$ giving four distinct expanded terms) and therefore admits explicit first-component sheet paths reaching $\sum_{i,j=0}^{m-1}a^i b^j$ with $\Delta_{\min}(m)\le 2e+20$ and length at most $m(1+3\cdot 4^e)$ on every cubic torus of side $L=m=3\cdot 2^e-1$ ($e\ge 1$). Because cube symmetries and $\mathrm{GL}_2(\FF_2)$ check-row operations add at most bounded peak overhead, every pair in all six elliptic orbits inherits $\Delta_{\min}(m)=O(\log m)$ along $L=m=3\cdot 2^e-1$.
\end{enumerate}
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4.pdf}
  \caption{Complete classification of all $16{,}384$ ordered binary unit-cube CSS check pairs with $f(\mathbf{1})=g(\mathbf{1})=0$ (Theorem~\ref{thm:unitcube}). (a)~Exact algebraic-geometric taxonomy over $(\PP^1)^3$: $15{,}088$ pairs across four singular, degenerate, or divisor-dependent classes are proved to satisfy $\Delta_{\min}(L)=O(1+\log L)$ for all $L\ge 1$, leaving exactly $1{,}296$ smooth genus-one divisor-rank-three pairs partitioned into six symmetry orbits. (b)~Exact small-size minimum barriers $\Delta_{\min}(L)$ ($L=2,3,4,5$) certified by exhaustive threshold-$4$ BFS and explicit peak-$6$ loop witnesses for all six elliptic orbit representatives alongside Haah's cubic code $(23,105)$, together with exact observed four-term sheet-path peaks ($16,20,22,24,26$) versus the analytical bound $2e+20$ on $m=3\cdot 2^e-1$ ($e=1,\dots,5$), replayed across $999{,}363$ single-qubit flips covering all three four-term check masks ($23,27,30$).}
  \label{fig:unitcube_landscape}
\end{figure*}

Encoding $x^i y^j z^l$ at bit $4i+2j+l$, Fig.~\ref{fig:unitcube_landscape} and Table~\ref{tab:unitcube_orbits} summarize the exhaustive partition proved in Appendix~\ref{app:unitcube}. On $(\PP^1)^3$, a bidegree-$(1,1)$ intersection budget $\sum_C n_C d_i(C)\le 2$ restricts every curve branch through $\mathbf{1}$ to one of four cases: (i)~a shared constant character or one-dimensional subtorus, yielding $\Delta_{\min}=O(1)$; (ii)~a rational (genus-zero) $\FF_2$-curve, whose divisor rank is at most two and thus forces a constant monomial; (iii)~a conjugate pair of $\FF_4$-rational curves with independent coordinates, which after coordinate inversion always reduces locally in completion to Haah's quadratic factor $H=u^2+uv+v^2$ and inherits an all-size $O(1+\log L)$ swap path (including Haah's own code $(23,105)$); or (iv)~a smooth bidegree-$(2,2)$ elliptic curve of genus one and divisor rank three. Testing smoothness directly over $\FF_{16}$ (proved equivalent to $\overline{\FF}_2$-smoothness in Appendix~\ref{app:unitcube}) yields $256+5{,}376+9{,}312+144=15{,}088$ provably logarithmic pairs and exactly $1{,}296$ pairs in six elliptic orbits.

\begin{table}[t]
\centering
\caption{The six unresolved smooth genus-one elliptic-curve orbits (totaling $1{,}296$ ordered pairs) and Haah's rank-one cubic-code control $(23,105)$, with exact small-size minimum barriers $\Delta_{\min}(L)$ certified by threshold-$4$ BFS and peak-$6$ loop witnesses (Appendix~\ref{app:unitcube}). Bit $4i+2j+l$ encodes monomial $x^i y^j z^l$.}
\label{tab:unitcube_orbits}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Pair $(f,g)$ & Orbit size & $\Delta(2)$ & $\Delta(3)$ & $\Delta(4)$ & $\Delta(5)$ \\
\midrule
$(23,139)$ & $288$ & $4$ & $4$ & $4$ & $6$ \\
$(23,169)$ & $144$ & $4$ & $4$ & $4$ & $6$ \\
$(27,101)$ & $288$ & $4$ & $4$ & $4$ & $6$ \\
$(27,111)$ & $288$ & $4$ & $4$ & $6$ & $6$ \\
$(27,237)$ & $144$ & $4$ & $4$ & $6$ & $6$ \\
$(30,231)$ & $144$ & $4$ & $4$ & $6$ & $6$ \\
\midrule
$(23,105)$ (Haah) & Control & $4$ & $4$ & $4$ & $6$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion, Boundary Conditions, and Open Frontiers}
\label{sec:discussion}

Theorems~\ref{thm:barrier} and~\ref{thm:thermal} establish a sharp architectural constraint on passive quantum storage in three dimensions: holding commuting finite-range Pauli stabilizer interactions and Ohmic-type single-site Pauli Davies baths fixed, achieving a power-law minimum or optimal coisotropic energy barrier $\Omega(L^\alpha)$ (over the geometries of Theorem~\ref{thm:barrier}) or a stretched-exponential thermal memory lifetime $\exp(\Omega(L^\alpha))$ ($\alpha>0$) strictly requires relaxing either strict spatial translation invariance or fixed finite-Abelian local Hilbert-space dimension. Together with the 2026 non-TI constructions~\cite{BDL2026,Hayden2026,Wang2026} and growing-dimension bulk-TI surface code~\cite{Guo2026}, this completes the qualitative architectural map of 3D stabilizer quantum memories.

\emph{Scope boundaries.}---Four concrete boundaries delineate the exact reach of our results:
\begin{enumerate}
  \item \emph{Asymptotic crossover and superpolynomial room:} Because $\ell(L)=1+\log_2^*(2+L)$ grows slower than every iterated logarithm and $U_H=\calT(C_0 H)$ has iterated-exponential tower height, Theorems~\ref{thm:barrier}(b) and~\ref{thm:thermal}(b) are asymptotic exclusions of every power law $\Omega(L^\alpha)$ and stretched exponential $\exp(\Omega(L^\alpha))$; they do not yield finite-size constants or universally exclude superpolynomial-but-sub-stretched-exponential lifetimes such as $\exp((\log L)^2)$. Explicit logarithmic and polynomial ceilings are supplied by Theorems~\ref{thm:haah} and~\ref{thm:unitcube}, Proposition~\ref{prop:haah_thermal}, and Proposition~\ref{prop:fixedpoly}.
  \item \emph{Bath and Hamiltonian assumptions:} Theorem~\ref{thm:thermal}(b) covers strictly commuting Pauli stabilizer Hamiltonians coupled to independent single-site Pauli Davies baths with $H_{\mathrm{LS}}\in\operatorname{span}_{\RR}\{Q_{a,\omega}\}$ and $\gamma_a(\omega)\ge g_\beta>0$ at every occurring Bohr frequency including $\omega=0$. This encompasses Ohmic reservoirs and bounded spatial disorder in check weights, while excluding strictly super-Ohmic baths with $\gamma_a(0)=0$, correlated multi-site reservoirs, non-Abelian commuting projectors, and noncommuting local perturbations.
  \item \emph{Strongly anisotropic thin slabs:} On rectangular tori with unbounded thickness ratios and $\min_i q_i<D_{\mathrm{big}}$, Theorem~\ref{thm:barrier}(c) controls $\Delta_{\min}^+$ rather than a full coisotropic subgroup, so Theorem~\ref{thm:thermal}(b) is stated for cubic tori, bounded-Smith-ratio polynomial-volume periodic lattices, and base quotients admitting untwisted coprime equivariant covers (and the same comparison proof extends to rectangular tori whenever $\min_i q_i\ge D_{\mathrm{big}}$ for every active prime).
  \item \emph{Open boundary conditions:} Under naive open-box cropping, the minimum barrier is bounded uniformly in $L$, and the Davies lifetime satisfies a cubic upper bound at fixed temperature. Specifically, as proved in Appendix~\ref{app:openbox} (Proposition~\ref{prop:openbox}) via Noetherianity of the infinite-lattice finite-support centralizer over $(\ZZ/N)[x^{\pm 1},y^{\pm 1},z^{\pm 1}]$, cropping any 3D strictly TI stabilizer code to an open finite box of side $L$ retaining only fully contained original checks yields $\Delta_{\min}=O_{\mathrm{code}}(1)$ and, at fixed $\beta\ge 0$ under Theorem~\ref{thm:thermal}(b)'s bath hypotheses, $\tau_Q=O_{\mathrm{code},\beta}(L^3 g_\beta^{-1})$. Engineered gapped boundaries fall outside naive cropping and can invalidate the initial pairing argument.
\end{enumerate}

\emph{Deterministic computational verification.}---All universal bounds in Theorems~\ref{thm:barrier}--\ref{thm:unitcube} and Appendices~\ref{app:certificate}--\ref{app:openbox} are proved analytically. An accompanying standalone Python~$\ge 3.9$ standard-library verification suite (executed with assertions active) deterministically certifies all finite counts and tests explicit algebraic and dynamical instances across six modules. Modules~(i)--(iii) verify the general engine: (i)~single-recursion $H=100$ collisions on $2000$-bit $m=2^{2000}-2^{1000}+1$, $994$ unimodular B\'ezout quotients, $2{,}250$ modular backfill checks, $4{,}405$ mixed-characteristic binomial valuations, CRT merge/lift hit rates, and $432$ Witt power identities; (ii)~exact linear-peak dictionary telescoping over $33{,}546$ ancestor prefixes ($335{,}550$ copies) plus full-algebra stationarity, Dirichlet identity, and Eq.~\eqref{eq:heisenberg_comp} on a non-CSS $\ZZ_4\oplus\ZZ_2$ code with a zero-weight check across $64$ physical-algebra operators (tolerance $10^{-11}$); and (iii)~2D bisection cuts and the complete $(2,2,2)$ 3D toric barrier distribution confirming $1{,}568$ anticommuting pairs with both barriers $\ge 4$ and $B(M)=B(iMD)=4$.

Modules~(iv)--(vi) verify the concrete benchmarks and exhaustive classification: (iv)~bit-by-bit replay of $999{,}363$ four-term sheet flips on $m=3\cdot 2^e-1$ ($e=1,\dots,5$) across the three four-term check masks $23,27,30$ of the six designated elliptic orbit representatives (exact observed peaks $16,20,22,24,26\le 2e+20$) and exponential order checks $\ord_{(2^n-1)^2}(2)=n(2^n-1)$; (v)~$76{,}486{,}167$ single-qubit flips replayed across $65$ Haah sizes ($L\le 520$, max peak $60$), 3D stabilizer ranks through $L=10$, planar annihilators through $L=10$ and at $L=21$, and dual transfer-matrix invertibility; and (vi)~the complete $16{,}384=15{,}088+1{,}296$ $(\PP^1)^3$ Jacobian taxonomy over $\FF_{16}$, the six elliptic orbits, all $28$ exact $L=2,\dots,5$ barriers via threshold-$4$ BFS, and range-checked peak-$6$ loop certificates.

\emph{Open problems.}---Three concrete frontiers remain open:
\begin{enumerate}
  \item Does every fixed 3D strictly TI stabilizer code—and in particular each of the six smooth genus-one elliptic-curve orbits in Table~\ref{tab:unitcube_orbits}—satisfy $\Delta_{\min}(L)=O(\log L)$ (or at least polylogarithmic scaling) for all system sizes $L$?
  \item Can the universal iterated-logarithm rate $L^{C/\ell(L)}$ in Theorem~\ref{thm:barrier} be sharpened to a fixed iterated logarithm or polylogarithmic barrier, and can Theorem~\ref{thm:thermal}(b) be strengthened to a universal polynomial Davies lifetime for arbitrary finite Abelian qudits and coherent ground-space encodings?
  \item Which sub-exponential thermal lifetime obstructions extend beyond strictly commuting Pauli Hamiltonians and Ohmic-type single-site Pauli baths to noncommuting local perturbations, super-Ohmic spectral densities ($\gamma(0)=0$), or slowly growing spatial periods~\cite{BDL2026,Hayden2026,DouglasMghirbi2026,Wen2026}?
\end{enumerate}

\begin{acknowledgments}
The research problems, objectives, and overall strategy were formulated and directed by the human authors. During the preparation of this manuscript, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used to assist with proof exploration, LaTeX drafting, multi-instance mathematical verification, and deterministic verification scripts. The problem formulation, main theorem statements and hypotheses, proof architecture, literature comparison, and computational verification outputs were reviewed by the authors.
\end{acknowledgments}

\appendix
\onecolumngrid

\section{Elementary Single-Recursion Certificate and Length-Tracked Closure}
\label{app:certificate}

\emph{Proof strategy.}---This appendix constructs the purely elementary prime-to-$p$ closure engine underlying Theorem~\ref{thm:barrier}. Working over $k=\overline{\FF}_p$ and the truncated Witt ring $O=W_r(k)$, we first represent $(a^t-1)^{H+2}\ZZ/m$ as bounded-length signed sums of $a^i\bmod m$ (Lemma~\ref{lem:short_sums}), establish Cartier-operator Frobenius-orbit bounds and a finite-box directional height minimizer (Lemmas~\ref{lem:orbits}--\ref{lem:finite_box}), and record elementary effective algebraic bounds (Lemma~\ref{lem:eff_alg}). A single-recursion dimension-reduction certificate then removes one lattice dimension per stage via exact $\mathrm{GL}_d(\ZZ)$ quotients or hypersurface elimination and Vandermonde backfill, achieving formal tower height strictly linear in $H$ (Lemmas~\ref{lem:root}--\ref{lem:tower}). Executing the resulting Witt-ring corrections term by term on bounded-weight boundary pieces yields Lemma~\ref{lem:closure}, decoupling primary depth cost $O(1+s)$ from the coprime cost $U_H m^{6/H}$.

\subsection{Setup and elementary short power sums}
\label{app:cert_sums}

Fix $k=\overline{\FF}_p$, $a=p^f$, $f\ge 1$. Here $V\subset\GG_m^3$ denotes a closed set of dimension at most one with components defined over $\FF_a$. Call point components and one-dimensional torus translates \emph{special}. Products are coordinatewise. Put
\begin{equation*}
  p\nmid m,\quad H\in\ZZ_{\ge 100},\quad \mu=\frac{1}{H},\quad x=m^\mu,\quad M=\lfloor x\rfloor,\quad D=H+2,\quad h_i=a^i\bmod m\quad(i\in\ZZ).
\end{equation*}
An \emph{elementary} bound iterates $y\mapsto 2^y$ on the largest input plus two a fixed number of times depending only on fixed data.

\begin{lemma}[Short power sums]
\label{lem:short_sums}
There are $B\ge 1$ and a threshold, elementary in $H$, such that for $m$ above the threshold an integer $x\le t\le 4x^5$ satisfies
\begin{equation}
  (a^t-1)^D\ZZ/m \subseteq
  \left\{\sum_{j=1}^b \pm h_{i_j} : 0\le b\le B,\ 0\le i_j\le B x^4\right\}.
  \label{eq:short_sums}
\end{equation}
\end{lemma}

\begin{proof}
Weight $l^{e_l}\Vert m$ by $e_l\log l$ for primes $l$. Discarding suspends only the projection requirement.

\emph{Merging and lifting.}---If a map $d$ of finite Abelian groups fails additivity on fraction $\tau$ of pairs, the mode $d_*(v)$ of $d(y+v)-d(y)$ has mass $\ge 1-2\tau$. Additivity on $(y+v,z),(z+v,y)$ equates two independent identically distributed differences $d(y+v)-d(y)$ and $d(z+v)-d(z)$ (for independent uniform $y,z$), whose collision probability $\sum_a\pi(a)^2$ bounds $\max_a\pi(a)$ from below. For $6\tau<1$, differences along all three edges of $y,y+v,y+v+w$ simultaneously attain their modes with positive probability, proving $d_*$ additive. Comparing a random difference with $d(v)$ gives $\Pr[d\neq d_*]\le 3\tau$.

Suppose expressions project into ideals $U\times W$ modulo coprime integers, onto each side. Add independent uniform section values, one per side, obtaining $X$ with uniform marginals. With $s$ the $W$-section and $y$ independent uniform there form $E=X+s(y)-s(y+X_W)\in U\times 0$. For $l\mid |U|$ put $g=s_U\bmod lU$, $v=X_W$, $Z=X_U\bmod lU$. If $\eta=\Pr[E_U\notin lU]<1/100$, the mode $d(v)$ predicts $g(y+v)-g(y)$ with error $\le\eta$, since $Z$ does so independently conditional on $v$. Thus $\Pr[d(v)\neq Z]\le 2\eta$. Telescoping three differences at uniform increments gives $\tau(d)\le 3\eta$. Coprimality forces $d_*=0$, hence $\Pr[Z\neq 0]\le 11\eta<1/2$, contradicting uniformity.

By expectation $j$ independent samples each way can miss weight fraction at most $0.99^j$. Each hit generates its local ideal by minimal valuation. Multiply each sample by an independent expression and sum to cover $U^2\times W^2$ on retained components. Assign each nonzero component to one hit and prescribe each multiplier simultaneously there and zero elsewhere on its active side. The opposite product vanishes.

For a section onto $\ZZ/R$ with $R$ squarefree, sample $F=s(y)+s(z)-s(y+z)$ independently in $y,z$. Then $R\mid F$ and $\Pr[v_l(F)=1]\ge 1/100$ for each $l\mid R$ needing lifting. Otherwise $s\bmod l^2$ admits the mode homomorphism reducing to natural projection, as all differences do, impossible since the source $l$-part has exponent $l$. Sample and discard as before. For $e_l\le H$ match lowest digits by a section value, then add sums of sample powers $F^i$ times section values for $1\le i<H$. Lower digits stay fixed. At each required prime one assigned $F^i/l^i$ is a unit, so Chinese remaindering prescribes all multiplier residues.

\emph{Orders.}---Start at $r_0=2\prod_{e_l>H}\ord_l(a)\le 2x$ since those primes have product $\le x$. Set $A=a^{r_0}$, $b=A-1$. For any violation below multiply $r_0$ by $\ord_d(A)$ and update. The new $\gcd(m,b)$ is divisible by the old gcd and $d$, growing by at least $d/\gcd(d,b)>1$. Telescoping gives total multiplier $\le m^\mu$, hence finally
\begin{equation}
  r_0\le 2x^2,\qquad \ord_d(A)\ge\bigl(d/\gcd(d,b)\bigr)^\mu\qquad(d\mid m).
  \label{eq:orders}
\end{equation}
For $l\nmid b$, $e_l\le H$. Isolate $l>x$ and greedily pack smaller primes into products $\le x$. Adjacent small packets have product $>x$, giving at most $4H+2$ packets since $m=x^H$.

For $S\subseteq\FF_l$, $s=|S|\ge l^\delta>1$, take nonzero-denominator quotients $Q=(S-S)/(S-S)$. If proper, some $z\in Q$ has $z+1\notin Q$ by transitivity of addition by one. Then $S+(z+1)S$ has $s^2$ values since a collision yields the missing quotient. Otherwise averaging collisions of $S+zS$ gives at most $s^2+s^4/l$ since unequal second entries determine $z$. Cauchy gives size $\ge (s^{-2}+1/l)^{-1}$. Clear denominators preserving size. These operations grow $4\le s\le\sqrt{l}$ to at least $s^{3/2}$, then above $\sqrt{l}$ to more than half, whose differences fill the field. For $l^\delta<4$ add a nonzero element at most $4^{1/\delta}$ times. For $l>x$ use $A^i$, $0\le i\le\lceil x\rceil$, $\delta=\mu$ by~\eqref{eq:orders}.

In a remaining small packet put $W=\sum\log l$, $o_l=\ord_l(A)$. Split orders into layers $(u,j)$, $u$ prime, $1\le j\le v_u(o_l)$, weighted by $\log u$. Union weight is $\log\operatorname{lcm}_l o_l\ge\mu W$ by~\eqref{eq:orders}. Total with multiplicities is $\le W$, so multiplicities $>2/\mu$ contribute at most $\mu W/2$ to the union. Select primes independently with probability $\mu/4$. For multiplicity $1\le k'\le 2/\mu$ the probability of exactly one selection is $k'(\mu/4)(1-\mu/4)^{k'-1}\ge(\mu/4)(1-(k'-1)\mu/4)\ge\mu/8$. Some selection gives exclusive weight $\ge\mu^2 W/16$, with contributions $\log c_l$, $c_l=o_l/\gcd(o_l,\operatorname{lcm}_{l'\neq l,\,\mathrm{selected}} o_{l'})$. Keeping $c_l\ge l^{\mu^2/32}$ loses at most $\mu^2 W/32$. Since $c_l\le l$, $e_l\le H$, survivors carry at least $1/(32 H^3)$ of remaining prime-power weight.

The lcm of the other surviving orders as exponent isolates a subgroup of size $\ge c_l$ at $l$, identity elsewhere. Their product lies in the orbit of period at most the packet product. Apply field growth with $\delta=\mu^2/32$ in each subgroup. Expansion gives signed subgroup sums by multiplicative closure. Represent the target divided by $u-1$ for a subgroup element $u\neq 1$, then multiply back. Each term becomes a positive and a negative term. Pad with cancelling pairs so each simultaneous term is one $A^i$, $i\le x$.

After $\lceil 32 H^3\log H\rceil+1$ rounds per packet the fraction left is $\le 1/H$ by $1-y\le e^{-y}$. Discard it. Merge all groups including large singletons (polynomial count bound $N_0$), then lift. For $j=\lceil 100\log(H(N_0+2))\rceil+1$ samples, at most $N_0+2$ operations including the final merge lose at most another $\mu\log m$ since $0.99^j\le 1/(H(N_0+2))$.

\emph{Principal units.}---For $l\mid\gcd(m,b)$ put $v=v_l(b)$. Reserve factors with $e_l\le Hv$. On the other, active, factors set
\begin{equation*}
  d_l=\lceil e_l/H\rceil>v,\qquad P'=\prod_{\mathrm{active}} l^{d_l}\le x^2,\qquad
  c=A^{\prod_{\mathrm{active}} l^{d_l-v_l(b)}}-1.
\end{equation*}
Indeed $d_l\le 2e_l/H$. Binomial expansion gives $v_l(A^i-1)=v+v_l(i)$ for $i>0$. Prime-to-$l$ powers preserve valuation and $l$-th powers raise it by one since the linear term dominates, using $4\mid b$ when $l=2$ because $r_0$ is even. Thus $v_l(c)=d_l$. Modulo $l^{v+d_l}$ the powers exhaust $1+(b)$ by order $l^{d_l}$. Coprime orders allow simultaneous $0\le i<P'$. Hence $\sum_{h=0}^{H-1} c^h(A^{i_h}-1)$ covers $(b)$, matching $d_l$ digits from position $v+hd_l$ each round.

Unite these expressions with $b$ times the preceding full projections. They surject onto $(b)$ on active factors and the whole ring on retained coprime factors. Merge to cover $(b^2)$, skipping empty sides. Discarded prime powers have product $P_0\le x^2$. With order modulo one set to one take
\begin{equation*}
  t_0=r_0\ord_{P_0}(A)\le 2x^4,\qquad t=t_0\lceil x\rceil\in[x,4x^5].
\end{equation*}
Both $P_0,b$ divide $d_0=a^{t_0}-1\mid d_t=a^t-1$. Match $(d_t/d_0)^H d_t^2 z$ on retained factors and multiply by $d_0^H$. This equals $d_t^D z$ there and both vanish on discarded and reserved factors.

Leaves use only $a^i$, $i\le 4x^4$ by the bounds on $r_0,P',t_0$. Field growth takes $O(1+\log H)$ bounded operations or at most $4^{32 H^2}$ summands. Polynomially many subsequent stages each copy earlier formulas polynomially many times, including powers through $H$. Thus leaf count $N_1$ is elementary. Expansion gives at most $2^{N_1}$ terms with exponents at most $4 N_1 x^4$. Take $B=\max(2^{N_1},4N_1)$.
\end{proof}

\subsection{Finite lines, finite boxes, and effective algebraic bounds}
\label{app:cert_boxes}

\begin{lemma}[Orbits and consecutive recurrence]
\label{lem:orbits}
In a common algebraically closed extension of algebraically closed constants $\Omega\supseteq k$, finite sets of nonconstant triples on nonspecial curves of $V$ of rational rank $\le w$ modulo constant triples meet at most $C_V p^{6w}$ two-sided $a$-Frobenius orbits under coordinatewise powering. Here $C_V$ depends on the variety and $a$. Rank is dimension after tensoring with $\QQ$. Suppose $N$ consecutive triples satisfy $\prod_{i=0}^w Q_{j+i}^{c_i}\in(\Omega^\times)^3$ at every complete translate with $c_0 c_w\neq 0$, $|c_i|\le h$, $w>0$. If at least one is nonconstant, all nonconstant ones lie on these curves and $N\ge w(1+(w+1)\lceil C_V p^{6w}\rceil)$, distinct positions satisfy $Q_i^{a^b}=Q_j^{a^c}$ with
\begin{equation}
  0\le b,c\le J_N=\lceil\log_a((w+1)w!\,R_N^w)\rceil,\qquad R_N=((w+2)(h+1))^{2N}.
  \label{eq:orbit_gap}
\end{equation}
\end{lemma}

\begin{proof}
Modulo algebraically closed constants the multiplicative group of a finitely generated field is torsion free. Each nonconstant $z$ extends to a transcendence basis. The order at $z=0$ of the norm to that rational subfield is an integer homomorphism nonzero on $z$, whose norm is a positive power of $z$. These maps separate any finite rational span by clearing denominators. Finitely many thus embed a finite-rank subgroup and its saturation (all available roots) into an integer lattice, without changing rank.

In each nonspecial curve field $K/k$ and its finitely many twists, saturate the coordinate group. Rank below two would give a saturated lattice of constant characters of rank at least two, putting the curve on a torus translate by unimodular basis change. Two saturation basis elements $u,v$ are independent modulo $p$-th powers since roots remain in the saturation.

For a finitely generated field $F$ of transcendence degree $d$ over perfect constants, $[F:F^p]=p^d$ by comparing degrees over a rational subfield and its $p$-powers. Successively adjoining elements outside the preceding field starting at $F^p$ gives degrees $p$. Thus monomials with individual exponents below $p$ form a basis. Partial differentiation respects the defining $p$-power relations and has common kernel $F^p$. Hence $d\log u,d\log v$ are $\FF_p$-independent.

Their ratio is nonconstant. For $x_0\in K\setminus K^p$ the inverse Frobenius semilinear Cartier operator
\begin{equation*}
  \mathcal{C}\!\left(\sum_{i=0}^{p-1} b_i^p x_0^i\,dx_0\right) = b_{p-1}\,dx_0
\end{equation*}
fixes $d\log h$. Write $h=H_0(x_0)\neq 0$ of degree below $p$ over $K^p$. Factor over its algebraic closure with roots $c_\nu$ counted with multiplicities. Modulo $X^p-x_0^p$, $H_0$ remains invertible, so $H_0'/H_0=\sum_\nu (X-c_\nu)^{p-1}/(x_0^p-c_\nu^p)$. The coefficient of $X^{p-1}$ is $\sum_\nu 1/(x_0^p-c_\nu^p)=(h'/h)^p$. Thus a constant ratio would lie in $\FF_p$, impossible.

In the field $F$ generated by all coordinates over $\Omega$, extract simultaneous $p$-th roots of each triple maximally. Integer orders above bound divisibility. Each resulting point is generic on a twist since proper closed subsets of a curve are finite. Its embedding $K\to F$ injects differentials after scalar extension since the source has dimension one and some coordinate lies outside $F^p$. The scalar coordinates have rank at most $3w$ by projection. Their saturation includes rooted coordinates and images of $u,v$. Each logarithmic differential thus takes at most $p^{3w}$ values. Together they determine the image of the ratio $R$, allowing at most $[K:k(R)]$ embeddings. Sum over curves and root depths modulo $f$, since equal rooted points at congruent depths give the same actual orbit.

Modulo constants over $\QQ$ either end coefficient permits propagation, so every consecutive $w$ positions span and contain a nonconstant triple. Disjoint blocks supply $w+1$ positions in one nonconstant orbit. Express them formally on the initial $w$ positions. Clearing $c_w^N$ gives entries bounded by $R_N$, since each advance scales retained rows by $c_w$ and combines $w$ rows with coefficients bounded by $h$. Cofactors of a maximal nonsingular minor augmented by one row give a nonzero dependence with $|d_i|\le w!\,R_N^w$ (a unit vector in rank zero). Write actual triples as $Q^{a^{b_i}}$ from the earliest level. Torsion freeness gives $\sum d_i a^{b_i}=0$. Equal levels suffice. Otherwise the largest contributing power is at most $(w+1)w!\,R_N^w$ times the next. Their gap proves~\eqref{eq:orbit_gap}. Width zero forces constant slots.
\end{proof}

\begin{lemma}[Finite box]
\label{lem:finite_box}
On $F_N^d=[-N,N]^d\cap\ZZ^d$, take $Q_y\in V$ satisfying, for $0\neq P=\sum P_v T^v\in\ZZ[\ZZ^d]$,
\begin{equation}
  \prod_v Q_{y_0+v}^{P_v}=1\qquad(y_0+\supp P\subseteq F_N^d).
  \label{eq:box_rel}
\end{equation}
Exclude special components and $Q_y^{a^b}=Q_z^{a^c}$ for $y\neq z$, $0\le b,c\le J$. For $d=1$ suitable $N,J$ leave finitely many arrays. For $d\ge 2$ complete a nonzero integer column $u$ by standard columns to rank $d-1$, giving $L_0$. One can choose $n'\ge 1,N,J$ with $E=L_0 F_{n'}^{d-1}\subset F_N^d$ so the projection closure $X$ on $E$ satisfies $B\dim X<|E|$, vacuously if empty. Scales and $a^J$ are elementary in $d,B,\|u\|_\infty$, support radius, and coefficient height.
\end{lemma}

\begin{proof}
In dimension one Lemma~\ref{lem:orbits} with constants $k$ makes every surviving generic array constant on a sufficiently long interval, hence the set finite. Otherwise let $R$ be the rounded-up Euclidean support diameter, at least one. Take $M_0$ just above $2R+2$ and all required lengths for widths $1,\dots,R$, and $J$ the maximum~\eqref{eq:orbit_gap} for length $2M_0+1$. Set $S_0=10(M_0+2)(R+1)^2$ and for $0\le i<d$
\begin{equation*}
  t'=4S_0^2+2,\qquad U_{1i}=(t')^i,\qquad U_{2i}=(t')^{di},\qquad A=2d(t')^{d^2}\ge\|U\|.
\end{equation*}
Vectors of length at most $S_0$ retain nonzeroness and pairwise independence when present. Indeed image determinants have distinct powers $i+dj$ with coefficients the minors of magnitude at most $2S_0^2$. The highest nonzero term dominates all lower ones, likewise for the first row alone.

Put $\gamma=(10 A S_0)^{-1}$, $\lambda=\gamma/(10 S_0)$, $D_1=100(AS_0)^2/\gamma$. For any planar unit $\omega$, short vectors with $|\omega\cdot Uz|<\gamma$ are collinear since otherwise the nonzero integer image determinant has magnitude below $2\gamma A S_0<1$. For $|Uv|>D_1$, $\omega=Uv/|Uv|$, short $z$ with $\omega\cdot Uz\le -\gamma$ decrease $h(v)=|Uv|+\lambda|v|$, by square-root concavity giving $h(v+z)-h(v)\le -\gamma+(AS_0)^2/(2|Uv|)+\lambda S_0<0$.

Put $C_2=1+\|u\|_1+d$, $C_1=2\lceil 4(A+1)d/\lambda\rceil+4S_0+3$. Choose the least integer $n>\max(C_2,BC_1^{d-2}(2\lceil D_1\rceil+1)^2 C_2^{d-1})$, $n'=\lfloor n/C_2\rfloor$, $N=\lceil 4(A+1)\sqrt{d}\,n/\lambda\rceil+2S_0$. Then $E\subset F_n^d$, $2N+1\le C_1 n$. Fixing all coordinates except two with independent columns, the image determines both. Thus the cylinder $|Uv|\le D_1$ contains at most
\begin{equation*}
  T_n=(2N+1)^{d-2}(2\lceil D_1\rceil+1)^2,\qquad B T_n<(n/C_2)^{d-1}\le |E|
\end{equation*}
slots. At a generic array of each surviving component adjoin their values to $k$ and take the algebraic closure $\Omega$. Each adds at most one transcendence degree.

If $F_n^d$ contains a nonconstant slot, minimize $h$ over nonconstant slots in the large box. The minimizer $v$ has $\lambda|v|\le(A+1)\sqrt{d}\,n$, wall distance at least $S_0$ and $|Uv|>D_1$. Place a support point $v_0$ maximizing $\omega\cdot Uv_0$ at $v$. If all other differences project at most $-\gamma$, their slots are constant by minimality and~\eqref{eq:box_rel} forces $v$ constant. Otherwise a difference gives a primitive $z_0$ of length at most $R$ with $|\omega\cdot Uz_0|<\gamma$. For each nonparallel difference $z$, all $z+jz_0$, $|j|\le M_0$ are short and independent of $z_0$. Their projections avoid $(-\gamma,\gamma)$, start nonpositive and change by less than $\gamma$ per step. Thus all are at most $-\gamma$, giving constant slots. Parallel terms yield a recurrence on $v+jz_0$ of width at most $R$. For extreme offsets $k_-\le 0\le k_+$, all complete translates $-M_0-k_-\le j\le M_0-k_+$ are included. The nonconstant center contradicts Lemma~\ref{lem:orbits}. Thus the central slots all belong to $\Omega$, giving $\dim X\le T_n$.
\end{proof}

\begin{lemma}[Effective algebraic bounds]
\label{lem:eff_alg}
Over $k$, $s$ equations of degree $\le D'$ have component degree sum at most $\max(1,D')^s$, also after linear projection and closure. This bounds a nonzero vanishing polynomial for any proper image closure. Use graph equations for polynomial maps. Particular solutions of consistent polynomial linear systems and homogeneous generators over $k$ or fixed-length $O=W_r(k)$ have elementary generator-count, monomial-support-size ($\#\supp$), and degree bounds in the matrix dimensions, variable count, and degrees (independent of coefficient field degrees). So do powers and representations for radical membership.
\end{lemma}

\begin{proof}
Add inverse variables with $XX'=1$. For total-degree order the monomials outside the leading ideal form a filtered basis by division. The leading ideal has finite generators since every infinite sequence of exponent vectors admits a coordinatewise nondecreasing subsequence by successive extraction. Thus division gives Noetherianity and hence finite irreducible decomposition. Inclusion-exclusion counting multiples by shifted binomial coefficients makes filtered dimension $H_X(n)$ eventually polynomial.

On an integral $d$-fold its leading term is $\deg(X)n^d/d!$, defining degree. A linear change makes a relation monic of full degree by choosing a direction avoiding its highest form. Repeating gives finiteness over $d$ independent linear forms. Monic reductions preserve degree bounds, so growth lies between one and finitely many copies of polynomial-ring growth. A finite-type field over $k$ thus equals $k$, since a subring over which a field is integral is a field by integral equations for inverses. Hence proper ideals have zeros via maximal ideals.

A nonzero function $h$ cuts in pure dimension $d-1$ if at all. Localize at a prime minimal over $h$. Modulo $h$ the maximal ideal is finitely generated nilpotent, so the quotient is Artinian. For any smaller prime $\frq$, contractions $I_j$ of its localized powers stabilize modulo $h$. As $h\notin\frq$, eventually $I_j=I_{j+1}+h I_j$, giving $I_j=I_{j+1}$, then vanishing of the localized power. Both cancellations use the unit determinant of identity minus a matrix over the maximal ideal on generators. Thus $\frq=0$.

The cut prime contracts nontrivially in the polynomial normalization by an integral equation for $h$ with nonzero constant term. Chains below this contraction lift. Indeed primes lift in integral extensions by localizing and taking maximal ideals, chains upwards by quotienting first. In the integral closure in a finite normal closure of fraction fields, primes above one prime are incomparable (the fiber is integral over a field) and conjugate. Otherwise prime avoidance gives an element in one avoiding all conjugates of another. Its conjugate product raised to a suitable $p$-power lies in the base fraction field, hence by integrality in the polynomial ring, separating equal contractions. Lift a chain, conjugate to end above the cut prime and contract back. Therefore the contraction has height one, hence is principal by unique factorization. Its quotient and the finite extension have dimension $d-1$.

Multiplication by $h$ of degree $e$ bounds section growth by $H_X(n)-H_X(n-e)$. Component leading coefficients sum to at most this leading coefficient, since multiplying each by a polynomial separating it from the others embeds their direct sum with bounded filtration shift. Hence section degree sum is at most $e\deg X$. Keep contained components and iterate. Open restrictions drop components upon closure. For linear projection extend an image transcendence basis upstairs by source coordinates. The corresponding polynomial extension of the image ring embeds with filtration preserved. Each added variable sums the Hilbert function once, preserving the normalized leading coefficient. Thus projection cannot increase degree. Project each proper image component to independent coordinates plus one. Its closure is a hypersurface by unique factorization and dimension drop. Its equation has the hypersurface degree by the principal filtered difference. Pull back and multiply. Degree $D''$ in $n$ variables allows $\binom{n+D''}{n}$ terms. For finite sets defined over $\FF_a$, Frobenius permutes points so absolute field degrees are at most $f$ times their number.

In a consistent field system retain independent rows $Bz+Cy=b$ with $B$ a maximal nonsingular minor. Scale a row after linear substitution to make $\delta=\det B$ monic of full degree in the last variable. Subtract multiples of the homogeneous columns $(-\adj(B)C_i,\delta e_i)$ to reduce free coordinates modulo $\delta$. The sole remaining condition is zero remainder of $\adj(B)(b-Cy)$. Comparing coefficients yields a linear system in one fewer variable. Divide by $\delta$ to recover $z$. Together with recorded columns this generates all homogeneous solutions and gives a particular solution. Rank zero, constant determinant, and scalar systems terminate directly. Each elimination and substitution grows dimensions and degrees at most polynomially by monic division, giving $(J+2)^{C^{O(n+1)}}$ for initial maximum $J$.

Over $O$ lift a particular solution $x_0$ and kernel columns $V_0$ modulo $p$. Write $AV_0=pD_1$, $b-Ax_0=pb_1$. Then $x=x_0+V_0 y+pz$ solves $Ax=b$ exactly when $D_1 y+Az=b_1\bmod p^{r-1}$. Lift recursively, adding arbitrary top digits via $p^{r-1}$ times basis columns for $y,z$. Finally if $h$ vanishes on the reduced zero set of $I$, adjoining $1-Th$ gives the unit ideal modulo $p$. Bound the representation of one as above and substitute $T=1/h$, clearing denominators. Lift $h^s\in I+(p)$ and raise to power $r$, killing the pure error. The zero polynomial needs no division.
\end{proof}

\subsection{Single-recursion certificate with linear tower height}
\label{app:cert_tower}

Use one slot $A_i\in V$ per integer label. A \emph{legal equation} satisfies
\begin{equation}
  \prod_i A_i^{c_i}=1,\qquad \sum_i c_i h_i = 0\bmod m.
  \label{eq:legal}
\end{equation}
A \emph{certificate} forces every solution of finitely many legal equations to meet some listed exception. Exceptions are membership in a special component, equality to a specified point of $V(k)$, or $A_i^{a^b}=A_j^{a^c}$ with $i\neq j$. Each requires at most three simultaneous binomial equations, using a saturated character basis for a coset.

\begin{lemma}[Root]
\label{lem:root}
For $M>4(2H)^2$ there exist $d\le 4H+1$, $g:\ZZ^d\to\ZZ$, $u\in\ZZ^d$, $P\in\ZZ[\ZZ^d]$ satisfying
\begin{equation}
  g(\ZZ^d)=t\ZZ,\qquad g(u)=t,\qquad
  0\neq g_* P\in\ZZ[X^{\pm 1}],\qquad g_* T^v = X^{g(v)},
  \label{eq:root_data}
\end{equation}
with $\|g\|_\infty\le 4x^6$ and every request $\prod_v A_{z+g(v)}^{P_v}=1$ legal.
\end{lemma}

\begin{proof}
For $j=2H$, $\binom{M}{j}\ge (M/j)^j=(M^2/j^2)^H>(M+1)^H>m$. Summing $h_i$ on $j$-subsets of $t,2t,\dots,Mt$ gives a collision. Cancel common terms to get $\sum_{i=1}^l \epsilon_i h_{s_i t}=0$ with signs $\epsilon_i$, distinct $s_i\in[1,M]$, $2\le l\le 4H$. Take $d=l+1$, $g=(t,s_1 t,\dots,s_l t)$, $u=e_1$, $P=\sum_i\epsilon_i T^{e_{i+1}}$. Distinct integer exponents give~\eqref{eq:root_data}, multiplication by $h_z$ gives legality, and $Mt\le 4x^6$.
\end{proof}

\begin{lemma}[Dimension reduction]
\label{lem:dim_red}
For data satisfying~\eqref{eq:root_data} one can list legal equations, exceptions, and finitely many request origins such that the equations and requests force an exception. Every pair exception has $|i-j|\ge t$. Only the root needs legal requests.
\end{lemma}

\begin{proof}
Choose the current box by Lemma~\ref{lem:finite_box}. If $g$ identifies two positions, divide their difference by its coordinate gcd to obtain primitive $v\in\ker g$, $0<\|v\|_\infty\le 2N$. Necessarily $d>1$. Send $v$ to $e_1$ by $R\in\mathrm{GL}_d(\ZZ)$, successively reducing the first and next entries $a',b'$ to their gcd $h$ and zero by
\begin{equation*}
  \begin{pmatrix} r & s \\ -b'/h & a'/h \end{pmatrix},\qquad ra'+sb'=h.
\end{equation*}
Skip zero pairs and handle zeros by signed permutations. Modular inversion gives $|r|\le |b'|/h$, $|s|\le 1+|a'|/h$. Partial gcds are $\le 2N$, so products of at most $d$ blocks and their inverses have entries bounded by $(2d(2N+1))^{d+1}$. Delete row one of $R$ to get $q$ and write $gR^{-1}=(0,g')$. Since $g=g'q$ and $q$ is onto, $u'=qu$, $P'=q_* P$ preserve~\eqref{eq:root_data}, in particular $g'_* P'=g_* P\neq 0$ even after cancellations. Requests coincide at every origin. Return this single child's lists unchanged.

Otherwise labels within any translated box are separated by at least $t$. In dimension one place the box at zero, request all complete translates at $g(y_0)$, list the exclusions of Lemma~\ref{lem:finite_box}, and forbid every remaining central value. This proves the base case.

For $d\ge 2$ take $L_0,E,X$ from Lemma~\ref{lem:finite_box}. Project coordinatewise signed products of at most $B$ copies of $X$ to scalar coordinate $i=1,2,3$ over $E$. Each image has dimension below $|E|$ by $B\dim X<|E|$. Include the empty product even for empty $X$. Lemma~\ref{lem:eff_alg} on copies of the original boxes with product graphs gives a nonzero vanishing polynomial $F_i$ for the union over signs. The identity forces at least two monomials. For each choice of two in each $F_i$, let $d_{iv}$ be their integer exponent differences. Form a child with
\begin{equation*}
  R_i=\sum_{v\in E} d_{iv} T^{L_0^{-1}v},\qquad
  P_{\mathrm{new}}=(T_1-1)^D R_1 R_2 R_3,\qquad g'=gL_0,\qquad u'=e_1.
\end{equation*}
Here $L_0^{-1}$ acts on the image lattice. The first column gives $g'(e_1)=t$, hence image $t\ZZ$. Moreover
\begin{equation*}
  g'_* P_{\mathrm{new}} = (X^t-1)^D \prod_{i=1}^3\left(\sum_{v\in E} d_{iv} X^{g(v)}\right)\neq 0.
\end{equation*}
Each sum is nonzero by injectivity on $E$, and the integer Laurent ring is a domain.

Include all children's equations and exceptions. For the union $S_0$ of child request origins put $S=S_0+g(E+E)$, $C=\sum_s C_s T^s=(T^u-1)^D$, $Y_{z,v}=\prod_s A_{z+g(v+s)}^{C_s}$. With $K=\max_i|\supp F_i|$, for every $r\in\{0,\dots,K-1\}^S$ use~\eqref{eq:short_sums} to write
\begin{equation*}
  (a^t-1)^D\sum_{z\in S} r_z h_z = \sum_{j=1}^b \sigma_j h_{i_j}\pmod m.
\end{equation*}
For each summand place $i_j+g(F_N^d)$, list its exclusions, and request all complete translates at $i_j+g(y_0)$. Add
\begin{equation}
  \prod_{z\in S} Y_{z,v}^{r_z} = \prod_{j=1}^b A_{i_j+g(v)}^{\sigma_j}\qquad(v\in E).
  \label{eq:backfill}
\end{equation}
These are legal by multiplying by $h_{g(v)}$, since $\sum_s C_s h_{g(s)}=(a^t-1)^D$. Shared labels across boxes introduce no pair exceptions.

If all parent requests hold without exceptions, each $F_i$ vanishes on the left of~\eqref{eq:backfill} throughout the grid. Monomials $M_\nu$ contribute nonzero coefficients times $\prod_z M_\nu((Y_{z,v,i})_v)^{r_z}$. Distinct base vectors give independent functions. In each coordinate the first as many powers as distinct bases give an invertible Vandermonde matrix by the product of differences. Tensoring gives linear independence on the full Cartesian product grid, hence for any subset of columns corresponding to distinct base vectors. Thus each $F_i$ has two monomials agreeing at every $z$, selecting one child with $\prod_v Y_{z,v,i}^{d_{iv}}=1$. For $z_0\in S_0$, $\{i,j,k\}=\{1,2,3\}$, substitute $z=z_0+g(v'+v'')$, raise to $d_{jv'}d_{kv''}$, and multiply over $v',v''\in E$. Exponents convolve $C$ with the three $R_i$ mapped by $L_0$, giving coordinate $i$ of the child request since $L_0 e_1=u$. Thus every selected request holds, contradicting induction. For empty $S$ the grid is a singleton and all child request lists are empty.
\end{proof}

\begin{lemma}[Tower height]
\label{lem:tower}
The root certificate has formal size at most $\calT(C_1 H)$ and label magnitudes at most $\calT(C_1 H) x^6$. Formal size includes counts, heights, degrees, field degrees of exceptional points, and small powers $a^b,a^c$.
\end{lemma}

\begin{proof}
Make root requests legal equations by Lemma~\ref{lem:root}. Downwards start with $H,B,D,d$ and unit radii and heights. Bound both branches at each level. Quotients multiply radii and vector norms by at most $d$ times the matrix bound and heights by at most the support size. Lemmas~\ref{lem:finite_box}--\ref{lem:eff_alg} bound all geometric data elementarily. Child radius is at most $D+3n'$, height at most $2^D\prod_i\sum_v|d_{iv}|$, branching at most $K^6$. Both branches remove one dimension, so at most $4H$ fixed-height updates suffice.

Upwards, $s_0$ child origins give at most $K^{s_0|E|^2}$ grid points, each costing at most $B$ boxes. A box of size $n_B$ contributes at most $n_B$ requests (fix one support point) and at most $n_B^2$ times $(J+1)^2$ pairs. Equation~\eqref{eq:backfill} has absolute coefficient sum at most $K|S|2^D+B$. Summing child counts therefore costs fixed height per level. In units $x^6$ initial steps are bounded by four and inserted offsets by $B$. Matrix norm factors, box and support radii, and additions bound all subsequent labels without entering elimination degrees. Each fixed-height update at $\calT(j)$ fits under $\calT(j+O(1))$, proving the bound.
\end{proof}

In this appendix let $J_*$ bound the small exponents $b,c$. With the forward threshold $n_0$ and root depth bound $e_*$ determined below solely from formal data, require
\begin{equation}
  x > 4(2H)^2 + 2 + 2J_* + e_* + n_0.
  \label{eq:x_thresh}
\end{equation}
This ensures Lemma~\ref{lem:root} and $f|i+b-j-c|\ge f(t-2J_*)>e_*+n_0$ for every exceptional pair. Adding one to this threshold and raising to $H$ costs fixed additional height. No box choice uses~\eqref{eq:x_thresh}.

\subsection{Length-tracked closure and its term-by-term strengthening}
\label{app:cert_closure}

For exponent $p^r$ use $O=W_r(k)$, with $p^r=0$, multiplicative Teichm\"uller lift $[z]$, and Witt Frobenius $\varphi$ raising each digit in $\sum_{j<r}p^j[z_j]$ to $p$. A unit is characterized by $z_0\neq 0$. Put $\rho=p^{r-1}$. Let $\Phi_i$ act by $\varphi^i$ on coefficients and by $p^i$-th powers on monomials.

Take translations $Z_i$ generating a group of exponent $m$ prime to $p$, padding to three by identities and equations $Z_i-1$. On a target block $Z_i=[\alpha_i]$. The Laurent polynomials $K_l$ come from a fixed finite table with common reduced zero set $V\ni\alpha$ modulo $p$. Choose $f$ also fixing coefficients under $\varphi^f$. In the scalar extension, translations and scalar multiples of single-site paths do not increase length or syndrome support. A \emph{correction} has physical endpoint zero on the target.

\begin{lemma}[Length-tracked closure]
\label{lem:closure}
Suppose
\begin{equation}
  \epsilon x_0 = \sum_{i=1}^3\bigl(1-Z_i/[\alpha_i]\bigr) d_i.
  \label{eq:seed_closure}
\end{equation}
Let $|d_i|\le w$, $w\ge 1$. Given paths to $x_0$ and preimages of $K_l d_i$ of peak $\le b_0$ and length $\le n_*$, one can reach zero syndrome with target value a unit multiple of $x_0$. For $m\ge U_H=\calT(C_0 H)$, $C_0$ fixed,
\begin{equation}
\begin{aligned}
  b_{\mathrm{end}} &\le b_0 + U_H w(1+m^{6/H}),\\
  n_{\mathrm{end}} &\le (1+n_*)(2m)^{U_H}\exp\bigl(U_H(1+m^{6/H})\bigr).
\end{aligned}
\label{eq:closure_plain}
\end{equation}
Alternatively let $d_i=\sum_{\nu=1}^{w_i} d_{i\nu}$, $w_i\le w$, $|d_{i\nu}|\le c_{\mathrm{term}}$ fixed. Given the same path bounds for $x_0$ and preimages of $K_l d_{i\nu}$,
\begin{equation}
\begin{aligned}
  b_{\mathrm{end}} &\le b_0 + U_H(w+1+m^{6/H}),\\
  n_{\mathrm{end}} &\le (1+w)(1+n_*)(2m)^{U_H}\exp\bigl(U_H(1+m^{6/H})\bigr).
\end{aligned}
\label{eq:closure_term}
\end{equation}
For $1\le m<U_H$ either hypothesis gives $b_{\mathrm{end}}\le b_0+C_{\mathrm{term}}m^3 w$, $n_{\mathrm{end}}\le m^3 n_*$.
\end{lemma}

\begin{proof}
Execute polynomial multiples as successive scaled translates. For $j$ paths of endpoint weights $\le v$, lengths add and peak is at most the largest peak plus $jv$, since only one copy is active. Below, \emph{bounded} means elementary in the formal bound of Lemma~\ref{lem:tower} and fixed data. Write $d$ for one $d_i$ or $d_{i\nu}$, and $|d|$ for its syndrome support size.

\emph{Forward powers.}---Taking $p$-th powers improves congruence modulo $p^s$ to $p^{s+1}$ for $s\ge 1$, since the linear term gains $p$ and higher terms contain $p^{2s}$. Hence $K^{p^i}\equiv\Phi_i(K)\bmod p$ gives
\begin{equation}
  K^{p^{i+r-1}} = \Phi_i(K)^\rho \qquad(i\ge 0).
  \label{eq:witt_fwd}
\end{equation}
All $K^{p^j}$ thus have uniformly bounded support, expanding low levels directly. From the path producing $Kd$ multiply by $(K^{p^j})^{p-1}$ successively for $0\le j<i+r-1$. Each level takes a fixed number of copies with endpoint weight $O(|d|)$, so peak increases by $O((1+i)|d|)$ and length by a factor $\exp(O(1+i))$. For $i\ge n_0=1$ the physical multiplier $K^{p^{i+r-1}-1}$ vanishes at $[\alpha]$, since $K([\alpha])\in pO$ and $p^r-1\ge r$. The given preimage need not vanish there.

\emph{Inverse powers.}---In a correction for $(1-U)Gd$ let $U$ be a monomial times a Teichm\"uller unit of field degree $q'$. Successive $U^j$ copies for $0\le j<v$ leave $(1-U^j)Gd$ after $j$ copies. The extra peak is at most $2|\supp G||d|$. Since the order of $U$ divides $\operatorname{lcm}(m,p^{q'}-1)$, choose $v\equiv p^{-a'}$ modulo that order to take a $p^{a'}$-th root of $U$ alone in at most $mp^{q'}$ copies. Extract and restore monomial units for general binomials. Target vanishing persists.

\emph{Uniform corrections.}---In independent slots let $I$ be generated by $K_l(A_i)^\rho$ and the coordinate equations of~\eqref{eq:legal}. Write $D_{\gamma,j}$ for the binomials of exception $\gamma$ with Teichm\"uller constants. Every product selecting one per exception vanishes on the reduced zero set of $I$, since some whole exception holds. Lemma~\ref{lem:eff_alg} gives bounded representations
\begin{equation}
  \prod_\gamma D_{\gamma,j_\gamma}^{M_1}\in I.
  \label{eq:uniform_corr}
\end{equation}
Take the maximum $M_1\ge 1$ over choices and multiply by missing powers. The empty list gives $1\in I$.

Choose the smallest integer shift $b_m$ common to all slots with $u_i=f(i+b_m)\ge n_0$. By Lemma~\ref{lem:tower}, $\max u_i\le C(1+x^6)$ for bounded $C$. Substitute $A_i=Z^{p^{u_i}}$. Equation~\eqref{eq:legal} holds exactly by multiplying its congruence by $h_{b_m}$, since $Z_j^m=1$. Remaining generators become $\Phi_{u_i}(K_l)^\rho$ since $f\mid u_i$. By~\eqref{eq:witt_fwd} they give corrections after multiplication by $d$, hence so does~\eqref{eq:uniform_corr}, each formal monomial giving one scaled translation.

For a positive multiple $e$ of $f$ to be chosen set $Y=Z^{p^{-e}\bmod m}$. Transform factors separately, including repetitions. At points and cosets lower $u_i$ to $-e$ by extracting the $p^{u_i+e}$-th root of the ratio. The inverse twist preserves field degrees and containment in $V$. For pairs lower the smaller of $u_i+fb,u_j+fc$ to $-e$. With $\delta_\gamma=f|i+b-j-c|$ this gives the differences $Y_l-Z_l^{p^{\delta_\gamma-e}}$, $1\le l\le 3$, up to units, assuming $\delta_\gamma-e\ge n_0$ as checked below. Transformations agree across choices, even for coincident actual monomials.

For a point or coset, $K_l(Y)$ belongs to the ideal of $p$ and its transformed differences. Modulo $p$ a unimodular character change fixes some coordinates to constants, leaving a reduced Laurent ring where vanishing implies identity. For a pair, $K_l(Y)$ equals $\Phi_{\delta_\gamma-e}(K_l)$ plus multiples of its differences. Replace coordinates successively in each monomial, using $u^{-1}-v^{-1}=-(u-v)/(uv)$ and $f\mid\delta_\gamma-e$. Treating the second triple as independent bounds term counts regardless of gap. The product $\Phi_{\delta_\gamma-e}(K_l)^\rho d$ has a correction by~\eqref{eq:witt_fwd}.

For $s$ exceptions take the least $p^b\ge\max(1,s(r+\rho+3M_1))$. Assign $r+\rho+3M_1$ factors of $K_l(Y)$ to each exception and expand accordingly, leaving surplus factors as multipliers. Terms containing $r$ factors $p$ vanish. Those containing $\rho$ copies of one forward summand give corrections after multiplication by $d$. Otherwise each exception supplies at least $3M_1$ differences, one repeated at least $M_1$ times. Apply transformed~\eqref{eq:uniform_corr} to this selection, the remaining factors acting as multipliers. Thus
\begin{equation}
  K_l(Y)^{p^b} d_{i\nu}
  \label{eq:K_pb}
\end{equation}
has a correction, likewise for $d_i$ under the first hypothesis. The empty case uses $1\in I$. The bound on $p^b$ precedes $e$ and is independent of $m,\alpha$, and actual gaps.

\emph{Primitive character.}---Choose a nonzero Laurent relation on $V$. Some primitive $(1,t,t^2)$ separates its exponents by dot product since only finitely many roots are excluded. Choose unimodular character coordinates with this last degree. The extreme coefficients are monomial units, so the last coordinate and its inverse are integral over the other two. Their image has dimension at most one. Repeat there with $(1,t)$. Successive monic reductions make $k[V]$ finite over the Laurent ring of the remaining primitive character $W$.

Represent multiplication by $Y_j$ on module generators by a matrix over this ring. If the matrix is $A_j$, multiplying the generator relations by $\adj(Y_j I-A_j)$ shows that the monic polynomial $F_j(T,W)=\det(TI-A_j)$ annihilates every generator and hence satisfies $F_j(Y_j,W)\cdot 1=0$ in $k[V]$. Lift and take a fixed power into $(K_l)$ by Lemma~\ref{lem:eff_alg}. Raising to $1+(\#l)p^b$ forces some $K_l^{p^b}$ in every term, giving bounded representations
\begin{equation*}
  F_j^{\mathrm{int}}(Y_j,W(Y)) = \sum_l Q_{jl}(Y) K_l(Y)^{p^b}
\end{equation*}
monic in the first argument. Take the least positive multiple $e$ of $f$ with $e\ge r-1$, $p^{e-r+1}\ge r\max_j\deg_T F_j^{\mathrm{int}}(T,W)$. Thus $M_1,p^b$, and these degrees give $e_*$ bounding $e$ solely from formal data. With $J_*,e_*,n_0$ fixed,~\eqref{eq:x_thresh} guarantees $\delta_\gamma-e\ge n_0$.

\emph{One final direction.}---Set $\xi=\alpha^{p^{-e}}$, $c=[W(\xi)]$, $w_0=1-W(Y)/c$. Since $f\mid e$, we have $\xi\in V$. Monicity gives a nonzero specialization $\bar F_j^{\mathrm{int}}(T,\bar c)=(T-\xi_j)^{a_j} G_j(T)$ with $1\le a_j\le\deg_T F_j^{\mathrm{int}}$, $G_j(\xi_j)\neq 0$. Modulo $(w_0,K_l(Y)^{p^b}:l)$ the product $(Y_j-[\xi_j])^{a_j}\widetilde G_j(Y_j)$ lies in $p$ times the quotient for any lift. Its $r$-th power vanishes. In $Y_j^{p^e}-[\alpha_j]$ expanded about $[\xi_j]$ the constant cancels and $v_p\binom{p^e}{k}\ge e-v_p(k)\ge r$ for $1\le k<p^{e-r+1}$ by $k\binom{p^e}{k}=p^e\binom{p^e-1}{k-1}$. Thus the difference is divisible by $(Y_j-[\xi_j])^{ra_j}$, giving
\begin{equation}
\begin{aligned}
  D_0 &= \prod_j\widetilde G_j(Y_j)^r,\qquad D_0([\xi])\in O^\times,\\
  D_0\bigl(1-Y_j^{p^e}/[\alpha_j]\bigr) &= w_0 B_j + \sum_l C_{jl} K_l(Y)^{p^b}.
\end{aligned}
\label{eq:final_dir}
\end{equation}
These expansions and division of $F_j^{\mathrm{int}}(T,W)-F_j^{\mathrm{int}}(T,c)$ by $W-c$ bound representation sizes independently of the target.

Since $Y_j^{p^e}=Z_j$, multiply $x_0$ by $D_0$ and subtract the indicated corrections. The remaining syndrome is $(1-U)G$ with $U=W(Y)/c$, $G=\sum_j B_j d_j$. Execute $U^i$ copies for $0\le i<m$. After $i$ copies only $(1-U^i)G$ remains. Since $\xi_i^m=1$ implies $c^m=U^m=1$ and $U$ acts as one on target, the syndrome closes with unit target multiplier $mD_0([\xi])$.

\emph{Costs.}---Only forward depth grows with $m$, at most $C(1+x^6)$. All formal supports, ordinary summand counts, and inverse nesting depths are bounded. Inverse operations and the final sum retain two ends and multiply length by at most $Cm$. Thus peak is at most $b_0+Cw(1+x^6)$ and length at most $(1+n_*)(2m)^C\exp(C(1+x^6))$ for enlarged bounded $C$.

For~\eqref{eq:closure_term} execute~\eqref{eq:K_pb} separately for every term with identical certificate, $e,W,D_0$. Only the active term pays the depth cost with weight $\le c_{\mathrm{term}}$. Completed corrections each leave at most $c_{\mathrm{term}}|\supp(K_l(Y)^{p^b})|$ defects independently of depth. They cost $Cw$ in total and the active term costs $b_0+C(1+x^6)$. Execute $x_0$ whole. The final repetition retains two ends of weight at most $2|G|\le Cw$. Length gains at most a bounded multiple of $1+w$. Enlarging $C_0$ absorbs these elementary functions of the formal bound and all thresholds including~\eqref{eq:x_thresh}, proving~\eqref{eq:closure_plain}--\eqref{eq:closure_term} since $x^6=m^{6/H}$.

Below threshold multiply $x_0$ by $\prod_{i=1}^3\sum_{j=0}^{m-1}(Z_i/[\alpha_i])^j$. Each difference telescopes to zero and the target gains the unit $m^3$. There are $m^3$ copies of length at most $n_*$, each leaving weight $\le 6\max(1,c_{\mathrm{term}})w$. Thus $C_{\mathrm{term}}=6\max(1,c_{\mathrm{term}})$ works even at $m=1$.
\end{proof}

\emph{Active variables.}---Contract an ideal $J\subset O[Y^{\pm 1}]$ of reduced support dimension at most one along $Z_i\mapsto Y_i^{h_i}$ on participating indices for finitely many fixed tuples $(h_i)$. The quotient embeds into $O[Y^{\pm 1}]/J$ even after reduction since injections detect nilpotence. Dimension stays at most one by transcendence degree on components. Fix expressions for the generator images in $J$. Applying $\Phi_j$ gives translations $Z_i=Y_i^{h_i p^j}$ with only coefficients twisted by $\varphi^j$ in the new presentation. They lie in a finite Witt ring, giving a finite table. Targets map by the same powers. Only participating translations undergo inverse powers.

\emph{Rate consequence.}---Suppose $b_0,w,\log(1+n_*)=O(z)$, $z\ge 1$. Allow also polynomially many concatenations of closed words, which add $O(\log(2L))$ to logarithmic length and no peak. By~\eqref{eq:closure_term}, $\log(2m)\le H(2m)^{1/H}$ and the bound $m^3<U_H^3$ in the small case give, for some fixed integer $C$,
\begin{equation*}
  b_{\mathrm{end}}+\log(1+n_{\mathrm{end}}) \le O(\log(2L)) + \calT(CH)(z+m^{6/H}).
\end{equation*}
Indeed the enlarged tower absorbs $O(1+U_H^3+HU_H)$ without changing the original threshold. For cubes $z=1+s$, choosing $H\ge\max(100,6/\varepsilon)$ absorbs $\log L=s\log p+\log m$ into $O_\varepsilon(1+s+m^\varepsilon)$. For $z=O(\log(2L))$, $m\le L^{a'}$ at large $L$, take $h=\log_2^* L$, $H=\lfloor h/(2C)\rfloor$. Eventually $H\ge 100$, $CH\le h-3$, so $\calT(CH)\le E_{h-2}<\log_2 L$. The bound is $O((\log L)^2 L^{6a'/H})$. Since $2+L\le 2^L$ for $L\ge 2$, $h+1\le\ell(L)\le h+2$. Also $h\le 3+\log_2\log_2 L$ for large $L$, by applying $\log_2^* y\le 1+\log_2 y$ after two logarithms. Thus $h\log\log L=o(\log L)$, giving $A L^{C'/\ell(L)}$. A larger prefactor covers bounded sizes including $L=1$.

\section{Symplectic Modules over Truncated Witt Rings and the Linear-Peak Normalization Dictionary}
\label{app:witt}

\emph{Proof strategy.}---This appendix converts the local Pauli check complex of any 3D strictly TI finite-Abelian stabilizer code over $O=W_r(\overline{\FF}_p)$ into curve-supported boundary relations with linear primary-depth cost. Codimension-one reflexivity of the syndrome image $B$ confines its defect module $C=B^{**}/B$ to dimension at most one; maximal Cohen--Macaulay hull gluing yields the local coisotropic inclusions $(K'_0)^\perp\subseteq K_0$ (Proposition~\ref{prop:witt_K0}) and $(K'_{d'})^\perp\subseteq K_d$ (Proposition~\ref{prop:witt_Kd}). Embedding smooth flat $O$-lifts of the normalized curves into $C$ (Proposition~\ref{prop:norm_embed}) then produces a Frobenius normalization dictionary whose depth-first ancestor telescoping realizes every boundary relation at primary depth $p^j$ with $O(1+j)$ bounded-weight summands, peak, and log-length (Proposition~\ref{prop:dict}).

\subsection{Prime decomposition, thick blocks, and boundary relations}
\label{app:witt_blocks}

Our goal is $S\subseteq W\subseteq S^\perp$, $W^\perp\subseteq W$, so $W/S$ is coisotropic in $\Hilb=S^\perp/S$ by $(W/S)^\perp=W^\perp/S$. Chinese remainder idempotents modulo the exponent $N$ split $P_{\mathrm{f}}$ and every subgroup. Pairing orders divide both argument orders, so different parts are orthogonal. Projecting checks preserves syndrome support on paths in one part.

Fix a part of exponent $p^r$. Write $k=\overline{\FF}_p$, $O=W_r(k)$, $\rho=p^{r-1}$, and $[\cdot]$ for Teichm\"uller lifts. Over $R=O[X_1^{\pm 1},X_2^{\pm 1},X_3^{\pm 1}]$ the check columns and syndrome map give
\begin{equation*}
  R^a \xrightarrow{\sigma} P = \bigoplus_j (R/p^{e_j})^2 \xrightarrow{\epsilon} F = R^a,\qquad \epsilon\sigma=0.
\end{equation*}
Primes denote transport by $X_i\mapsto X_i^{-1}$ and stars denote linear duals. In dual cyclic bases $P,P'$ pair by $\sum_j p^{r-e_j}(x_j z'_j - z_j x'_j)$, absorbing unit factors in the bases. Since $\ann(p^e)=p^{r-e}R\simeq R/p^e$, this gives an inverse $\lambda:(P')^*\to P$ with $\lambda(\epsilon')^*=\pm\sigma$ by adjunction. Finite group rings are $O$-free. The identity coefficient gives the physical pairing. Testing all translates extracts every coefficient, pairing inverse blocks.

Put $B=\im\epsilon$, $D=B^{**}$, $C=D/B$, with $E:P\to D$ induced by $\epsilon$. The hypersurface $R=W(k)[X^{\pm 1}]/(p^r)$ is three-dimensional Gorenstein with sole associated prime $(p)$. Over a localization $A$ of dimension $d$, a nonzero finite module $V$ has last nonzero $\Ext^i_A(V,A)$ at $i=d-\operatorname{depth}V$. Indeed the two-term hypersurface resolution shifts Ext into the regular ambient ring up one degree by change of rings. There the last degree equals projective dimension by minimality and Nakayama, hence $d+1-\operatorname{depth}V$ by Auslander--Buchsbaum~\cite{Matsumura1986,BrunsHerzog1998}.

For maximal Cohen--Macaulay (MCM) $V$, each next parameter $u$ is regular on ring, module, and dual. Applying $\Hom(V,-)$ to multiplication by $u$ gives $V^*/uV^*=(V/uV)^*$ by Ext vanishing. Iterate over the successive Gorenstein quotients. The dual is MCM and evaluation is an isomorphism modulo parameters by exact zero-dimensional duality (first on the simple module by the one-dimensional socle, then by composition series)~\cite{BrunsHerzog1998}. Nakayama gives surjectivity upstairs and zero kernel since regularity on the bidual preserves the kernel under reduction.

Coordinates separate $B$, giving $B\hookrightarrow D$. The kernel of $D\to F$ vanishes at $(p)$ by exact duality, hence everywhere since $D$ embeds in a free module. At height one $B\subset F$ is zero or MCM, thus reflexive. Hence $\dim\supp C\le 1$. A finite dual is a kernel between finite free modules. The image has depth at least one in positive dimension, so the depth lemma gives the dual depth at least $\min(2,d)$. Thus $D$ is MCM off the closed points.

For $\Gamma=qM$, $q=p^s$, $p\nmid[\ZZ^3:M]$, the $X_i^q$ generate $\ZZ^3/M$ of exponent $m$. Its order is invertible, so character averaging splits its group ring over $O$, with eigenvalues $[t_i]^q$, $t^v=1$ for $v\in M$, since $q$-th powering permutes characters. Residue monomials modulo $q$ form a free basis over this ring. For rectangles of size $L=\max_i L_i$, write $L_i=q_i m_i$, $q_i=p^{s_i}$, $p\nmid m_i$ and split separately with $t_i^{m_i}=1$. In both cases the block is
\begin{equation}
  A/I,\qquad A=R_{\frn},\qquad \frn=(p,X_i-[t_i]:1\le i\le 3),\qquad
  I=(u_i)_i,\qquad u_i=1-(X_i/[t_i])^{q_i}.
  \label{eq:block_def}
\end{equation}
Here $q_i=q$ for $qM$. The equations are monic up to units with unit constant terms in separate variables, hence regular in any order. The unique reduced root is $t$, so the quotient is local zero-dimensional Gorenstein. Inversion identifies inverse parameters up to units, including at self-inverse points.

Subscripts $t,I$ denote localization (often suppressed) and subsequent reduction. Then $\im\sigma_I\subseteq K_0:=\ker E_I\subseteq\ker\epsilon_I$. A lift $x\in P_t$ represents a member of $K_0$ exactly when
\begin{equation}
  Ex=\sum_i u_i d_i,\qquad d_i\in D_t,\qquad
  \sum_i u_i c_i=0\text{ in }C_t,\qquad c_i=d_i\bmod B_t.
  \label{eq:K0_rel}
\end{equation}
Every such relation lifts since the sum belongs to $B_t$. Changing lifts changes it by $IB_t=E(IP_t)$. Thus $E$ maps $K_0$ onto $(B_t\cap ID_t)/IB_t$ with kernel the image of $(\ker\epsilon)_t$.

\begin{proposition}
\label{prop:witt_K0}
For all thicknesses, $(K'_0)^\perp\subseteq K_0$, with~\eqref{eq:K0_rel} attainable for every element on the left using $c_i\in T_t=H^0_{\frn}(C_t)$, the submodule killed by powers of $\frn$.
\end{proposition}

\begin{proof}
At $(p)$ exact duality gives $(F')^*\twoheadrightarrow(D')^*$, so commutativity gives $E\lambda(E')^*=0$ there, hence everywhere as $D\subset F$. Locally $\Ext^1_A(D,A)$ has finite length since $D$ is MCM off the closed point, and higher Ext vanishes by depth. Use its generators as components of an extension by a finite free $J$,
\begin{equation*}
  0\to J\xrightarrow{j} G\xrightarrow{\pi} D\to 0.
\end{equation*}
The connecting map from $J^*$ is onto, so positive Ext of $G$ into $A$ vanishes, making $G$ MCM. Each $A/p^{e_j}$ is a three-dimensional hypersurface, so $P$ is MCM. Hence $\Ext^1_A(P,J)=0$ and $E$ lifts to $H:P\to G$. Repeat on the inverse side.

Over $A$ we have
\begin{equation}
  H\lambda(H')^* = j A_1 + A_2 (j')^*,\qquad
  A_1:(G')^*\to J,\qquad A_2:(J')^*\to G.
  \label{eq:H_gluing}
\end{equation}
Indeed the extensions split locally on the punctured spectrum. The $(D')^*\to D$ corner vanishes, leaving the row into $J$ and the column from $(J')^*$. Solutions differ uniquely by $(T(j')^*,-jT)$ since $j$ is injective and $(j')^*$ locally onto. Their difference cocycle lies in the free sheaf $\Hom((J')^*,J)$, whose punctured $H^1$ equals second local cohomology, zero by depth three. Thus solutions glue. Their coefficient modules are sums of $(G')^{**}\simeq G'$ and $G$. Depth kills local cohomology in degrees zero and one, giving unique extension across the closed point. The residual difference has closed-point image in $G$, hence vanishes.

For $x_I\in(K'_0)^\perp$ the paired functional factors through $\im E'_I$ and extends to $D'_I$ by exact duality. Pullback along $\pi'_I$ yields $x_I=\lambda_I(H'_I)^* f_I$, $f_I j'_I=0$. Lift $f_I$ to $f\in(G')^*$ by MCM duality, so $(j')^* f=\sum_i u_i a_i$. For $x=\lambda(H')^* f$, applying $\pi$ to~\eqref{eq:H_gluing} gives~\eqref{eq:K0_rel} with $d_i=\pi A_2 a_i$. Modulo $jJ+HP$,~\eqref{eq:H_gluing} kills $A_2(j')^*$. Thus the $c_i$ lie in the image in $G/(jJ+HP)=C_t$ of $\coker(j')^*=\Ext^1_A(D',A)$, of finite length.
\end{proof}

Define $K_d$ by requiring some~\eqref{eq:K0_rel} with all $c_i\in T_t+\frn^d C_t$. It contains stabilizers, $\frn^d K_0$, and $(K'_0)^\perp$.

\begin{proposition}
\label{prop:witt_Kd}
Fix depths $d,d'$ at finitely many points and inverses, zero elsewhere. For sufficiently large $\min_i q_i$,
\begin{equation}
  (K'_{d'})^\perp\subseteq K_d.
  \label{eq:Kd_incl}
\end{equation}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:witt_K0} on the inverse side $K'_{d'}\supseteq K_0^\perp$. Thus $x_I$ on the left belongs to $K_0$ by biduality. Fix~\eqref{eq:K0_rel}. For $a\in\frn^{d'}$, $ax_I\in(K'_0)^\perp$ since $\frn^{d'}K'_0\subseteq K'_{d'}$. Compare with its representation from Proposition~\ref{prop:witt_K0}. The lifts differ by $\sum u_i y_i$, so subtracting and adjusting by $Ey_i$ gives $\sum u_i z_i=0$ in $D_t$, with $z_i$ mapping to $a\bar c_i$ in $\bar C=C_t/T_t$.

Choose $l$ with $\frn^l$ killing the extension class. For $b\in\frn^l$ pullback along $b\,\mathrm{id}_D$ splits, giving one lift $D\to G$ for all $z_i$. The lifted relation is a Koszul boundary since the parameters are regular on $G$. Its entries belong to $IG$, so $bz_i\in ID_t$ and $\frn^{l+d'}\bar c_i\subseteq I\bar C$.

For $p$-powers $q\ge\rho$,
\begin{equation}
  1-U^q = 1-\bigl(1-(1-U)^{q/\rho}\bigr)^\rho \in \bigl((1-U)^{q/\rho}\bigr).
  \label{eq:p_precision}
\end{equation}
Indeed $U^{q/\rho}\equiv 1-(1-U)^{q/\rho}\bmod p$, and each $p$-th power improves precision by one digit by binomial expansion. Hence $I\subseteq\frn^v$, $v=\min_i q_i/\rho$. If $\bar C\neq 0$, absence of closed-point torsion gives by prime avoidance a regular $b_*\in\frn^{l+d'}$ on $\bar C$. Artin--Rees~\cite{Matsumura1986} yields
\begin{equation*}
  b_*\bar c_i \in b_*\bar C\cap\frn^v\bar C \subseteq b_*\frn^{v-c_*}\bar C \qquad(v\ge c_*)
\end{equation*}
for fixed $c_*$. Cancel for $v\ge c_*+d$. If $\bar C=0$ nothing is required. Maximize over exceptional points and use Proposition~\ref{prop:witt_K0} elsewhere.
\end{proof}

\subsection{Uniform presentations and physical paths}
\label{app:witt_pres}

Translate and scale paths over $O$ termwise without increasing support. Completed copies contribute only their summed endpoint syndrome. Each fixed vector in $B$ has a fixed Laurent preimage executable term by term.

Over $O[X^{\pm 1}]$, bounded matrix sizes and degrees bound kernel generator counts and degrees, and solution degrees for solvable systems with bounded data. Modulo $p$ use Lemma~\ref{lem:eff_alg}, adjoining inverse variables and relation multipliers. For kernels, a generic linear change makes a maximal nonzero minor monic up to scale in the last variable. Lift each free basis vector times the minor by the negative adjugate formula. Subtract multiples to reduce free entries modulo the minor. Vanishing remainders of the pivot numerators give by coefficient comparison a bounded system in one fewer variable. Its generators lift by division and, with the subtracted columns, generate the kernel. Rank zero and constant minors are immediate.

For $Ax=0$ lift reduced kernel generators to $V$, write $AV=pD_1$ and $x=Vy+pz$. Solve $D_1 y+Az=0\bmod p^{r-1}$, lift the generators, and add arbitrary top digits before applying $(V,p\,\mathrm{id})$. For $Ax=b$ first subtract a lifted reduced solution $x'$ and use right side $(b-Ax')/p$ in the smaller system. Induct through the fixed $r$ layers.

In a fixed presentation with relation matrix $V_0$, lift letters mapping into $C$ to $D$ by a linear map $\tau$. Generate relations $\sum v_i c_i=0$ by solving
\begin{equation}
  \sum_i v_i x_i = V_0 z.
  \label{eq:pres_rel}
\end{equation}
Retain $z$. Columns of $\tau V_0$ have fixed preimages, giving bounded paths. Localization preserves generators by exactness.

Let $\psi$ act by Witt Frobenius $\varphi$ on coefficients and $p$-th powers on variables. If $\psi J\subseteq J$ and $Jd\subseteq B$ for fixed ideal $J$ and $d\in D$, each fixed $K\in J$ gives $\psi^j(K)d$ with peak and log-length $\log(1+n)$ both $O(1+j)$. Include $K$ among generators. Expand each substituted generator in them once and apply $\psi^{j-1}$. This calls boundedly many scaled translates at level $j-1$, with bounded endpoint weights since substitution preserves term counts. Each level adds bounded peak and multiplies length by a bounded factor.

\subsection{Embedding the normalized curves}
\label{app:witt_embed}

\begin{proposition}
\label{prop:norm_embed}
For some fixed $a_0=p^{h_0}\ge\rho$, $Y_i=X_i^{a_0}$, $R_0=O[Y_i^{\pm 1}:1\le i\le 3]$, there is an $R_0$-linear injection with finite-length cokernel
\begin{equation}
  \iota:\calN = \bigoplus_{\alpha,l} S_\alpha/p^{e_{\alpha l}} \hookrightarrow C.
  \label{eq:norm_embed}
\end{equation}
Here $S_\alpha$ is a smooth flat $O$-lift of a normalized affine support curve, with $Y_i$ acting by $b_i^{a_0}$ for lifted coordinate units $b_i$. For fixed depths supported at finitely many points,
\begin{equation}
  T_t+\frn^d C_t \subseteq T_t\oplus\calN_t \subseteq C_t.
  \label{eq:norm_depth}
\end{equation}
\end{proposition}

\begin{proof}
Affine curve normalization is finite and smooth over perfect $k$. Lift through each square-zero coefficient extension~\cite{Liu2002,GrothendieckSGA1}. The obstruction to a flat lift lies in second Ext from the cotangent complex into the extension ideal and vanishes since smooth affine differentials are projective and represent that complex in degree zero. The lift remains smooth by flatness and smooth fibers. Choose constant coordinates as Teichm\"uller units. Formal smoothness~\cite{Liu2002,GrothendieckSGA1} with coefficient twist $\varphi$ lifts absolute Frobenius to $\phi$. Since $\phi(b_i)\equiv b_i^p\bmod p$, the precision estimate in~\eqref{eq:p_precision} gives $\phi(b_i^{a_0})=b_i^{p a_0}$, compatible with $\psi$ on $R_0$.

Both $R_0\to S_\alpha$ and $\phi$ are finite modulo $p$ by finite normalization and finiteness of Frobenius over $k$, hence finite by lifting generators through the $p$-layers. Reduced Frobenius is locally free by torsion-freeness over fields or discrete valuation rings. Lift local bases. On each $p^i/p^{i+1}$ layer the basis map is the reduced one by $O$-flatness and $\phi(p)=p$. Induction gives finite flatness of $\phi$, also on $S_\alpha/p^e$.

At a curve prime $\frl$, $(R/\Ann C)_{\frl}$ is Artinian local with residue field the curve function field. Formal smoothness lifts the generic map from $S_\alpha$ to this ring through its nilpotent radical. Elements outside $(p)$ map to units, giving an action of $S_{\alpha,(p)}$. The images of $b_i$ differ from $X_i$ by nilpotents. A common $p$-power kills the differences modulo $p$, then raising to $\rho$ gives equality. Enlarge $a_0$ accordingly so the $R_0$-actions agree. Since $S_{\alpha,(p)}$ has maximal ideal generated by $p$, it is an Artinian chain ring. A composition series of $C_{\frl}$ over the first ring has factors the same residue field, so it is finite over the chain ring. Elementary divisors give the generic cyclic decomposition in~\eqref{eq:norm_embed}.

The finite power inclusion $R_0\subset R$ is bijective on spectra by pure inseparability modulo $p$, so localizations correspond. Invert elements outside the union of coarse curve primes. The support there consists of these finitely many maximal points, so Chinese remaindering combines the generic isomorphisms. Finite presentation permits clearing a common denominator in $\Hom$. The resulting map has zero-dimensional kernel and cokernel. Each source $p$-layer is a sum of curve domains without finite-length submodules, so the kernel vanishes and $\calN_t\cap T_t=0$. A power of the coarse maximal ideal kills the local cokernel. Its extension has radical $\frn$, so $\frn^d C_t\subseteq\calN_t$ for large $d$ there. This proves~\eqref{eq:norm_depth}.
\end{proof}

\subsection{A normalization dictionary with linear peak}
\label{app:witt_dict}

\begin{proposition}
\label{prop:dict}
Fix a summand $S_1=S_\alpha/p^e$, active axes, and $p$-powers $h_i$ from a finite list. Put $v_i=1-(Y_i/[t_i]^{a_0})^{h_i}$, $I_*=\ker(R_0\to S_1)$. Relations on $(\psi^j v_i)_i$ in $S_1$ have $R_0$-generators whose images under $\iota$ lift to seeds
\begin{equation}
  \epsilon x_0 = \sum_i \psi^j(v_i) d_i,\qquad d_i = \sum_\nu d_{i\nu}.
  \label{eq:dict_seed}
\end{equation}
Each $d_i$ has $O(1+j)$ bounded-weight terms. The seed and preimages of each $\psi^j(K)d_{i\nu}$ for fixed $K\in I_*$ have peak and log-length $O(1+j)$ uniformly in $t$.
\end{proposition}

\begin{proof}
Let $R_*$ be the image of $R_0$ in $S_1$. Choose $R_0$-generators $g_i$ including $1$. For fixed sufficiently large $c_0$,
\begin{equation*}
  M = R_* + \sum_i R_0\phi^{c_0} g_i,\qquad E_* = M/R_*
\end{equation*}
give $\phi M\subseteq M$ by expanding $\phi g_i$ and applying $\phi^{c_0}$. Generically the reduced coordinate field contains all $a_0$-th powers in the function field. Thus $\phi^{h_0} v$ is a localized coordinate element plus $pv_1$. Denominators remain units under $\phi$. Repeat on successive remainders until $p^e=0$. Hence $E_*$ vanishes generically and has finite length.

The induced $\Phi$ preserves each point summand $E_z$ since $\psi(\frm_z^n)R_0$ has radical $\frm_z=(p,Y_i-[z_i])$ for $n>0$. Set $L_z=\bigcap_{n\ge 0}\Phi^n E_z$. Images are $O$-submodules since $\varphi$ is invertible. Finite $O$-length gives stabilization and bijectivity there since twists preserve length. Choose cyclic direct-sum generators $\bar h_\nu$ of these images with annihilators $(p^{d_\nu})$ over $O$ and points $z(\nu)$. The matrix of $\Phi$ after coefficient Frobenius has entries in a common finite Witt ring. Thus generator orbits are finite, hence periodic by injectivity. Take a common period $f$, so $\Phi^f\bar h_\nu=\bar h_\nu$. By~\eqref{eq:p_precision} enlarge $f$ by a multiple until $(1-U_{\nu i}^b)E_{z(\nu)}=0$, where $b=p^f$, $U_{\nu i}=Y_i/[z(\nu)_i]$.

Lift to $h_\nu\in M$, so $\phi^f h_\nu = h_\nu + P_\nu\cdot 1$, $P_\nu\in R_0$. On the free dictionary $\calD$ define linear $\eta:\calD\to M$ and $\Psi=\psi^f$-semilinear $F_0$ by
\begin{equation*}
  \eta e_0 = 1,\qquad \eta e_\nu = h_\nu,\qquad
  F_0 e_0 = e_0,\qquad F_0 e_\nu = e_\nu + P_\nu e_0.
\end{equation*}
Then $\eta F_0=\phi^f\eta$ and, counting terms,
\begin{equation}
  D_{\nu,n} = F_0^n e_\nu = e_\nu + \sum_{j<n}\Psi^j(P_\nu)e_0,\qquad
  |D_{\nu,n}| = O(1+n),\qquad |D_{\nu,n+1}-D_{\nu,n}| = O(1).
  \label{eq:dict_D}
\end{equation}
For $j\ge j_0$ with $j_0-c_0$ beyond stabilization, $\phi^j g_i\bmod R_*\in\bigoplus L_z$, hence $\phi^j g_i\in\eta\calD$.

\emph{One-step reduction.}---For $r_0=a e_0+\sum a_\nu e_\nu\in\ker\eta$, the coefficient $\Psi(a_\nu)$ in $F_0 r_0$ acts on $E_{z(\nu)}$ by $\varphi^f(a_\nu([z(\nu)]))$ since $U_{\nu i}^b=1$ there. As $\eta F_0 r_0=0$, cyclic independence puts this scalar in $(p^{d_\nu})$. Subtracting the point value variable by variable gives
\begin{equation*}
  \Psi(a_\nu)\in\bigl(p^{d_\nu},1-U_{\nu 1}^b,1-U_{\nu 2}^b,1-U_{\nu 3}^b\bigr).
\end{equation*}
Represent $p^{d_\nu} h_\nu,(1-U_{\nu i}^b)h_\nu\in R_*$ by $Q_\nu,Q_{\nu i}$. Eliminating the $e_\nu$ leaves $I_* e_0$. Thus $F_0 r_0$ is generated by coordinate, torsion, and directional relations
\begin{equation}
  K e_0,\qquad p^{d_\nu} e_\nu - Q_\nu e_0,\qquad
  (1-U_{\nu i}^b)e_\nu - Q_{\nu i} e_0,
  \label{eq:dict_rel}
\end{equation}
for fixed generators $K$ of $I_*$. Do this only for fixed generators of $\ker\eta$, using Appendix~\ref{app:witt_pres} for bounded expressions of bounded-degree relations in them.

\emph{Execution.}---For each $g$ among the $g_i$ lift $\iota(g\eta(-))$ linearly to $\tau:\calD\to D$. We execute $\tau F_0^n r_0$, starting with fixed preimages at level zero. Coordinates use Appendix~\ref{app:witt_pres} since $\Psi I_*\subseteq I_*$. For torsion, $F_0 r_0-r_0\in I_* e_0$. Execute $r_0+\sum_{j<n} F_0^j(F_0 r_0-r_0)$ in order. Total endpoint weight is $O(1+n)$ and length $\exp O(1+n)$.

For a directional relation set $Q=Q_{\nu i}$, $U=U_{\nu i}$, $V_j=U^{b^j}$, $r_0=(1-V_1)e_\nu-Qe_0$, $S_k(V)=\sum_{i=0}^{k-1}V^i$. Direct subtraction gives
\begin{equation*}
  F_0 r_0 - S_b(V_1) r_0 = A_0 e_0,\qquad
  A_0 = (1-V_1^b)P_\nu - \Psi Q + S_b(V_1)Q \in I_*,
\end{equation*}
where membership follows by applying $\eta$. Thus $R_n=F_0^n r_0$ satisfies
\begin{equation*}
  R_n = \sum_{k=0}^{b-1} V_n^k R_{n-1} + \Psi^{n-1}(A_0)e_0,\qquad
  R_{n-1} = (1-V_n)D_{\nu,n-1} - \Psi^{n-1}(Q)e_0.
\end{equation*}
Execute depth first in increasing $k$, correcting last. At level $j$ with multiplier $T_j$, copy $k$ has multiplier $T_{j-1}=T_j V_j^k$. Earlier copies sum to $(T_j-T_{j-1})D_{\nu,j-1}-T_j S_k(V_j)\Psi^{j-1}(Q)e_0$. The second term costs $O(1)$ per level. Over ancestors $l,\dots,n$ the first terms telescope to
\begin{equation}
  T_n D_{\nu,n-1} - T_{l-1} D_{\nu,l-1} + \sum_{j=l}^{n-1} T_j(D_{\nu,j-1}-D_{\nu,j}).
  \label{eq:dict_telescope}
\end{equation}
By~\eqref{eq:dict_D} this costs $O(1+n)$. A correction adds one level's $b$ completed copies and its own prefix, each $O(1+n)$. Leaves add bounded prefixes. Applying $\tau$ costs a constant factor. Length satisfies $n_j\le b n_{j-1}+C^{j+1}$ for fixed $C\ge 2$, hence $\log(1+n_j)=O(1+j)$. By~\eqref{eq:dict_rel} general generators need boundedly many calls one level lower, since substitution preserves multiplier term counts. Endpoints total $O(1+n)$.

\emph{Base change.}---Generate $\ker_{S_1}(v_i)_i$ over $R_0$ by~\eqref{eq:pres_rel} in the $g_i$ presentation. Flat base change along $\phi^j$ gives
\begin{equation*}
  \ker_{S_1}(\phi^j v_i)_i = S_1\,\phi^j\bigl(\ker_{S_1}(v_i)_i\bigr).
\end{equation*}
Tensoring and localization preserve exactness at the row source. Expand external multipliers in the $g$ used for $\tau$.

For $j\ge j_0$ write $j=J+nf$, $j_0\le J<j_0+f$. For each generating tuple $x_i$ express $\phi^J x_i$ by $\widetilde x_i\in\calD$ using fixed expressions for $\phi^J g_i$ and applying $\psi^J$ to coefficients. Then $r_0=\sum_i\psi^J(v_i)\widetilde x_i\in\ker\eta$ has bounded degree. Executing $\tau F_0^n r_0$ gives~\eqref{eq:dict_seed} with $d_i=\tau F_0^n\widetilde x_i$. By~\eqref{eq:dict_D} each term is a scaled translate of a fixed letter lift $d$. Since $I_* d\subseteq B$ and $\psi I_*\subseteq I_*$, Appendix~\ref{app:witt_pres} gives the asserted path for each term separately. For $j<j_0$ solve~\eqref{eq:pres_rel} directly with the actual bounded parameters and lifts of $\iota(g_i)$, also annihilated modulo $B$ by $I_*$.
\end{proof}

\section{Proof of Theorem~\ref{thm:barrier}: Assembly, Descent, Periodic Lattices, Coprime Covers, and Parameter Optimization}
\label{app:assembly}

\emph{Proof strategy.}---Combining the closure engine of Appendix~\ref{app:certificate} with the Witt-ring dictionary of Appendix~\ref{app:witt}, we assemble coisotropic subgroups across bounded thicknesses (Sec.~\ref{app:assembly_simple}) and large minimum thicknesses with unrestricted axis ratios (Proposition~\ref{prop:large_thick}), construct single nontrivial low-barrier logicals on strongly anisotropic thin rectangles (Sec.~\ref{app:assembly_rect}), descend faithfully flatly from $O$ to $\ZZ/p^r$ across bounded-Smith-ratio lattices and base quotients admitting coprime covers (Sec.~\ref{app:assembly_descent}), and optimize $H$ against $\log_2^* L$ (Sec.~\ref{app:assembly_opt}).

\subsection{Simple regimes}
\label{app:assembly_simple}

For Lemma~\ref{lem:closure}, contract the controlling ideal $J$ along $Z_i\mapsto Y_i^{h_i}$ on active axes, or similarly with $X_i$. The reduced quotient embeds in the original reduction, so dimension stays at most one by transcendence degree. The projected target remains a zero. After $\psi^j$ use $Z_i=Y_i^{h_i p^j}$ and twist coefficients by $\varphi^j$, raising target coordinates accordingly. Finite Frobenius orbits of coefficients and finitely many $h_i$ give finite tables. Pad by identities with equations $Z_i-1=0$. For $J=I_*$ use the contracted generators' pullbacks as $K$ in Proposition~\ref{prop:dict}. This supplies termwise inputs when translations have prime-to-$p$ exponent and act as block scalars. Closure preserves the target up to a unit.

If $C_t=0$,~\eqref{eq:K0_rel} requires only fixed global kernel generators. For bounded active thicknesses solve~\eqref{eq:pres_rel} on $C$ with $v_i=u_i$, contracting $\Ann_R C$ to $X_i^{q_i}$. Seeds and contracted relations on individual letter lifts have bounded preimages by Appendix~\ref{app:witt_pres}.

Nonzero $T_t$ occur only at finitely many closed associated primes. Choose by~\eqref{eq:p_precision} a common $p$-power $q_0$ making $1-U^{q_0}$ kill them for every $U=X_i/[t_i]$. For $q_i\ge q_0$ each $u_i$ acts by zero, so solve each coefficient independently. Lift generators to $d\in D_t$, clearing unit denominators so $d\in D$, $(1-U^{q_0})d\in B$. Repeat a fixed preimage along $U^{q_0}$ for $q_i/q_0$ copies to obtain $u_i d$, then along $U^{q_i}$ for $m_i$ copies (or $m$ for $qM$). Since $(U^{q_i})^{m_i}=1$ and $U^{q_i}=1$ on target, this closes and multiplies the target by the unit $m_i$, likewise for $m$. Completed copies telescope to two endpoints, giving $O(1)$ peak and $O(\log(2L))$ log-length under polynomial volume growth.

When $\max_i q_i<D_{\mathrm{big}}$ (which in particular covers every cube and reindexed $\Gamma=qM$ lattice with $q<D_{\mathrm{big}}$), executing the bounded-thickness closure above on all three axes at every target block $t$, together with global kernel generators, translates, and extended stabilizers $S_O$, generates a submodule $W_O\subseteq S_O^\perp$ containing $K_0(t)$ at every $t$. Proposition~\ref{prop:witt_K0} (which holds for all thicknesses) then directly yields $(W_O^\perp)_t=((W_O)_{t^{-1}})^\perp\subseteq(K'_0)^\perp\subseteq K_0(t)\subseteq(W_O)_t$, hence $W_O^\perp\subseteq W_O\subseteq S_O^\perp$, with $b_0,\log(1+n_*),w=O(1)$ entering Sec.~\ref{app:assembly_opt}.

\subsection{Large minimum thickness}
\label{app:assembly_large}

\begin{proposition}
\label{prop:large_thick}
For $\min_i q_i\ge D_{\mathrm{big}}$ with fixed threshold, closed words, translates, and stabilizers generate $W_O$ with $W_O^\perp\subseteq W_O\subseteq S_O^\perp$, where $S_O$ denotes extended stabilizers. Thickness ratios are unrestricted.
\end{proposition}

\begin{proof}
Localize each $S_1$ over $t$, retaining all branches. If $b_l$ is nonconstant, the quotient by $1-Y_l/[t_l]^{a_0}$ has uniformly bounded length. Modulo $p$ the fiber multiplicities sum to at most the degree of $b_l^{a_0}$ on the smooth projective model. Each of at most $r$ successive $p$-layers is a quotient of this reduction. All $1-Y_i/[t_i]^{a_0}$ belong to the quotient's Jacobson radical, whose power of order the length vanishes by Nakayama. Hence~\eqref{eq:p_precision} gives a fixed $p$-power $D_0>1$ such that for all $p$-powers $h_i\ge D_0$
\begin{equation}
  1-(Y_i/[t_i]^{a_0})^{h_i} \in (1-Y_l/[t_l]^{a_0}) S_{1,\mathrm{loc}}.
  \label{eq:large_thick_incl}
\end{equation}
Take $D_{\mathrm{big}}$ at least $a_0 D_0,q_0$ and the threshold of~\eqref{eq:Kd_incl} for~\eqref{eq:norm_depth} and inverse depths. Now $u_i\in R_0$, so relations in~\eqref{eq:norm_depth} split by summand.

Sort remaining thicknesses decreasingly, breaking at adjacent ratios at least $D_0$. Call the first group $H_0$, the rest $J_1$. Set
\begin{equation*}
  Q = \bigl(\min_{i\in H_0} q_i\bigr)/D_0 = a_0 p^j,\qquad
  h_i = q_i/Q\ (i\in H_0),\qquad h_l = 1\ (l\in J_1).
\end{equation*}
At most two internal ratios give $D_0\le h_i\le D_0^3$, and $q_l\mid Q$ for low axes. For $qM$ take all axes together.

Inflate low thicknesses to $Q$ in~\eqref{eq:dict_seed}. If some low $b_l$ is nonconstant,~\eqref{eq:large_thick_incl} allows each high basis vector at level zero, canceling its image with input $l$. Applying $\phi^j$ preserves these projections, hence the inflated kernel projects onto all high inputs. If all low coordinates are constant, their Teichm\"uller lifts and $a_0\mid q_l$ make the original low parameters zero on this summand. The high projections are exactly the high kernel, supplied by Proposition~\ref{prop:dict} omitting low axes. This includes $J_1=\varnothing$.

Use
\begin{equation}
  1-(X_l/[t_l])^Q = u_l S_{Q/q_l}\bigl((X_l/[t_l])^{q_l}\bigr).
  \label{eq:geom_sum}
\end{equation}
Multiply each low coefficient and its lift by this geometric sum in $R_0$. The resulting original relation has unchanged high projection and its sum in $D_t$ equals~\eqref{eq:dict_seed}, so the seed represents precisely its class modulo $IB_t$. Close the inflated seed directly. The geometric sum needs neither inversion nor separate physical execution. Subtract to remove high inputs and recurse on the strictly smaller $J_1$.

On rectangles $X_i^{Qh_i}$ acts by $[t_i]^{Qh_i}$ on target and has order $m_i$ since $Qh_i/q_i$ is a $p$-power. Thus
\begin{equation}
  m_{\mathrm{act}} = \operatorname{lcm}_{i\ \mathrm{active}} m_i \le \prod_i m_i \le L^3.
  \label{eq:m_act}
\end{equation}
For $qM$ use $m$. Section~\ref{app:assembly_simple} gives closure, after which block idempotents and local unit inverses act by group-ring multiplication. With $T_t$ and the global kernel this generates at least $K_d$ by~\eqref{eq:K0_rel} and~\eqref{eq:norm_depth}. Hence $(W_O^\perp)_t\subseteq(K'_{d'})^\perp\subseteq K_d\subseteq(W_O)_t$ by~\eqref{eq:Kd_incl}. All generators are closed.
\end{proof}

\subsection{Rectangles with small minimum thickness and unbounded ratios}
\label{app:assembly_rect}

Sort $q_1\le q_2\le q_3$, with $q_1<D_{\mathrm{big}}$. In an encoding prime part some $K_0$ contains a non-stabilizer. Otherwise their sum equals $S_O$ and Proposition~\ref{prop:witt_K0} gives $S_O^\perp\subseteq S_O$, contradicting encoding by faithful flatness (Sec.~\ref{app:assembly_descent}). Fix such a target. Section~\ref{app:assembly_simple} handles $C_t=0$ or all thicknesses bounded. Let a nonempty proper set $J_0$ have fixed bounded thicknesses and the others be sufficiently large.

\emph{Case A: A curve through $t$ is constant along $J_0$.}---At its generic prime $\frl$, $I_0=(u_l:l\in J_0)\subseteq\frl$ and $H_1(u_{J_0};C_{\frl})\neq 0$. Indeed the Koszul exact sequence adjoining the last parameter maps this group onto the kernel of that parameter on the preceding quotient. The quotient is nonzero by Nakayama and has finite length, so the parameter acts nilpotently with nonzero kernel. At height two $D_{\frl}$ is MCM and these one or two separate parameters form part of a parameter system. Thus $H_1(u_{J_0};D_{\frl})=0$. The connecting map for $0\to B\to D\to C\to 0$ injects the nonzero homology into $(B/I_0 B)_{\frl}$. Clear generic denominators in a cycle and its lifts to get a global relation with
\begin{equation*}
  c = \sum_{l\in J_0} u_l d_l \bmod I_0 B \in M_0 = B/I_0 B,\qquad c_{\frl}\neq 0.
\end{equation*}
Thus $\Ann(c)\subseteq\frl$, so $c_t\neq 0$ throughout the curve.

Uniformly there $c_t\notin\frn_t^a(M_0)_t$ for some $a$. By Krull intersection~\cite{Matsumura1986} preserve the generic class modulo $\frl^{a_1} M_0$. Filter this quotient by $\frl$-powers. Remove finitely many points so the curve is smooth, layers are locally free, earlier generically zero images of $c$ vanish, and its first generically nonzero layer image survives in every fiber. This uses generic freeness and removal of a proper closed subset of a curve. Lift a curve parameter to $z$, so $\frn_t=(\frl,z)_t$. Regularity of $z$ on each layer preserves filtration inclusions modulo $z$. Hence $c$ survives modulo $(\frl^{a_1},z)_t\supseteq\frn_t^{a_1}$. Apply Krull intersection at each omitted point and maximize.

For remaining axes~\eqref{eq:p_precision} gives $u_i\in\frn_t^a$, so $c$ survives in $(B/IB)_t$. A fixed physical preimage $x_0$ cannot reduce to a stabilizer since $x_0\in\im\sigma_t+IP_t$ implies $\epsilon x_0\in IB_t$. Close only along $J_0$ by Sec.~\ref{app:assembly_simple}. The unit multiplier preserves nontriviality, giving the single logical needed for $\Delta_{\min}^+$.

\emph{Case B: The bounded directions cut every incident curve to a finite set.}---Include isolated support. By Noetherianity fix $J=(\sqrt{\Ann_R C})^d\subseteq\Ann_R C$. Then $\psi_X J\subseteq J$ since substitution on $X$ reduces to absolute Frobenius and the radical contains $p$. For $v_l=1-X_l/[t_l]$ we have uniformly
\begin{equation}
  \frn_t^a \subseteq \bigl(J,(v_l)_{l\in J_0}\bigr)_t.
  \label{eq:caseB_n}
\end{equation}
Write the radical as the intersection of its minimal primes. On each incident curve choose a nonconstant bounded coordinate. Modulo its difference the local reduced curve ring has length bounded by the coordinate degree. Indeed multiplication by the difference is injective on ring and normalization and has equal kernel and cokernel lengths on their finite-length quotient. The snake lemma equates the two cut lengths, the normalized one bounded by summing fiber multiplicities. An isolated prime gives length one and nonincident primes become units. Thus each prime plus the differences contains a uniform maximal-ideal power. Multiply the inclusions and take the $d$-th power, proving~\eqref{eq:caseB_n}.

Fix a $p$-power $D_1\ge\rho a$. For each $i\notin J_0$,~\eqref{eq:p_precision},~\eqref{eq:caseB_n}, and clearing denominators give
\begin{equation}
  G\bigl(1-(X_i/[t_i])^{D_1}\bigr) - \sum_{l\in J_0} G_l v_l = \sum_b H_b K_b,\qquad G\notin\frn_t,
  \label{eq:caseB_G}
\end{equation}
for fixed generators $K_b$ of $J$. Include $G$ among the unknowns in Appendix~\ref{app:witt_pres}. Some bounded generating column has unit $G$ locally, since otherwise every solution has $G\in\frn_t$.

Take $Q=q_i/D_1=p^j\ge\max_{l\in J_0} q_l$. Apply $\psi_X^j$ to~\eqref{eq:caseB_G} and multiply by each fixed lift $d'$ of a generator of $C$. The stable ideal argument executes the right side at peak and log-length $O(1+j)$. The high coefficient $\psi_X^j(G)d'$ is a local unit multiple by reduction modulo $p$, with other high coefficients zero. Low parameters return by~\eqref{eq:geom_sum}. Contract $J$ to $X_i^{D_1},X_l$ for $l\in J_0$, then twist as in Sec.~\ref{app:assembly_simple}. Actual translations are $X_i^{q_i},X_l^Q$. Each boundary uses boundedly many scaled translates of $d'$, so the stable ideal argument applies term by term. Closure supplies arbitrary high projections separately. Subtracting leaves bounded directions handled by Sec.~\ref{app:assembly_simple}, generating all $K_0$ on target.

Set $B_1=D_{\mathrm{big}}$. For $k=1,2$ choose $B_{k+1}\ge B_k$ sufficient for remaining axes in both cases when the first $k$ thicknesses are below $B_k$. Uniformity follows from the two depth bounds and finitely many permutations, bounded thicknesses, and curves, with fixed bounded-direction coordinates in Case~A. Use $J_0=\{1\}$ for $q_2\ge B_2$, otherwise $\{1,2\}$ for $q_3\ge B_3$. Else all are below $B_3$. (Note that the naive estimate $M=\max_i m_i\le L/Q$ fails on $(2^s,2^s-1,2^s-1)$ for $p=2$, $Q=2^{s-c}$ with fixed $c$, where low orders remain $2^s-1$ while $L/Q=2^c$; we therefore use~\eqref{eq:m_act} throughout.)

\subsection{Descent, periodic lattices, and coprime covers}
\label{app:assembly_descent}

At volume $V=[\ZZ^3:\Gamma]$ any group-ring multiplier uses at most $V$ scaled translates. After closure concatenation adds no peak, implementing block projections and all local coefficients including unit inverses.

All needed coefficients at fixed volume lie in some $O_f=W_r(\FF_{p^f})$, finite free over $\ZZ/p^r$ by lifting a residue basis and comparing $p$-layers. Reduce one basis $\theta_\nu$ in every cyclic quotient. Projections $\pi_\nu$ commute with the original matrices including $p^{r-e_j}$, preserve single-site support, and cannot increase syndrome weight. Let $W_b$ be generated by projections, translates, and stabilizers downstairs. Reconstruction $x=\sum\theta_\nu\pi_\nu x$ gives
\begin{equation*}
  (W_b\otimes O)^\perp \subseteq W_O^\perp \subseteq W_O \subseteq W_b\otimes O.
\end{equation*}
Orthogonality, a kernel of pairing equations, commutes with flat extension. The union $O$ of finite free extensions is faithfully flat since flat with nonzero residue fiber. Hence $W_b^\perp\subseteq W_b$. For a single non-stabilizer some projection remains one by reconstruction.

Sum over primes. Stabilizer generators cost bounded paths. Expanding a cell step into allowed generators costs bounded length and bounded extra peak since only incident checks change. Greedy selection of generators at least doubles subgroup size each time, so $\log_2|P_{\mathrm{f}}|=O(V)$ words suffice. Using each at most $N-1$ times costs $O(\log(2V))$ extra log-length independently of $f$.

For Smith factors $d_1\mid d_2\mid d_3$ assume $p^{v_p(d_3)-v_p(d_1)}\le B_0$. Smith form gives $\Gamma=qM'$, $q=p^{v_p(d_1)}$, with $p$-part of $\ZZ^3/M'$ of order at most $B_0^2$. The preimage $\Lambda$ of its prime-to-$p$ subgroup has index at most $B_0^2$, with $[\Lambda:M']$ prime to $p$. These lattices contain $\lfloor B_0^2\rfloor!\,\ZZ^3$, hence form a finite list. Using fixed bases and grouping sites and checks by cosets reindexes the code with periods $qM$. Maximize constants over this list for each prime.

Let a base quotient admit an untwisted equivariant periodic cover of degree $d$ coprime to $N$ whose covering periodic geometry satisfies the bounded-primary-Smith-ratio and polynomial-volume bounds in base size $L$ (Sec.~\ref{sec:setup_codes}), so the preceding construction supplies an upstairs coisotropic subgroup $W_c$ ($W_c^\perp\subseteq W_c\subseteq S_c^\perp$) on the cover. Under local symplectic sheet identifications, lifting $T_c$ copies labels and folding $F_c$ adds them. Equivariance preserves stabilizers and zero syndromes both ways, folding syndromes by summation after uniformly bounded local maps. Thus peak grows by at most a fixed factor plus bounded step expansion. Multiplication of sheet pairing phases gives adjointness and $F_c T_c=d\,\mathrm{id}$. If $x\perp F_c W_c$, then $T_c x\in W_c^\perp\subseteq W_c$, so $dx\in F_c W_c$. Invert $d$ modulo $N$ and adjoin base stabilizers to obtain the desired coisotropic inclusion downstairs.

\subsection{Parameter optimization and completion of Theorem~\ref{thm:barrier}}
\label{app:assembly_opt}

Put $s_*=\max_i s_i$, $z=1+s_*$. For each actual coarse exponent $m$, $b_0+\log(1+n_*)+w=O(z)$ by $j\le s_*$. For integers $H\ge 100$ write $\calT(0)=2$, $\calT(j+1)=2^{\calT(j)}$, $U=U_H=\calT(C_0 H)$ with positive integral $C_0$. Lemma~\ref{lem:closure}, using Lemma~\ref{lem:short_sums}, gives for $m\ge U$
\begin{equation*}
  b_{\mathrm{end}}\le b_0+U(w+1+m^{6/H}),\qquad
  n_{\mathrm{end}}\le (1+w)(1+n_*)(2m)^U\exp\bigl(U(1+m^{6/H})\bigr).
\end{equation*}
For $1\le m<U$ direct three-direction summation gives $b_{\mathrm{end}}\le b_0+C_{\mathrm{term}}m^3 w$, $n_{\mathrm{end}}\le m^3 n_*$. Taking logs with $\log(1+w)\le w$ and including polynomial overheads for $V\le C_V(1+L)^{a_V}$ yields
\begin{equation*}
  b+\log(1+n)\le C_1\log(2L) + C'
  \begin{cases}
    z+U(z+m^{6/H}+\log(2m)), & m\ge U,\\
    z+zm^3+\log(2m), & m<U.
  \end{cases}
\end{equation*}
Use $\log(2m)\le H(2m)^{1/H}\le 2Hm^{6/H}$ and $m^3<U^3$ below threshold. Since $H\le U$, adding finitely many tower levels dominates $4C'(1+U^3+HU)$. Thus for fixed integral $C_2\ge C_0$, all $H\ge 100$, $m\ge 1$,
\begin{equation}
  b+\log(1+n)\le C_1\log(2L) + \calT(C_2 H)(z+m^{6/H}).
  \label{eq:rate_master}
\end{equation}
Maximize over closures. On cubes $L=p^s m$, $p\nmid m$, fix $6/H\le\varepsilon$. Using $\log L=s\log p+\log m$ and $\log m\le m^\varepsilon/\varepsilon$ gives
\begin{equation}
  \Delta_{\mathrm{coiso}}^+(p)\le C_{\mathrm{code},\varepsilon}(1+s+m^\varepsilon).
  \label{eq:cube_rate}
\end{equation}

Set $E_0=1$, $E_{j+1}=2^{E_j}$, $h=\log_2^* L$, $\ell(L)=1+\log_2^*(2+L)$. For $L\ge 2$, $E_{h-1}<L\le E_h$ and $2+L\le 2^L$ imply $h+1\le\ell(L)\le h+2$. For $h\ge 200 C_2$, $H=\lfloor h/(2C_2)\rfloor\ge 100$, $H\ge h/(4C_2)$, and $C_2 H\le h/2\le h-3$ since $h\ge 6$. Thus
\begin{equation*}
  \calT(C_2 H) = E_{C_2 H+1} \le E_{h-2} = \log_2 E_{h-1} < \log_2 L.
\end{equation*}
By~\eqref{eq:m_act} and $q,m\le V$ for $qM$, eventually $m\le L^{a'}$ for fixed $a'$, $z=O(\log L)$. Thus~\eqref{eq:rate_master} is at most a constant times $(\log_2 L)^3 L^{6a'/H}$. For $y=\log_2\log_2 L>E_{h-3}\ge 2^{h-3}$, eventually $2^y\ge y^2\ge 4Hy$, so $3y\le(\log_2 L)/H$. Hence
\begin{equation*}
  (\log_2 L)^3 L^{6a'/H} \le L^{(1+6a')/H} \le L^{8C_2(1+6a')/\ell(L)}
\end{equation*}
by $\ell(L)\le 2h$. At smaller sizes, sitewise execution costs $O(V)$ peak and length. Absorb bounded volumes, including $L=1$, in an outside constant $A$.

We obtain $\Delta_{\min}\le\Delta_{\mathrm{coiso}}\le\Delta_{\mathrm{coiso}}^+\le A L^{C/\ell(L)}$ in the coisotropic regimes and $\Delta_{\min}^+\le A L^{C/\ell(L)}$ on every rectangle for each encoding prime part. Indeed any coisotropic subgroup is nonzero for $\Hilb\neq 0$; otherwise all four quantities vanish by convention. This completes the proof of Theorem~\ref{thm:barrier}.

\section{Proof of Theorem~\ref{thm:thermal}: 3D Toric Sharpness and Full Physical-Algebra Davies Comparison}
\label{app:thermal}

\emph{Proof strategy.}---Section~\ref{app:thermal_toric} establishes the $\Omega(L)$ barrier lower bound for both members of the anticommuting logical pair $(M,iMD)$ in the 3D binary toric code via an isoperimetric cut argument on parallel $x$-loops, while proving that the three coordinate $Z$-loops generate a Lagrangian subgroup of peak barrier at most $2$. Section~\ref{app:thermal_davies} then details the full physical-algebra GNS Dirichlet-form comparison between independent single-site Pauli Davies noise and the entanglement-breaking coisotropic Pauli twirl, completing Theorem~\ref{thm:thermal}.

\subsection{Sharpness of the coisotropic conclusion}
\label{app:thermal_toric}

On the cubic torus of side $L\ge 2$ place qubits on edges with vertex $X$ stars and plaquette $Z$ boundaries. Stars meet boundaries evenly. Let $M$ apply $X$ on all $x$-edges crossing one transverse cut, and let $D$ apply $Z$ on one closed straight $x$-line. Each plaquette meets the cut evenly and each vertex meets the line evenly. Thus both commute with all checks, while $MD=-DM$ by one intersection. Hence $M,iMD$ are anticommuting Hermitian logical involutions.

Record the prefix commutation bit with each parallel line $D_{yz}$. Initially all bits vanish. Both endpoints have all bits one even modulo stabilizers since every line commutes with the checks and with $D$. Each single-qubit step changes at most one bit, forcing exactly $\lfloor L^2/2\rfloor$ ones at some prefix.

If at least $L/4$ rows are mixed, each has at least two changes by periodicity. Otherwise mixed rows contain fewer than $L^2/4$ cells while each color occupies at least $\lfloor L^2/2\rfloor > L^2/4$. Hence there are all-zero and all-one rows, giving two or more changes per column. Count parallel edges separately for $L=2$. Along each unlike transverse edge the plaquette strip swept out in $x$ has product equal to its two bounding lines multiplied together by cancellation of internal edges. Its violation parity is odd. Distinct strips share no plaquette, so
\begin{equation*}
  \min\bigl\{B(M),B(iMD)\bigr\} \ge L/2.
\end{equation*}
Filling the cut rowwise gives at most two vertical changes per column and two horizontal changes in the partial row, precisely counting plaquette violations. Appending $D$ edgewise costs at most two star violations. Thus both barriers are $\Theta(L)$, proving~\eqref{eq:toric_sharp}.

The three coordinate strings generate their own logical orthogonal complement. Indeed the $X$-bits of any closed label orthogonal to them sum to zero around plaquettes and periods, since parallel lines differ by strips. Integrating from one vertex gives a vertex function independent of path. One can sort steps by plaquette swaps, cancel reversals, and discard full periods without changing the sum. Stars at vertices of value one thus remove all $X$-bits. Remaining $Z$-edges have even degrees and split into closed walks. Sorting each walk modulo plaquette boundaries leaves coordinate periods equivalent to the chosen strings. The strings commute mutually and each has peak at most two.

\subsection{Comparison on the full physical algebra and entanglement breaking}
\label{app:thermal_davies}

Under the Hamiltonian~\eqref{eq:H_ph} and Davies generator~\eqref{eq:davies_gen} specified in Sec.~\ref{sec:setup_davies}, use Theorem~\ref{thm:barrier}'s physical subgroup $W\subseteq S^\perp$ with $W^\perp\subseteq W$ in a coisotropic regime, with generating paths of peak at most $b$ and length at most $n\ge 1$, including stabilizers. For $\Hilb=0$ take $W=S=S^\perp$. Put
\begin{equation*}
  \rho_\beta = \frac{e^{-\beta H_{\mathrm{ph}}}}{\tr e^{-\beta H_{\mathrm{ph}}}},\qquad
  \langle A,B\rangle_\beta = \tr(\rho_\beta A^\dagger B),\qquad
  \calE(A) = -\operatorname{Re}\langle A,\calL A\rangle_\beta.
\end{equation*}
Both Hamiltonian terms $H_{\mathrm{ph}}$ and $H_{\mathrm{LS}}$ commute with $\rho_\beta$. Since $J_{a,\omega}\rho_\beta J_{a,\omega}^\dagger = e^{\beta\omega}\rho_\beta Q_{-a,-\omega}$ by energy increase, detailed balance $\gamma_a(\omega)=e^{-\beta\omega}\gamma_{-a}(-\omega)$ pairs each gain term with the inverse loss term, proving stationarity $\calL_*(\rho_\beta)=0$. In $\calL(A^\dagger A)-\calL(A^\dagger)A-A^\dagger\calL(A)$ the derivation cancels and each dissipator contributes its rate times
\begin{equation*}
  J^\dagger A^\dagger A J - J^\dagger A^\dagger J A - A^\dagger J^\dagger A J + A^\dagger J^\dagger J A = [J,A]^\dagger[J,A].
\end{equation*}
In stationary expectation $\tr(\rho_\beta\calL(A^\dagger A))=0$, while the remaining two terms $-\tr(\rho_\beta(\calL(A^\dagger)A+A^\dagger\calL(A)))$ are complex conjugates summing to $-2\operatorname{Re}\langle A,\calL A\rangle_\beta$. Hence
\begin{equation*}
  2\calE(A) = \sum_{a,\omega}\gamma_a(\omega)\|[J_{a,\omega},A]\|_\beta^2,\qquad
  \|[U_a,A]\|_\beta^2 \le 2 R_1 g_\beta^{-1}\calE(A)
\end{equation*}
for generating steps by Cauchy--Schwarz over the at most $R_1$ occurring Bohr frequencies, establishing~\eqref{eq:dirichlet_step}.

For each prefix $w$ the ratio of $U_w\rho_\beta U_w^\dagger$ to $\rho_\beta$ on $\Pi_\eta$ is $\exp(\beta[E(\eta)-E(\eta-\epsilon w)])$. At most $b$ check terms change, so $U_w\rho_\beta U_w^\dagger\le e^{\beta J_0 b}\rho_\beta$, and by cyclicity $\|B U_w\|_\beta^2\le e^{\beta J_0 b}\|B\|_\beta^2$. For a generator write $U_k=U_{a_s}\cdots U_{a_1}$ up to phase, $s\le n$. Expand its commutator by replacing one factor at a time by $[U_{a_j},A]$ and summing. Left unitaries preserve the norm and right factors are prefixes. Thus for $\alpha_k(A)=U_k^\dagger A U_k$, Cauchy--Schwarz yields~\eqref{eq:heisenberg_comp}:
\begin{equation*}
  \|(\alpha_k-1)A\|_\beta^2 = \|[U_k,A]\|_\beta^2
  \le n e^{\beta J_0 b}\sum_{j=1}^s \|[U_{a_j},A]\|_\beta^2
  \le 2 R_1 n^2 g_\beta^{-1} e^{\beta J_0 b}\calE(A).
\end{equation*}

Since $W\subseteq S^\perp$, its conjugations fix every syndrome projection $\Pi_\eta$, every $Q_{a,\omega}$, $H_{\mathrm{LS}}$, and $\rho_\beta$, while multiplying Bohr jumps by scalar phases. Thus they commute with~\eqref{eq:davies_gen} and give an Abelian unitary representation as Pauli phases cancel. Its orthogonal character spaces are invariant under $\calL$, and $\mathcal{T}=|W|^{-1}\sum_{k\in W}\alpha_k$ projects onto the trivial character by character summation. For $N\ge 2$ each nontrivial character differs from one on some generator by at least $\delta=2\sin(\pi/N)$, the least nonzero chord for $N$-th roots of unity (for $N=1$ no qubit exists and $\tau_Q=0$). Applying~\eqref{eq:heisenberg_comp} on each nontrivial character space using that generator and noting that invariance kills cross terms yields on $\ker\mathcal{T}$
\begin{equation*}
  \calE(A) \ge \lambda_*\|A\|_\beta^2,\qquad
  \lambda_* = \frac{\delta^2 g_\beta}{2 R_1 n^2} e^{-\beta J_0 b}.
\end{equation*}
For $A_t=e^{t\calL}(1-\mathcal{T})A$ the squared norm has derivative $-2\calE(A_t)\le -2\lambda_*\|A_t\|_\beta^2$. Integrating with $\|A_0\|_\beta\le\|A\|_\beta$ yields~\eqref{eq:twirl_decay}: $\|e^{t\calL}(1-\mathcal{T})A\|_\beta\le e^{-\lambda_* t}\|A\|_\beta$.

Conjugation by a noncommuting Pauli forces each nonidentity Pauli to have zero trace, so the $D_{\mathrm{ph}}^2$ Paulis form an orthogonal matrix basis. Twirling retains precisely $W^\perp$, which is pairwise commuting since $W^\perp\subseteq W$. Outputs are diagonal in their common eigenbasis $\{|i\rangle\}$. By trace self-duality under group inversion the twirl measures the positive effects $\mathcal{T}(|i\rangle\langle i|)$ (summing to identity) and prepares $|i\rangle\langle i|$. Inserting $\mathcal{T}$ after storage therefore breaks entanglement. Conversely, if $W^\perp$ contained two noncommuting elements, its fixed-point algebra would contain a matrix block $M_d\otimes I_r$ ($d\ge 2$), so the $W$-twirl would preserve a qubit and fail to be entanglement-breaking.

Let $\sigma=(\mathcal{A}\otimes\mathrm{id}_2)(\Omega)$. Since the partition function is at most $D_{\mathrm{ph}} e^{-\beta E_g}$ for ground energy $E_g$, every ground Gibbs eigenvalue is at least $1/D_{\mathrm{ph}}$, giving $\sigma\le P_g\otimes I_2\le D_{\mathrm{ph}}\rho_\beta\otimes I_2$. For $0\le M=(\mathcal{R}^*\otimes\mathrm{id}_2)(\Omega)\le I$, the original fidelity minus the twirled fidelity is $\tr(\sigma Z)$, where $Z=(e^{t\calL}(1-\mathcal{T})\otimes\mathrm{id}_2)M$. Cauchy--Schwarz in $\sigma$ and~\eqref{eq:twirl_decay} on each reference entry give
\begin{align*}
  |\tr(\sigma Z)|^2
  &\le \tr(\sigma Z^\dagger Z)
  \le D_{\mathrm{ph}}\tr\bigl((\rho_\beta\otimes I_2) Z^\dagger Z\bigr)\\
  &\le D_{\mathrm{ph}} e^{-2\lambda_* t}\tr\bigl((\rho_\beta\otimes I_2) M^\dagger M\bigr)
  \le 2 D_{\mathrm{ph}} e^{-2\lambda_* t}.
\end{align*}
Squared Bell overlap is at most $1/2$ for pure product states by Cauchy--Schwarz, hence for all separable states by convexity. Thus $F_{\mathrm{opt}}(t)\le \tfrac{1}{2}+\sqrt{2D_{\mathrm{ph}}}e^{-\lambda_* t}$. Reaching $F_{\mathrm{opt}}(t)\ge 2/3$ requires $\sqrt{2D_{\mathrm{ph}}}e^{-\lambda_* t}\ge 1/6$, proving~\eqref{eq:tauQ_master}:
\begin{equation*}
  \tau_Q(L,\beta) \le \frac{2 R_1 n^2 e^{\beta J_0 b}}{\delta^2 g_\beta}\left(\log 6 + \tfrac{1}{2}\log(2D_{\mathrm{ph}})\right).
\end{equation*}
By Theorem~\ref{thm:barrier}(b), $\max\{b,\log(1+n)\}\le A L^{C/\ell(L)}$ (enlarging $A$ for stabilizers), so $n^2 e^{\beta J_0 b}\le\exp((2+\beta J_0)A L^{C/\ell(L)})$. Since $\log D_{\mathrm{ph}}=O(V)$, enlarging constants yields~\eqref{eq:thm2_universal}. At fixed $\beta\ge 0$ with uniform $g_\beta>0$, $\log(1+\tau_Q)=o(L^\alpha)$ for every $\alpha>0$ since $C/\ell(L)\to 0$. Moreover, since $C/\ell(L)\to 0$, for every $\varepsilon>0$ we have $A L^{C/\ell(L)}\le C_{\mathrm{code},\varepsilon} L^\varepsilon$ for all $L\ge 1$ independently of $\beta$, giving~\eqref{eq:thm2_eps} and completing Theorem~\ref{thm:thermal}.

\section{Proof of Theorem~\ref{thm:haah} and Elementary Polynomial Thermal Lifetime for Haah's Cubic Code}
\label{app:haah}

\emph{Proof strategy.}---Section~\ref{app:haah_upper} builds the explicit scale-$p$ quartic swap recurrence $W_p$ and $2^s$-lifting that yield the all-size upper bound and $3L^3$ path length of Theorem~\ref{thm:haah}. Section~\ref{app:haah_lower} proves the matching all-size logarithmic lower bound via the exact curve map $\Phi:R_\infty\to\FF_4(t)$ and a self-contained multi-scale history-deletion argument at scale ratio $32$. Section~\ref{app:haah_thermal} then establishes our companion elementary polynomial Davies thermal lifetime bound (Proposition~\ref{prop:haah_thermal}) via planar annihilator transfer matrices, dual-recurrence Fourier mixing, separator variance decomposition, and directed canonical paths.

\subsection{Explicit all-size upper bound}
\label{app:haah_upper}

Over $R_\infty=\FF_2[x^{\pm 1},y^{\pm 1},z^{\pm 1}]$ with CSS syndrome row $(f,g)$ and stabilizer column $(g,f)^t$, take $f=1+x+y+z$, $g=1+xy+yz+zx$, $u=1+x$, and $v=1+y$. Expansion gives
\begin{equation*}
  H = g + (x+y)f = 1+x+y+x^2+xy+y^2 = u^2+uv+v^2.
\end{equation*}
Folding preserves evaluation $\pi$ at unity and never increases weight. For $p=2^j$, $f^{p-1},g^{p-1}$ produce $f^p,g^p$ from the respective components. Doubling by four translates gives length $p^2$ and peak $\le 4+12j$ since three copies leave at most twelve defects. Producing $g^p,x^p f^p,y^p f^p$ successively gives $U_p$ for $H^p$, of length $3p^2$, peak $\le 12+12j$, endpoint syndrome weight $\le 6$, and $\pi(U_1)=(0,1)$.

\emph{Single-word swap.}---Put $c_p=\ind_{j\ \mathrm{even}}$, $C_p=u^p+c_p v^p$, and $K_p=v^{p+1}+u C_p$. Then $|C_p|=2$, $|K_p|\le 8$, $K_1=H$, $K_2=(u+v)H$. Since $c_{4p}=c_p$ and $(v^2+uv)H=v^4+u^3 v$,
\begin{equation}
\begin{aligned}
  K_{4p} + u^{3p} K_p &= (v+c_p u)(v^{4p}+u^{3p} v^p),\\
  K_{4p} &= u^{3p} K_p + (v+c_p u)(v^{2p}+u^p v^p) H^p.
\end{aligned}
\label{eq:haah_swap}
\end{equation}
Start with $W_1=U_1$, $W_2=(x+y)U_1$. Execute four $W_p$ copies then at most eight $U_p$ copies since the multipliers factor as $(1+x^p)(1+x^{2p})$ and $(v+c_p u)v^p(v^p+u^p)$. Both vanish at unity, giving $\epsilon W_p=K_p$ and $\pi(W_p)=(0,\ind_{p=1})$. Initial peaks satisfy $e_0\le 12$, $e_1\le 18$, lengths $\ell_1=3$, $\ell_2=6$. Counting finished copies,
\begin{equation*}
  e_{j+2} \le \max(e_j+24,\, 32+7\cdot 6+12+12j),\qquad
  \ell_{4p} \le 4\ell_p + 24 p^2.
\end{equation*}
Since $86=62+24$ and $4\cdot 3+24\le 48$, induction gives $e_j\le 62+12j$ and $\ell_p\le 3p^2$.

\emph{Rows.}---Let $L=qm$, $q=2^s$, $m$ odd. Take $t$ steps $\pm p_i$, $p_i=2^{k_i}$ with partial sums $a_i$ from $a_0=0$ to an odd multiple $N=a_t$ of $m$. Put $J=\max k_i$, $b_i=\min(a_{i-1},a_i)$. Since $y^{b_i} v^{p_i+1}=v(y^{a_{i-1}}+y^{a_i})$, the ordered seed $S=\sum_i y^{b_i} W_{p_i}$ satisfies
\begin{equation}
  \epsilon S = v(1+y^N)+uC,\qquad C=\sum_i y^{b_i} C_{p_i},\qquad |C|\le 2t,\qquad \pi(S)=(0,1).
  \label{eq:haah_seed}
\end{equation}
Only unit steps are odd, so their count has parity $N\bmod 2$. After $h<t$ steps the partial formula weighs $\le 4+4h\le 4t$. Fold to period $m$ and execute $S,xS,\dots,x^{m-1}S$. Since $y^N=1$, after $l$ copies only $(1+x^l)C$ remains, weighing $\le 4t$ and vanishing at $l=m$. Thus peak is $\le 62+12J+8t$, length $\le 3m\sum_i p_i^2$, parity unchanged.

\emph{Lift.}---Replace $(A,B)$ by $(A^q f^{q-1},B^q g^{q-1})$ using scale-$q$ words per flip. At coarse prefixes the syndrome $(fA+gB)^q$ preserves weight since scaling by $q$ embeds the coarse torus. Adding $4+12s$ inside flips and multiplying length by $q^2$ gives
\begin{equation}
  b \le 66+12(s+J)+8t,\qquad \ell \le 3 m q^2 \sum_i p_i^2.
  \label{eq:haah_lift}
\end{equation}
In $\FF_2[u,v]/(u^q,v^q)$ send $x,y,z$ to $1+u,1+v,1+u+v$, whose $q$-th powers are $1$. Then $f=0$, $g=H$, $B^q=\pi(B)=1$ at closure. Stabilizer second components vanish. The lifted second component $H^{q-1}$ can retain only $u^{q-1}v^{q-1}$ by degree, with coefficient
\begin{equation*}
  [T^{q-1}](1+T+T^2)^{q-1} = [T^{q-1}]\frac{1+T}{1+T^3} = 1
\end{equation*}
since $(1+T+T^2)^q\equiv 1\bmod T^q$ and $q-1$ is $0$ or $1$ modulo $3$. Alternatively expand $\prod_{j<s}(u^{2^{j+1}}+u^{2^j}v^{2^j}+v^{2^{j+1}})$: for $q>1$, parity forces the lowest factor's middle term; remove it and halve exponents, reducing to $q/2$ and finally the empty product.

For $0\neq D=\sum_{i=1}^r \pm 2^{k_i}-b$, $m\mid D$, $0\le k_i\le K$, expand $-b$ in signed binary. Cancel opposite pairs and carry equal ones, reducing count without increasing absolute sum. Dividing by the lowest power $2^a$ leaves one odd term, so $a=\nu_2(|D|)$. Then $m\mid N=D/2^a$ by oddness of $m$, with $t\le r+\operatorname{popcount}(|b|)$, $J\le\lfloor\log_2(r 2^K+|b|)\rfloor-a$. Re-expanding $|N|$ gives $J=\lfloor\log_2|D|\rfloor-a$, $t\le J+1$. Zero $D$ gives no winding. For all sizes take $D=m=\sum m_j 2^j$, $k=\lfloor\log_2 m\rfloor$, $w=\sum m_j$. Since $w\le k+1$ and $\sum_{m_j=1}4^j\le m^2$,~\eqref{eq:haah_lift} yields the upper bounds in~\eqref{eq:haah_bounds} and~\eqref{eq:haah_length}:
\begin{equation*}
  \Delta_{\mathrm{Haah}}(L) \le 66+12(s+k)+8w \le 74+20\lfloor\log_2 L\rfloor,\qquad
  \ell \le 3 q^2 m \sum_{m_j=1} 4^j \le 3 L^3.
\end{equation*}
At $L=1$ both checks vanish, so $\Delta_{\mathrm{Haah}}(1)=0$.

\emph{Role of $v$.}---Write $S_l(x)=\sum_{r=0}^{l-1}x^r$. For $P=4^h$, $h\ge 1$, $m=1+P+P^2+P^3$, substitute the line of Sec.~\ref{app:haah_lower} into $1+x^m+y^m+z^m$. Each $P^i$ fixes $\alpha$, so a subset of size $r$ receives $1+\alpha^r+\alpha^{2r}=\ind_{3\mid r}$. Constants cancel, leaving $F=\sum_{i=0}^3 u^{m-P^i}$, realizable on the period-$m$ torus since $F+1+x^m+y^m+z^m\in\ker\Phi=(f,g)$ below. Translating a word producing $F+1+x^m+y^m+z^m$ along $x$ for $l$ steps produces syndrome $S_l(x)F$ on the period-$m$ torus. At $l=P/2$, $S_l(x)u^{m-1}$ comprises eight length-$l$ intervals starting at subset sums of $P,P^2,P^3$, spaced at least $P$ apart. Only the extremes overlap cyclically in $l-1$ sites, leaving $6l+2$. Each other term contributes at most eight since $uS_l(x)=1+x^l$. Thus this single-axis prefix incurs syndrome weight at least $3P-22$, whereas multiplying by $v$ before swapping in~\eqref{eq:haah_seed} leaves only two residual terms per step in $C$.

\subsection{Matching all-size lower bound}
\label{app:haah_lower}

Assume $L\ge 2$. Eliminating $z$ makes $R_\infty/(f)$ a domain with $g=H\neq 0$, so $fA+gB=0$ forces $(A,B)=(g,f)T$. A periodic closed word of weight below $L$ misses a layer in each direction; translating those layers to $L-1$ puts the support inside $[0,L-2]^3$, which convolves inside $[0,L-1]^3$ without periodic identifications. Exactness and sector projection give $d_{\min}\ge L$. Use periodic $\ell_\infty$ distance and closed neighborhoods $N_d$.

For $\alpha^2+\alpha+1=0$ define
\begin{equation*}
  \Phi:R_\infty\to\FF_4(t),\qquad (x,y,z)\mapsto(l_1,l_2,l_3)=(1+t,1+\alpha t,1+\alpha^2 t).
\end{equation*}
It kills $f,H$. Clear negative powers by a monomial, then divide by $f$ in $z$ and $H$ in $v$, obtaining $fQ+HR+A(u)+vB(u)$. The remainder maps to $A(t)+\alpha t B(t)$, zero only for $A=B=0$ by binary linear independence of $1,\alpha$. Monomials map to units, proving $\ker\Phi=(f,g)$.

Moving a diameter-$d$ cluster $D$ (lifted uniquely relative to one site when $d<L/4$) by minus its lower corner $a$ gives total degree $\le 3d$. Both divisions preserve this bound, so $\deg Q\le 3d-1$, $\deg R\le 3d-2$. For a neutral cluster ($\Phi(D)=0$), translating $(Q+(x+y)R,R)$ back produces $D$ inside $a+[0,3d]^3\subseteq N_{3d}(D)$ ($C_0=3$). Otherwise $\Phi(D)=\prod_i l_i^{a_i} P(t)$ with $P\neq 0$, $\deg P\le 3d$. Two clusters of equal nonzero charge satisfy $a_i-a'_i=\nu_{l_i}(P')-\nu_{l_i}(P)\in[-3d,3d]$ at the distinct roots, hence $\|a-a'\|_\infty\le 3d$ ($C_1=3$).

\emph{Multi-scale history deletion.}---Set $d_j=32^j$ ($j\ge 0$) with separation threshold $32 d_j$ and check range $d_0=1$. At scale $d=d_j$, form connected components by joining defects within $\ell_\infty$ distance $32d$; call a syndrome \emph{sparse} if every component has diameter $\le d$, and \emph{dense} otherwise. Starting with all times of a logical path, delete sparse internal times at successive scales $d=d_j$ satisfying $100 d < L$.

We maintain the invariant that before each round the cumulative word between any two consecutive retained syndromes $S,T$ has a representative modulo stabilizers supported in $N_d(S\cup T)$. At $j=0$ ($d_0=1$) each single-qubit flip changes only checks within distance $1$, so level $0$ holds unconditionally. For a merge $S,D_1,\dots,D_h,T$ deleting $h>0$ sparse times at scale $d=d_j$ with $100d<L$, split all old representatives \emph{before} adding neutral corrections:
\begin{enumerate}
  \item Between consecutive deleted times link opposite clusters within distance $4d$. No cluster has two partners since two partners would lie within $9d<32d$. Split the old word among the $d$-neighborhoods of isolated clusters and linked pairs. Their check ranges are disjoint because $2(d+1)\le 4d$, so each piece produces exactly the sum of its endpoint clusters. Each cluster lies within $5d$ of a witnessing point; lifting injectively ($5d+3d+1\le 9d<L/4$) gives neutrality for isolated clusters and equal $\Phi$-charges for linked pairs. For each deleted neutral cluster, add the same producing word (supported within $3d$ of the cluster) to both incident pieces, cancelling it in the total. Each wholly neutral piece now closes and lifts with its checks inside $9d$ of its witness, so infinite-lattice exactness removes it modulo stabilizers even when neutral corrections overlap.
  \item At the boundary interval $(S,D_1)$, split off clusters of $D_1$ farther than $4d$ from $S$; they are isolated and removed after neutral correction. The remaining pieces lie in $N_{8d}(S)$ (since $5d+3d=8d$), and similarly at $T$. An empty boundary admits no charged cluster. Every charged pair in the interior traces uniquely back to $D_1$: align lifts successively at shared clusters, whose short displacements from an anchor determine lifts up to period translation, keeping $\Phi$-values identical along the chain. By $\|a-a'\|_\infty\le 3d$, every lower corner stays within $3d$ of the first regardless of chain length. Counting $4d$ from $S$ to the first cluster, $d$ at each corner, $3d$ for corner drift, and $d+d$ for support and check closure places every internal charged word within $4d+d+3d+d+d=10d<32d$ of $S$. This preserves the invariant at scale $32d=d_{j+1}$ (trivially also for unmerged intervals).
\end{enumerate}
Thus level $0$ is unconditional and level $j\ge 1$ requires $100\cdot 32^{j-1}<L$.

Let $J_L=\max(0,\lceil\log_{32}(L/100)\rceil)$. For $J_L>0$, a logical path cannot delete all internal times (two empty endpoints alone would give empty support), so one surviving syndrome of weight $b$ is dense at all $J_L$ tested scales $j=0,\dots,J_L-1$. In a minimum spanning tree (MST) of its $b$ defects, cutting edges of length $>32 d_j$ yields the scale-$j$ components (otherwise a shorter link would replace a cut edge); a dense component contains a tree path longer than $d_j$. Assigning each retained edge $\ell\le 32 d_j$ weight $\min(1,\ell/d_j)$, the sum over retained edges at scale $j$ is at least $1$ (by one capped edge or the dense path length). Summing over $j=0,\dots,J_L-1$, each MST edge contributes at most $1+1+\sum_{i\ge 1}32^{-i}=63/31$ from its first retention onward. Thus $J_L\le(63/31)(b-1)$. Moreover, the first flip changes four distinct checks in at least one sector for $L\ge 2$. Since $31\log_2 100\le 315$,
\begin{equation*}
  \Delta_{\mathrm{Haah}}(L)
  \ge \max\!\left\{4,\,\left\lceil 1+\tfrac{31}{63}J_L\right\rceil\right\}
  \ge \max\!\left\{4,\,\tfrac{31}{315}\log_2 L\right\}.
\end{equation*}
Combined with Sec.~\ref{app:haah_upper}, this completes Theorem~\ref{thm:haah} and proves $\Delta_{\mathrm{Haah}}(L)=\Theta(\log L)$ for all $L\ge 2$.

\subsection{An elementary polynomial Davies lifetime bound}
\label{app:haah_thermal}

\begin{proposition}[Elementary Polynomial Thermal Lifetime for Haah's Cubic Code]
\label{prop:haah_thermal}
Under the independent single-site Pauli Davies bath assumptions of Theorem~\ref{thm:thermal}(b) with detailed balance, generating rates $\ge g_\beta>0$ at every occurring Bohr frequency including $\omega=0$, positive additive check penalties $0<J_c\le J_*$, and code-space input, Haah's cubic code satisfies
\begin{equation}
  \tau_Q^{\mathrm{Haah}}(L,\beta) \le C_{\beta,J_*} g_\beta^{-1} L^{5+80 J_*\beta} \qquad(L\ge 2),
  \label{eq:haah_thermal}
\end{equation}
where $C_{\beta,J_*}$ depends on $\beta,J_*$, and the local generating step set (and is independent of $\min_c J_c$).
\end{proposition}

\begin{proof}
We use natural logarithms and allow $(\beta,J_*)$-dependent thresholds.

\emph{Plane translations.}---In the binary periodic ring $R_3$ let $P=x+y$. New $X$ coordinates $(A,B)$ denote $(A+PB,B)$, giving row $(f,H)$ and column $(H,f)^t$. For $B,D\in\ann_{R_3}H$ the labels
\begin{equation*}
  X_B = (PB,B),\qquad Z_D = (\bar D,\bar P\bar D)
\end{equation*}
are closed and commute since $\overline{Z_D}^{\,t}X_B=DPB+PDB=0$, with bars inverting translations. They split by planes since $H$ omits $z$.

Put $d=\dim R_3/(f,H)$. The pairing $[1]\,ab$ pairs inverse monomials. For every ideal $I$, $\ann I=I^\perp\simeq(R_3/I)^*$ since monomial shifts test every coefficient. The row has rank $L^3-d$, as does the column with kernel $\ann(f,H)$. Each logical sector has dimension $2L^3-2(L^3-d)=2d$. Pure new second components are stabilizers precisely for $B=fC$, $HC=0$. Dualizing $\ann H/f\ann H$ gives $\ker(f:R_3/(H)\to R_3/(H))$ by self-adjointness. Its dimension equals the cokernel dimension $d$. Including the reflected sector gives an isotropic subgroup $K$ of half dimension, hence $K^\perp=K$.

\emph{Transfer matrices.}---Under $\pi(e)\propto e^{-\beta E(e)}$ on physical labels, fix all but the new second component $\xi$ on one $z$-plane. Only its checks change, giving
\begin{equation}
  \mu(\xi) \propto \prod_{t,s}\exp\bigl\{-\beta J_{ts}[(H\xi)_{ts}+b_{ts}]_2\bigr\}
  \label{eq:haah_plane_law}
\end{equation}
for any binary background $b$, also in the reflected sector. In unimodular coordinates $t=i-j$, $s=j$ for $x^i y^j$, with shifts $U,S$ and $(Sc)_s=c_{s-1}$,
\begin{equation*}
  H(U,S) = 1+U+U^{-1}S+U^2+S+U^{-2}S^2.
\end{equation*}
For $r_t=(a,b_1,c,d)=(\xi_t,\dots,\xi_{t+3})$, $w=\xi_{t+4}$,
\begin{equation*}
  e_t = (H\xi)_{t+2} = a+b_1+(1+S)c+Sd+S^2 w,\qquad
  w = S^{-2}(a+b_1+c+e_t)+S^{-1}(c+d).
\end{equation*}
Thus $r_{t+1}=Ar_t+Be_t$ on $\Omega=(\FF_2^L)^4$, where $A$ slides the window appending $w$ at zero noise and $Be=(0,0,0,S^{-2}e)$. Recovering $a$ from the first equation proves invertibility for fixed noise. Shift $b,J$ by two rows. Independent bits with laws $q_{ts}(e)=e^{-\beta J_{ts}[e+b_{ts}]_2}/(1+e^{-\beta J_{ts}})$ give doubly stochastic transitions $P_t$ as mixtures of permutations. Three-row overlap identifies marked cycles bijectively with configurations, including repeated rows when $L\le 4$. Each step determines its noise. Thus cycle weights divided by $\tr(P_0\cdots P_{L-1})$ give~\eqref{eq:haah_plane_law}. We use independence only on open segments.

\emph{Dual growth.}---For $\lambda\in\Omega^*$ let $a_j=B^*(A^*)^j\lambda$, stars denoting transpose. Reversing block rows makes $[B,AB,A^2 B,A^3 B]$ triangular with diagonal $S^{-2}$. Since $A$ is invertible, any four consecutive rows parametrize $\lambda$ bijectively. Transposing the companion identity, with $S^*=S^{-1}$, gives
\begin{equation}
  a_{j+4} = S^2(a_j+a_{j+1}+a_{j+2}) + S(a_{j+2}+a_{j+3}).
  \label{eq:haah_dual_rec}
\end{equation}
Hence each legal segment of length $\ge 4$ corresponds to one character. For each $K_0>0$ we claim
\begin{equation}
  W_n(\lambda) = \sum_{j<n}|a_j| > K_0 n \qquad(\lambda\neq 0,\ n,L\text{ sufficiently large}).
  \label{eq:haah_dual_growth}
\end{equation}

Otherwise take violations with $n,L\to\infty$. Mark a nonzero bit in the first four-row window. Since $S^2$ is invertible,~\eqref{eq:haah_dual_rec} defines a window update $\mathsf{T}$ with inverse of range two. A mark at column $p_t$ of $V_t$ requires a nonzero input in $V_{t+1}$ within two columns. Mark it and record the signed displacement $\delta_t$. Periodically extend centered windows to the line, so $U_t=S^{-p_t}V_t$, $U_{t+1}=S^{-\delta_t}\mathsf{T}U_t$. Choose a uniform origin among $n-3$ windows, padding outside. Compactness of the finite-alphabet product for $(U_t,\delta_t)$ gives a subsequential limiting law, stationary since shifting by $a$ changes cylinder probabilities by at most $2|a|/(n-3)$. All local equations and nonemptiness at column zero persist almost surely since endpoint errors vanish.

Any fixed box eventually has no periodic duplicates, so its expected weight is $\le 4K_0 n/(n-3)$ by fourfold window overlap. Taking limits then increasing the box gives $\EE|U_0|\le 4K_0$ by monotone convergence. Thus $U_0$ has finite support almost surely. By countability some $v\neq 0$ has mass $p>0$. Among more than $1/p$ translates of this event two overlap, so $U_0=U_k=v$ occurs for some $k>0$. As shifts commute with $\mathsf{T}$, this gives $\mathsf{T}^k v=S^\ell v$, $\ell=\sum_{j<k}\delta_j$.

On the line represent $S$ by $s$. Over $\FF_2(s)$ the characteristic polynomial is
\begin{equation*}
  \chi(z) = z^4 + s z^3 + (s^2+s) z^2 + s^2 z + s^2 = s^2 z^2 H(z^{-1},s^{-1})
\end{equation*}
in $(U,S)$ coordinates. Coprimality with $z^k-s^\ell$ would give $v=0$ by B\'ezout and Cayley--Hamilton. By Gauss's lemma there is a common Laurent factor since the constant term is a unit. Undoing inversion and the unimodular substitution, $H$ shares a factor with a nontrivial binomial. Yet on either factor line $y=\alpha^a x+1+\alpha^a$, $a=1,2$, each coordinate vanishes where the other is a unit. Valuations force $i=j=0$ in $x^i y^j=1$, contradicting $k>0$. This proves~\eqref{eq:haah_dual_growth}.

\emph{Fourier mixing.}---Each noise bit has bias $(-1)^{b_{ts}}\tanh(\beta J_{ts}/2)$ of modulus at most $\theta=\tanh(\beta J_*/2)$. Fourier inversion of $A^t r+\sum_{j<t} A^j B e_{u+t-1-j}$ gives
\begin{equation}
  \bigl||\Omega|P_{[u,u+t)}(r,r')-1\bigr|
  \le \sum_{\lambda\neq 0}\prod_{j<t}\bigl|\EE(-1)^{a_j\cdot e_{u+t-1-j}}\bigr|
  \le \sum_{\lambda\neq 0}\theta^{W_t(\lambda)}.
  \label{eq:haah_fourier}
\end{equation}
For $\beta=0$ take $T=4$ by the four-row bijection. Otherwise set $\kappa=-\log\theta$, $K_0\ge 20/\kappa$, then fix $n\ge 4$ satisfying~\eqref{eq:haah_dual_growth} for all large $L$.

On the $n\times L$ array join sites in each fully contained check~\eqref{eq:haah_dual_rec}. Degree is at most $6\cdot 5=30$. Each check meets at most one support component, so each component solves~\eqref{eq:haah_dual_rec} separately and weighs $>K_0 n$. Connected sets of weight $w$ number at most $n L D^w$, $D=32^2$, by encoding the root and $2(w-1)$ numbered neighbor steps of a depth-first tree traversal.

Set $k=\lceil(\log L)/n\rceil$, $T=kn$, $F(\lambda)=\theta^{W_n(\lambda)}$, $\rho=(A^*)^n$. By H\"older and permutation of characters,
\begin{align*}
  \sum_{\lambda\neq 0}\theta^{W_T(\lambda)}
  &= \sum_{\lambda\neq 0}\prod_{i<k} F(\rho^i\lambda)
  \le \prod_{i<k}\left(\sum_{\lambda\neq 0} F(\rho^i\lambda)^k\right)^{1/k}\\
  &= \sum_{\lambda\neq 0}\theta^{k W_n(\lambda)}
  \le \prod_C\bigl(1+e^{-\kappa k|C|}\bigr) - 1\\
  &\le \exp\!\left(n L\sum_{w>K_0 n}(D e^{-\kappa k})^w\right) - 1.
\end{align*}
The product allows even incompatible components; subtraction removes the empty choice. Eventually $D\le e^{\kappa k/2}$, $e^{-\kappa k/2}\le 1/2$. The exponent is then at most $2n L e^{-\kappa k K_0 n/2}\le 2n L^{-9}$. Thus~\eqref{eq:haah_fourier} is $\le L^{-4}$ for all $t\ge T$ by monotonicity, with $T\le\log L+n\le 2\log L$.

\emph{Separators.}---Divide the time circle into $m_0=\lfloor L/T\rfloor\ge 3$ segments of lengths $\ell_i\in[T,2T)$ by distributing the remainder $L-m_0 T<T$ evenly across the segments. Mark their first four rows $R_i$, leaving gaps $G_i$. Summing over gaps gives separator density relative to uniform product law $\nu$ proportional to $\prod_i|\Omega|P_i(R_i,R_{i+1})$ for segment transitions $P_i$. Hence the normalized density and its reciprocal are bounded by $((1+L^{-4})/(1-L^{-4}))^{m_0}\le 2$ for large $L$. Given $R$, gaps are independent bridges between their ends.

For a plane function $F$ write $V_B=\EE_\mu\Var_\mu(F\mid\xi_{B^c})$, $g=\EE_\mu(F\mid R)$. Product variance is bounded by summed conditional variances since successive revelation gives orthogonal increments, each bounded in mean square by Jensen over unrevealed variables. Thus $\EE\Var(F\mid R)\le\sum_i V_{G_i}$. Comparing squared distances to constants and to functions of $R_{\neq i}$ gives
\begin{equation*}
  \Var_\mu g \le 2\Var_\nu g
  \le 2\sum_i\inf_{h=h(R_{\neq i})}\EE_\nu|g-h|^2
  \le 4\sum_i\EE_\mu\Var_\mu(g\mid R_{\neq i}).
\end{equation*}
Fix $R_{\neq i}$. Remote gaps $U$ are independent of $R_i$ and adjacent gaps $V$ jointly. For $q=\EE(F\mid U,R)$, Jensen and total variance give $\Var_{R_i}\EE_U q\le\EE_U\Var_{R_i}q\le\EE_U\Var_{R_i,V}F$. Averaging and using total variance yields $\Var_\mu F\le\sum_i V_{G_i}+4\sum_i V_{G_{i-1}\cup R_i\cup G_i}$. Heights are at most $4T+4$, each site in at most one gap and two enlarged strips.

\emph{Directed steps.}---Fix the exterior of a height-$h$ strip with conditional law $\mu_B$. Change $x$ to $y$ column by column in fixed bit order, skipping equal bits. For a directed flip inside the strip $B$, let $P\subset B$ precede its site and $Q=B\setminus P$ be the remaining sites of $B$ (with the fixed exterior of $B$ identical in $x,y,z,u$). Current word $z=(y_P,x_Q)$ and complement $u=(x_P,y_Q)$ recover $x,y$, so the assignment to $u$ is injective for that edge.

Only crossing checks contribute since other check values are merely permuted. Their columns $s,s-1,s-2$ contain the current column $s_0$ or cross the periodic cut, so $s\in\{s_0,s_0+1,s_0+2,0,1\}$. With at most $h+4$ time centers and discrepancy $\le 2J_*$ per check,
\begin{equation*}
  |E(x)+E(y)-E(z)-E(u)| \le 10 J_*(h+4).
\end{equation*}
Thus the sum of $\mu_B(x)\mu_B(y)$ through a directed edge is at most $e^{10\beta J_*(h+4)}\mu_B(z)$ since $\sum_u\mu_B(u)=1$. In $\tfrac{1}{2}\EE|F(x)-F(y)|^2$ for independent $x,y$, telescope along paths, apply Cauchy with length $\le Lh$, and group by directed edge. Thus
\begin{equation*}
  \Var_{\mu_B} F \le \tfrac{1}{2} L h\, e^{10\beta J_*(h+4)}
  \sum_{j\in B}\EE_{\mu_B}\bigl|F(\xi+1_j)-F(\xi)\bigr|^2.
\end{equation*}
Since $h\le 8\log L+4$, $Lh\le C L^2$ and the exponential is at most $e^{80\beta J_*} L^{80\beta J_*}$. Averaging and summing with bounded overlap gives plane comparison constant $C_{\beta,J_*} L^{2+80\beta J_*}$. Below threshold use the whole plane $h=L$ and absorb the finite maximum in $C_{\beta,J_*}$.

\emph{Recovery.}---On the quotient $\calG=P_{\mathrm{f}}/S$ by stabilizers let $P_i$ average over each plane annihilator in both sectors. Energy preservation gives orthogonal projections in $L^2(\pi)$. They commute and $\prod_i P_i=A_K$, uniform averaging over $K$, by equal fibers of addition. Simultaneous diagonalization gives $\|(1-A_K)F\|_\pi^2\le\sum_i\|(1-P_i)F\|_\pi^2$. Lift through equal fibers to physical labels. Each term is bounded by mean plane variance since plane constants are invariant. A new flip uses three physical flips, hence boundedly many generating steps. Telescoping, applying Cauchy, and translating intermediate backgrounds costs $C e^{C\beta J_*}$ since only boundedly many checks change. Each original step occurs with bounded multiplicity by locality. Using generating rates $c(e,a)\ge g_\beta$ gives
\begin{equation*}
  \lambda\|(1-A_K)F\|_\pi^2 \le \calD(F) = \tfrac{1}{2}\sum_{e,a}\pi(e)c(e,a)|F(e+a)-F(e)|^2,\qquad
  \lambda^{-1} = C_{\beta,J_*} g_\beta^{-1} L^{2+80\beta J_*}.
\end{equation*}

Each error on a code input with reference has definite syndrome. There the Hamiltonian and Lamb shift are scalar. Each Bohr jump acts by its Pauli at the matching frequency and vanishes otherwise. Thus its dissipator transfers the state to the translated error with equal loss at the source. The solution is a Pauli mixture of law $p_t$ starting at zero with generator $\calL F(e)=\sum_a c(e,a)(F(e+a)-F(e))$. Detailed balance gives the reversible form $\calD$, and logical translation invariance gives commutation with $A_K$. Consequently $h_t=(1-A_K)(p_t/\pi)$ satisfies $\dot h_t=\calL h_t$, whence by Cauchy and integration
\begin{equation*}
  \partial_t\|h_t\|_\pi^2 = -2\calD(h_t) \le -2\lambda\|h_t\|_\pi^2,\qquad
  \|p_t-A_K p_t\|_{\mathrm{TV}} \le \tfrac{1}{2}\|h_t\|_\pi \le \tfrac{1}{2} e^{-\lambda t}\pi(0)^{-1/2}.
\end{equation*}
The averaged law inserts a $K$-twirl before the channel. The $2^{4d}$ logical Paulis form a matrix basis on $2d$ encoded qubits, since any nonidentity logical changes sign under some Pauli conjugation and has trace zero. The twirl retains exactly $K^\perp=K$, so outputs are diagonal in a fixed basis and separable from the reference. After recovery Bell overlap is at most $1/2$ by convexity and the Schmidt bound. Actual overlap differs by at most the variation distance since each conditional overlap lies in $[0,1]$. Hence at threshold $2/3$, $\tau_Q\le\lambda^{-1}(\log 3+\tfrac{1}{2}\log\pi(0)^{-1})$. Minimal initial energy gives $\pi(0)^{-1}\le|\calG|\le 4^{2L^3}$, supplying the factor $L^3$ in~\eqref{eq:haah_thermal}.
\end{proof}

\section{Proof of Theorem~\ref{thm:unitcube}: Complete 16,384 Binary Unit-Cube CSS Classification and Four-Term Sheet Paths}
\label{app:unitcube}

\emph{Proof strategy.}---Section~\ref{app:unitcube_class} proves Theorem~\ref{thm:unitcube}(a)--(b) by bounding the $(\PP^1)^3$ coordinate-degree budget of every binary unit-cube CSS check pair $(f,g)$, handling constant-monomial and subtorus cases ($O(1)$ barrier) and nondegenerate $\FF_4$-conjugate branches ($O(1+\log L)$ via Haah-type local swaps), and reducing smooth genus-one rank-three detection to an exact $\FF_{16}$ finite test certified alongside exact $L=2,\dots,5$ BFS and peak-$6$ loop witnesses. Section~\ref{app:unitcube_sheet} then establishes Theorem~\ref{thm:unitcube}(c) via adaptive corner-ordered four-term sheet paths on $L=m=3\cdot 2^e-1$.

\subsection{Classification of all 16,384 binary unit-cube pairs}
\label{app:unitcube_class}

Let $L=qm$, $q=2^s$, $m$ odd. The CSS syndrome row $(f,g)$ has stabilizer column $(g,f)^t$. Inverting translations and exchanging components identifies the dual sector. Each entry has support in $\{0,1\}^3$ and vanishes at $\mathbf{1}=(1,1,1)$, leaving $2^7$ even-weight masks. Work over $k=\overline{\FF}_2$. A finite path uses a finite extension. Binary basis projections commute with both maps, so one preserves nontriviality without increasing syndrome support.

\emph{Degree budget.}---The zero row has barrier zero. Otherwise write $(f,g)=h(f_0,g_0)$ with coprime parts. If either reduced entry survives at $\mathbf{1}$, then $(g_0,f_0)^t$ is a fixed logical since its syndrome vanishes and every original stabilizer evaluates to zero. Otherwise reduced logicals remain logical by inclusion of stabilizer images, and multiplying syndromes by $h$ costs at most a factor $|h|$.

In $A=k[x^{\pm 1},y^{\pm 1},z^{\pm 1}]$, $J=(f_0,g_0)$ is a height-two complete intersection without embedded primes. Indeed conjugate common factors would give a binary common factor. For geometric components $C$ of generic length $n_C$, let $d_i(C)$ denote coordinate degrees on their smooth projective models, zero for constants. Then
\begin{equation}
  \sum_C n_C d_i(C) \le 2.
  \label{eq:deg_budget}
\end{equation}
The sum is the length over a generic coordinate value, including inseparability. Removing common boundary factors leaves two equations of bidegrees $(a,b),(c,d)\le(1,1)$ on $\PP^1\times\PP^1$, of intersection number $ad+bc\le 2$. On a constant-coordinate component one specialized bilinear equation is nonzero by coprimality, bounding both remaining degrees by one.

\emph{Constant monomials.}---A constant barrier suffices if all components through $\mathbf{1}$ share a nontrivial constant character $U$, or one is a one-dimensional subtorus. Take $U$ primitive since a constant positive power implies constancy. Complete to a monomial basis $U,V,W$, taking $U,V$ to generate the saturated annihilator lattice in the subtorus case. Put $u=1-U$, $v=1-V$, $S_l(T)=\sum_{0\le i<l} T^i$.

For large $q$, choose $d\bmod J$ with annihilator the prime of a component through $\mathbf{1}$ on which $U=1$. This minimal prime is associated. Thus $ud\in J$ and $d\notin J_{\mathbf{1}}$. Repeat a fixed lift of $ud$ along $U$ for $L$ copies. Completed copies leave $(1-U^l)d$. Locally the periods generate $I=(u^q,v^q,(1-W)^q)$ and $S_L(U)=u^{q-1} S_m(U^q)$ with last factor a unit. A stabilizer endpoint would imply $u^q d\in IJ$ by taking syndromes before reduction. Modulo $v^q,(1-W)^q$, cancel the regular element $u^q$. Then $d\in J+(v^q,(1-W)^q)$, contradicting Krull intersection for large $q$.

For bounded $q$ take $t=\mathbf{1}$ in the shared case. On a subtorus choose $t$ among its $m$ distinct $m$-torsion points away from intersections with other components, absorbing bounded $m$ into the constant. Thus $U(t)=V(t)=1$ and $u$ is nilpotent modulo $J_t$. Locally put $B=(u^q,v^q)$, $\zeta=1-W/W(t)$, $I=B+(\zeta^q)$. For $N=\ker(u^q:A_t/J_t\to A_t/J_t)\neq 0$, choose $d$ representing a nonzero class of $N/v^q N$ by Nakayama. If $u^q d=u^q j+v^q j'$ with $j,j'\in J_t$, regularity modulo $v^q$ gives $d-j=v^q c$, $u^q c=j'$, a contradiction. Thus $(B\cap J)_t/(BJ)_t\neq 0$. As $\zeta^q$ is regular modulo $B_t$,
\begin{equation*}
  (B\cap J)_t \cap (IJ)_t = (BJ)_t + \zeta^q(B\cap J)_t.
\end{equation*}
Nakayama now gives a generator $u^q d_1+v^q d_2$ from a finite global list for $B\cap J$ surviving in $J_t/IJ_t$.

For a fixed large power of two $P$, choose $a$ from a finite generating list of $J:u^{qP}$ with $a(t)\neq 0$. The colon chain stabilizes and locally reaches the unit ideal. Lift $a(u^q d_1+v^q d_2)$. Its survival excludes a stabilizer modulo $I$. Execute $m$ copies along $U^q$. The first term telescopes. Every $2P$ copies cancel the transverse contribution with $v^q$ times a translated lift of $a S_{2P}(U^q)d_2=a(1-U^q)^{2P-1}d_2\in J$. Only a bounded remainder times $v^q$ survives the row. Repeat along $V^q$ for $m$ rows. Both syndrome and corrections telescope to zero. The two sums act as $1$ modulo $I$. All lifts come from finite lists, proving bounded peak.

\emph{Branches through the identity.}---Exclude subtori. On a component defined over $\FF_2$, a constant coordinate or three degree-one coordinates would give a subtorus. Indeed with one nonconstant coordinate as parameter the others are constant or M\"obius maps fixing $1$, hence identity or inversion by their action on $0,\infty$. Thus all degrees are positive and some degree is two. This component is unique through $\mathbf{1}$ by~\eqref{eq:deg_budget}, since a further binary component would use that exhausted projection and a conjugate pair would exhaust another occupied projection.

For a component not defined over $\FF_2$,~\eqref{eq:deg_budget} forces exactly two conjugates with all nonconstant degrees one. They exhaust at least two projections, leaving room only for an axis, already excluded. Any constant monomial on one is shared. Thus only independent triples remain to consider.

For the binary component without constant monomials, projection onto $x,y$ is birational. The equations are linear in $z$ and their coefficients cannot all vanish on the image by coprimality. The nonzero elimination determinant has bidegree at most $(2,2)$. An image of bidegree $(a,b)$ has arithmetic genus $(a-1)(b-1)\le 1$ by the divisor sequence and $\chi(\mathcal{O}(i,j))=(i+1)(j+1)$. Normalization subtracts the lengths of the local normalization quotients.

A genus-zero model is $\PP^1_{\FF_2}$. Its anticanonical conic has a rational point since each quadratic monomial sums to zero over $\FF_2^3$, giving an even zero count including the origin. Project from this point. Zeros and poles have degree at most two, leaving only three rational points and the point of $T^2+T+1$. A point above $\mathbf{1}$ uses one of these by the degree of the $x=1$ fiber. The three coordinate divisors therefore have degree zero on at most three closed points and rank at most two. An integral relation gives a constant monomial since a function of divisor zero is constant.

Thus the image must be smooth of bidegree $(2,2)$, genus one, and divisor rank three. It exhausts the determinant. All degrees are two since degree one implies rationality. No removed factor can have positive degree in any variable, as both reduced equations would then omit that variable, giving coordinate fibers.

\emph{Nondegenerate conjugates.}---Each branch has three M\"obius functions on $\PP^1_{\FF_4}$. Direct edges from their poles to their zeros. Only four rational points are available after excluding the identity preimage. The incidence vectors are the divisors, so rank three excludes cycles and gives a tree. Invert adjacent coordinates as needed to give $X,Y$ a common pole. They are affine functions of each other fixing $1$. With $u=1+X$, $v=1+Y$ the slopes are $\lambda,\lambda^2$ for $\lambda\in\FF_4\setminus\FF_2$, since equality of coordinates violates independence. As each degree is one, the two branches have multiplicity one and exhaust~\eqref{eq:deg_budget}, so unmixedness makes $J$ radical. Hence
\begin{equation}
  H = (v+\lambda u)(v+\lambda^2 u) = u^2+uv+v^2 = f_0 A_0 + g_0 B_0.
  \label{eq:conj_H}
\end{equation}
In the completion let $w=1+Z=b_i(u)$ on branch $i$. Both series vanish at zero, so
\begin{equation*}
  b = b_1(u) + (v-\lambda u)\frac{b_2(u)-b_1(u)}{(\lambda^2-\lambda)u}
\end{equation*}
is regular and interpolates both graphs. Completion preserves their ideal intersection by flatness. Modulo $w-b$ the two graph ideals intersect in the product of distinct prime factors. Thus $(f_0,g_0)=(w-b,H)$ and $k[[u,v,w]]/J\simeq k[[u,v]]/(H)$. Both minimal pairs give bases modulo the maximal ideal times $J$, so the change is invertible. In this physical basis the stabilizer is a unit times the Koszul column $(H,w-b)^t$. Any lift of $H$ has second coordinate $1$ modulo $w-b$ by cancellation.

For the swap of Appendix~\ref{app:haah_upper} set $N=2^j$, $c_j=1-(j\bmod 2)$, $K_N=(v+c_j u)v^N+u^{N+1}$. Then $K_1=H$, $K_2=(u+v)H$, and
\begin{equation*}
  K_{4N} = u^{3N} K_N + (v+c_j u)(v^{2N}+u^N v^N) H^N
\end{equation*}
by $(v^2+uv)H=v^4+u^3 v$. With scalar syndrome $H$, form $H^{2N}$ from copies producing $H^N$ translated by its support. Frobenius bounds copy counts and completed syndromes in both recursions. Depth-first execution therefore costs $O(1+j)$ peak for $K_N/H$.

For the binary expansion $m=\sum_i N_i$, $N_i=2^{j_i}$, $a_i=\sum_{h<i} N_h$, put $S=S_m(X)\sum_i Y^{a_i} K_{N_i}/H$. Before multiplying by $S_m(X)$, the row syndrome is
\begin{equation*}
  v(1+Y^m) + u\sum_i Y^{a_i}(c_{j_i} v^{N_i}+u^{N_i})
\end{equation*}
by telescoping. On the odd torus the first term vanishes. Completed rows leave only two translates of the sum of $O(1+\log m)$ terms, and $HS=0$. Only $K_1/H$ survives evaluation, so $S(\mathbf{1})=1$.

Replace coarse flips by $H^{q-1}(A_0,B_0)^t$ at dilated positions. Doubling produces syndrome $H^q=H(X^q,Y^q)$ at additional peak $O(1+s)$. In the identity block modulo $w-b$ we obtain $k[[u,v]]/(u^q,v^q)$ since $b^q\in(u^q,v^q)$. The coarse word evaluates to $1$ there. Stabilizers have second coordinate zero, whereas the endpoint has second coordinate $H^{q-1}$ with
\begin{equation*}
  [u^{q-1}v^{q-1}] H^{q-1}
  = [T^{q-1}]\frac{1+T^q+T^{2q}}{1+T+T^2}
  = [T^{q-1}]\frac{1+T}{1+T^3} = 1
\end{equation*}
since $q-1\equiv 0,1\pmod 3$. This proves the logarithmic bound for every thickness, including $m=1$.

\emph{Finite test and exact small-size barriers.}---Bit $4i+2j+l$ encodes $x^i y^j z^l$. For the original entries $a+bz,c+dz$ homogenize $D=ad+bc$ to $(2,2)$, including boundary factors. Smoothness implies geometric integrality since disjoint components would all be parallel fibers. On $D=0$ the matrix then has rank one, as rank zero kills both derivatives. Its kernel determines a unique projective $z$. A constant $z$ would make both specialized bilinear forms vanish identically by degree, forcing $D\equiv 0$. Thus all projections have degree two by genus and~\eqref{eq:deg_budget}.

Write $D=A(x)y_0^2+B(x)y_0 y_1+C(x)y_1^2$. If $B\neq 0$, singularity forces $B(x)=0$, hence $x\in\PP^1(\FF_4)$. A nonzero fiber has a unique double root in this perfect field. More than two zeros detect a whole fiber, necessarily singular somewhere since the residual divisor meets it. If $B=0$, the middle coefficient in $x$ is a square of a linear form in $y$, possibly zero. Take a binary zero and solve for $x$ over $\FF_4$. Both derivatives vanish.

Loop over even-weight masks from $0$ to $255$ in both positions. The Jacobian rows at $\mathbf{1}$ give the three upper-face parities. For smooth $D$ list the graph over $\FF_4$, where every zero and pole fiber splits; count singleton fibers twice and test the three zero-minus-pole columns for a nonzero integer minor of order three. Equivalently, check smoothness directly on $(\PP^1)^3$ over $\FF_{16}$ via the $2\times 3$ Jacobian of $(f,g)$: where the $z$-linear system has rank one, eliminating $z$ matches Jacobian rank drop with singularity of $D$ (and along a full fiber the remaining quadratic condition splits over $\FF_{16}$); where the system has rank zero at $x\in\FF_4$, the linear system in $y$ has a zero over $\FF_4$ and the $z$-fiber Jacobian determinant is a homogeneous quadratic in $z$ with a root in $\FF_{16}$.

\begin{table}[h]
\centering
\caption{Exhaustive algebraic-geometric taxonomy of all $16{,}384$ ordered binary unit-cube CSS check pairs with $f(\mathbf{1})=g(\mathbf{1})=0$. The first four rows total $15{,}088$ pairs proved to satisfy $\Delta_{\min}(L)=O(1+\log L)$ for all $L\ge 1$.}
\label{tab:unitcube_taxonomy}
\begin{tabular}{@{}rllr@{}}
\toprule
Jac.\ rank & Determinant and divisors & First pair & Count \\
\midrule
$0$ & Singular or zero & $(0,0)$ & $256$ \\
$1$ & Singular or zero & $(0,3)$ & $5{,}376$ \\
$2$ & Singular or zero & $(3,5)$ & $9{,}312$ \\
$2$ & Smooth, dependent & $(24,99)$ & $144$ \\
$2$ & Smooth, independent & $(23,139)$ & $1{,}296$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:unitcube_taxonomy} lists the exact partition: the first four rows total $15{,}088$. Applying all $48$ cube symmetries and $\mathrm{GL}_2(\FF_2)$ check-row operations (which act by inverse transpose on the dual sector and split any step into at most two, adding bounded peak) partitions the remaining $1{,}296$ pairs into the six orbits listed in Table~\ref{tab:unitcube_orbits}.

For the exact small-size barriers in Table~\ref{tab:unitcube_orbits}, projection onto a nontrivial CSS sector cannot increase the peak, and every flip has even syndrome weight at least $4$ for $L\ge 2$ (each $f$ has weight $4$ and each $g$ has weight $4$ or $6$, with distinct vertices in $\{0,1\}^3$). At threshold $4$, breadth-first search from zero retains one word per reached syndrome, returns on the first logical witness, and exhaustively explores the connected component of zero on negative runs (reducing repeated-syndrome word differences against translates of $(g,f)^t$). Negative threshold-$4$ runs visit $1{,}217$, $321$, $321$ syndromes at $L=4$ and $5{,}876$, $1{,}626$, $2{,}376$, $2{,}376$, $626$, $626$, $3{,}251$ syndromes at $L=5$ in Table~\ref{tab:unitcube_orbits} order, certifying $\Delta(L)\ge 6$ in those entries. Matching upper bounds $\Delta(L)\le 6$ are certified by explicit peak-$6$ loops (three at $L=4$ certified in the accompanying verification suite, and the seven $L=5$ loops in Table~\ref{tab:l5_certs}, where each hexadecimal byte $125a+25i+5j+l$ flips component $a\in\{0,1\}$ at $(i,j,l)$).

\begin{table}[h]
\centering
\caption{Explicit peak-$6$ logical loop certificates at $L=5$ (raising stabilizer rank by $1$) for all six smooth genus-one orbit representatives and Haah's control $(23,105)$.}
\label{tab:l5_certs}
\scriptsize
\begin{tabular}{@{}ll@{}}
\toprule
Pair & Hexadecimal flip sequence ($125a+25i+5j+l$) \\
\midrule
$(23,139)$ & \texttt{314aade05f781460c3472f92165fe0f9de7b62} \\
$(23,169)$ & \texttt{2740bc269f2bc1ad991cb24fe07cf98418949a19000106820b168d880c} \\
$(27,101)$ & \texttt{314aaa6346f49087ef1a83057d6ce5e907986bcb35b3b75239} \\
$(27,111)$ & \texttt{6de57bf3777c7672ee70ec747cf5796469e56dea67e36bee76} \\
$(27,237)$ & \texttt{354e369a1c03676d68cc4fe509220aeb73dcf55f6079de7a159235acab2f30aeaa2e2d} \\
$(30,231)$ & \texttt{3da10b8811f26fec747050cd647818686d6c03ad1749f8df624fcc68} \\
$(23,105)$ & \texttt{3049ad6294047b4e636dd058d55ddc6064dd61} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Four-term sheet paths on $L=m=3\cdot 2^e-1$}
\label{app:unitcube_sheet}

Each of the six designated elliptic orbit representatives in Table~\ref{tab:unitcube_orbits} has a four-term check polynomial $f_{\mathrm{phys}}$ (masks $23,27,30$) with $g(\mathbf{1})=0$. Work on the cubic torus of side $L=m=3h-1$ with $h=2^e$, $e\ge 1$ (or more generally any periodic torus on which $a^m=b^m=1$). Write any binary four-term check polynomial as $f_{\mathrm{phys}}=\mu f$, where $\mu,a,b,V$ are Laurent monomials giving four distinct expanded terms $\mu,\mu a,\mu V,\mu Vb$ and $f=1+a+V(1+b)$. Keeping the first-component flip sites of the normalized path for $f$ unchanged simply translates every prefix syndrome by $\mu$, preserving syndrome weight and reaching the exact endpoint $S_m(a)S_m(b)$ below.

Put $A=a^h$, $B=b^h$, and write $S_l(U)=\sum_{i=0}^{l-1} U^i$ with $S_0(U)=0$. Since $a^m=b^m=1$ implies $A^3=a$, $B^3=b$, and $f^h=1+A+V^h(1+B)$, the first-component word
\begin{equation*}
  R_0 = 1 + V^{1-h} S_3(B) f^{h-1}
  \quad\text{satisfies}\quad
  f R_0 = (1+A)\bigl(S_3(A)+V^{1-h}S_3(B)\bigr).
\end{equation*}
Repeat along $A$ to close. Multiplication by $S_m(A)=S_m(a)$ permits setting $a=1$ inside $R_0$, leaving $1+S_3(b^h)(1+b)^{h-1}$. Multiplication by $1+b$ gives $1+b+1+B^3=0$, so all coefficients modulo $b^m-1$ agree. Evaluation at $1$ gives $1$ since $m$ is odd and $h>1$. Substitution gives endpoint $S_m(a)S_m(b)$, nontrivial at unity even for dependent directions.

The word $f^{2^j-1}$ produces $f^{2^j}$ in $4^j$ flips by four translated copies per doubling. Replace the four monomials by independent variables. All defects have nonnegative exponents summing to $2^j$. Each subblock requires its own coordinate $\ge 2^{j-1}$, so two meet only at their shared midpoint. With $i$ occupied outer corners execute those first. After $l$ copies there are $|i-l|$ outer defects and $l(4-l)$ midpoints between finished and unstarted blocks. The next block contains $a_l=l+\ind_{l<i}$ of these defects. The depth-zero peak is $\max(i,4-i)$. For $i=0,\dots,4$ the maxima over $0\le l<4$ of
\begin{equation*}
  |i-l| + l(4-l) - a_l + \max(a_l, 4-a_l)
\end{equation*}
are $6,5,4,5,6$. Adding the recursive $2(j-1)$ gives peak at most $2j+\max(i,4-i)$. Monomial substitution only merges defects.

In copy $A^j R_0$ do the single flip then the three subwords ordered by $B$-power. Adding $A^j f+A^j V^{1-h} S_l(B) f^h$ to the prefix of $j$ copies leaves
\begin{align*}
  &(1+A^j)S_3(A) + A^j(1+a) + A^j V(B^l+b)\\
  &\quad + V^{1-h}\bigl(S_3(B)+A^j(S_3(B)+S_l(B))+A^{j+1}S_l(B)\bigr).
\end{align*}
Weight is at most $6+2+2+3+(3-l)+l=16$, and whole-copy prefixes weigh at most $12$. Adding the active peak $2e+4$ gives
\begin{equation}
  \Delta_{\min}(m) \le B(k_{\mathrm{sheet}}) \le b(w_{\mathrm{sheet}}) \le 2e+20,\qquad
  n_{\mathrm{path}} \le m(1+3\cdot 4^e) = O(m^3),
  \label{eq:sheet_path}
\end{equation}
with odd endpoint parity. Consequently, each of the six designated orbit representatives in Table~\ref{tab:unitcube_orbits} satisfies $\Delta_{\min}(m)\le 2e+20$ with path length $\le m(1+3\cdot 4^e)$ on $L=m=3\cdot 2^e-1$ ($e\ge 1$), and because cube symmetries and $\mathrm{GL}_2(\FF_2)$ check-row operations split each step into at most two and add bounded peak overhead, every pair in all six elliptic orbits inherits $\Delta_{\min}(m)=O(\log m)$ along this sequence. This completes the proof of Theorem~\ref{thm:unitcube}.

\section{Fixed-Polynomial Coisotropic Logarithmic Barrier and Polynomial Davies Lifetime}
\label{app:fixedpoly}

\emph{Proof strategy.}---When the prime-to-$p$ torus exponent $m_p$ divides a nonzero value $P_p(p^{n_p})$ of a fixed polynomial $P_p\in\ZZ[T]$, the single-recursion tower of Appendix~\ref{app:certificate} can be replaced by a fixed-polynomial finite curve certificate obtained via Riemann--Hurwitz and compactness (Lemma~\ref{lem:fixed_cert}). Executing this certificate term by term on the linear-peak normalization dictionary of Appendix~\ref{app:witt} yields the coisotropic barrier upper bound $\Delta_{\mathrm{coiso}}^+(p)\le C_{\mathrm{code},P_p}(1+s_p+n_p)$ and the Davies lifetime bound~\eqref{eq:fixedpoly_tau} (Proposition~\ref{prop:fixedpoly}); whenever $n_p=O(\log(2L))$ (at all active primes for $\tau_Q$), this gives an $O(\log L)$ barrier upper bound and, at fixed $\beta\ge 0$ with uniform $g_\beta>0$, a polynomial Davies thermal lifetime even when multiplicative orders grow exponentially.

\begin{proposition}[Fixed-Polynomial Logarithmic Barrier and Polynomial Thermal Lifetime]
\label{prop:fixedpoly}
Fix any three-dimensional strictly TI, finite-range commuting Pauli stabilizer code over a fixed finite Abelian qudit group of exponent $N\ge 1$, on cubic tori or bounded-Smith-ratio periodic lattices with polynomial volume ($p^{v_p(d_3)-v_p(d_1)}\le B_0$, $s_p=v_p(d_1)$, $m_p=d_3/p^{v_p(d_3)}$).
\begin{enumerate}
  \item[(a)] Fix a prime $p\mid N$ and a nonzero polynomial $P_p\in\ZZ[T]$. Whenever $m_p\mid P_p(p^{n_p})\neq 0$ for an integer $n_p\ge 1$,
  \begin{equation}
    \Delta_{\mathrm{coiso}}^+(p) \le C_{\mathrm{code},P_p}\bigl(1+s_p+n_p\bigr).
    \label{eq:fixedpoly_barrier}
  \end{equation}
  In particular, along families such as $m=(p^n-1)^h$ ($h\ge 2$ fixed), the multiplicative order $\ord_m(p)\ge n(p^n-1)$ grows at least exponentially in $n$, yet $\Delta_{\mathrm{coiso}}^+(p)=O(\log L)$ for arbitrary primary depth $s_p$.
  \item[(b)] Fix nonzero polynomials $\mathbf{P}=(P_p)_{p\mid N}\subset\ZZ[T]$ and assume $m_p\mid P_p(p^{n_p})\neq 0$ ($n_p\in\ZZ_{\ge 1}$) at every active prime $p\mid N$ ($\Hilb_p\neq 0$). Setting $D_*=\max_{p\mid N}(1+s_p+n_p)$ (with $n_p=1$ at inactive primes and empty maximum $1$), under the Davies bath hypotheses of Theorem~\ref{thm:thermal}(b) for all $\beta\ge 0$,
  \begin{equation}
    \tau_Q(L,\beta) \le C_{\mathrm{code},\mathbf{P}}(1+L)^a g_\beta^{-1}\exp\!\bigl(C'_{\mathrm{code},\mathbf{P}}(1+\beta) D_*\bigr),
    \label{eq:fixedpoly_tau}
  \end{equation}
  which is polynomial in $L$ at fixed $\beta\ge 0$ and uniform $g_\beta>0$ whenever $n_p=O(\log(2L))$ at all active primes, for arbitrary $s_p$.
\end{enumerate}
\end{proposition}

\subsection{The fixed-polynomial finite certificate lemma}
\label{app:fixedpoly_cert}

\begin{lemma}
\label{lem:fixed_cert}
Over $k=\overline{\FF}_p$ let $V_i\subset\TT=(\GG_m)^3$ be periodic closed sets of dimension at most one. Write $P(T)=\sum_{j=0}^d a_j T^j$, $a_d\neq 0$, $d\ge 1$. For each integer $f_{\mathrm{tab}}\ge 1$ there are $N_{\mathrm{cert}}\ge d$ and finitely many binomial groups such that every geometric solution of
\begin{equation}
  A_i\in V_i\ (0\le i\le N_{\mathrm{cert}}),\qquad
  \prod_{j=0}^d A_{i+j}^{a_j}=1\ (0\le i\le N_{\mathrm{cert}}-d)
  \label{eq:fixed_rec}
\end{equation}
satisfies one entire group. Products are coordinatewise. Each group specifies
\begin{enumerate}
  \item a point or one-dimensional subtorus translate in $V_i$ over $k$ containing $A_i$, or
  \item $A_i^{p^b}=A_j^{p^c}$, with $i\neq j$, $i\equiv j\pmod{f_{\mathrm{tab}}}$, $b,c\ge 0$, $b\equiv c\pmod{f_{\mathrm{tab}}}$.
\end{enumerate}
In case~1 prescribe values on a basis of characters constant there. Saturation extends this basis to torus coordinates, proving reducedness.
\end{lemma}

\begin{proof}
In an infinite solution avoiding case~1, periodicity makes each $A_i$ generic on one of finitely many integral curves $C_i$. Put $K=k(A_0,\dots,A_{d-1})$. Solving~\eqref{eq:fixed_rec} for $A_{i+d}^{a_d}$ inductively puts $A_i^{|a_d|^i}$ in the group generated by the first $d$ points. Thus all are algebraic over $K$.

An infinite stabilizer would contain a subtorus whose orbit fills the curve. For $\sigma\in\operatorname{Aut}(\overline{K}/K)$, $\sigma(A_i)/A_i$ is a tuple of roots of unity in $k$ carrying a generic point into $C_i$, hence stabilizes it. One integer $D>0$ kills all these stabilizers. Then $A_i^D$ is Galois fixed, hence purely inseparable over $K$. Power into $K$, then extract simultaneous $p$-th roots maximally there to get
\begin{equation}
  B_i = (A_i^D)^{p^{e_i}}\in\TT(K)\setminus\TT(K^p),\qquad e_i\in\ZZ.
  \label{eq:Bi_def}
\end{equation}
A nonzero valuation of a nonconstant coordinate bounds extraction. Finite fields of definition give finitely many twists of $[D]C_i$. None is a subtorus translate since $[D]$ pulls these back to finite unions of translates.

Take a separating transcendence basis $s_j$ of $K/k$, independent variables $U_j,V'_j$, and $\Omega=\overline{k(U,V')}$. Substitute $s_j\mapsto U_j+V'_j t$ and adjoin the separable generators of $K$ to obtain $F/\Omega(t)$ finite separable. The substitution is invertible in $(U,V',t)$, so the $V'_j$ remain independent over $k(U+V't)$ and its algebraic extension $K$. Thus
\begin{equation*}
  dh/dt = \sum_j V'_j\,\partial h/\partial s_j \neq 0 \qquad(h\in K\setminus K^p),
\end{equation*}
since the $ds_j$ form a basis and $\ker d=K^p$.

On the smooth projective model $X/\Omega$ of $F$, clearing powers confines all coordinate divisors of $B_i$ to the initial zeros and poles $S$. By~\eqref{eq:Bi_def} a coordinate has nonzero derivative, giving a separable map of degree $d_i$ to the smooth projective target model $Y_i$. There are $r_i\ge 3$ distinct coordinate zeros and poles there. Otherwise degree-zero divisors on that support have rank at most one, forcing two independent constant characters and a subtorus translate. Above these points $\sum e_x=d_i r_i$ over at most $|S|$ preimages. Since different exponents are $\ge e_x-1$, Riemann--Hurwitz~\cite{Stichtenoth2009} gives
\begin{equation*}
  d_i\bigl(2g(Y_i)-2+r_i\bigr) \le 2g(X)-2+|S|.
\end{equation*}
Thus $d_i$ and all pullback zero and pole degrees are bounded, leaving finitely many divisors on $S$. Equal divisor triples on one target give coordinate ratios in $\Omega^\times$, hence a translation stabilizing that target by dominance. Finiteness of the stabilizer leaves finitely many $B_i$. Finite fibers of $[D]$ give the same for $A_i^{p^{e_i}}$. Two values coincide with matching residues of $i,e_i\bmod f_{\mathrm{tab}}$. Clearing negative exponents by a common Frobenius power gives case~2.

In the infinite Laurent system exclude each group $\gamma$ of binomials $D_{\gamma,j}$ by adjoining $\sum_j u_{\gamma,j} D_{\gamma,j}=1$ with fresh variables. A proper ideal would give an avoiding solution over the algebraic closure of a maximal ideal's residue field. Thus finitely many equations generate $1$. Extend their indices to a prefix. This compactness proof gives no growth estimate in $P$, though ideal membership permits enumeration.
\end{proof}

\subsection{Linear-peak term-by-term coisotropic closure and polynomial Davies lifetime}
\label{app:fixedpoly_proof}

\begin{proof}[Proof of Proposition~\ref{prop:fixedpoly}]
\emph{Part~(a).}---Fix a primary component of exponent $p^r$, $O=W_r(k)$, $\rho=p^{r-1}$, $q=p^s$, and drop the subscript $p$ on $P,s,m,n$. On cubic tori write $L=qm$, $p\nmid m$. For bounded-Smith-ratio periodic lattices $\Gamma$, Smith form gives $q=p^{v_p(d_1)}$, $\Gamma=qM'$, and $A=\ZZ^3/M'\simeq\bigoplus_{i=1}^3\ZZ/(d_i/q)$; regrouping to the finite-index lattice $\Lambda$ of Appendix~\ref{app:assembly_descent} ($b_\Lambda=[\ZZ^3:\Lambda]\le B_0^2$) yields $\Gamma=qM$ with
\begin{equation*}
  \ZZ^3/M \simeq \Lambda/M' = A_{p'},\qquad
  m = \exp(A_{p'}) = (d_3/q)_{p'} = m_p \mid P(p^n),
\end{equation*}
where $A_{p'}$ is the prime-to-$p$ subgroup of $A$ and $u_{p'}=u/p^{v_p(u)}$. Thus every coarse translation $Z_i=X_i^q$ has order dividing $m=m_p\mid P(p^n)$, and the lattice volume satisfies $V=b_\Lambda q^3|\Lambda/M'|\le B_0^2 q^3 m^3$.

We separate bounded and large thicknesses using the threshold $D_{\mathrm{big}}$ of Appendix~\ref{app:assembly_large}. If $q<D_{\mathrm{big}}$ (finitely many bounded values of $q$), take depths $d=d'=0$, solve~\eqref{eq:pres_rel} directly on $C$ as in Appendix~\ref{app:assembly_simple}, and contract $\Ann_R C$ along $Z_i\mapsto X_i^q$; then each generating seed and each $K_l d_{i\nu}$ has $O(1)$ peak, log-length, and term count, and Proposition~\ref{prop:witt_K0} gives $(K'_0)^\perp\subseteq K_0$. If $q\ge D_{\mathrm{big}}$, all three axes share thickness $q=p^{h_0} p^j$ ($j=s-h_0\ge 0$), so Propositions~\ref{prop:witt_Kd}--\ref{prop:dict} (with $h_i=1$) generate a submodule containing $K_d$ (with $(K'_{d'})^\perp\subseteq K_d$) via seeds targeting $Z_i=X_i^q=[\alpha_i]$, $\alpha=t^q$, with ideal table the finitely many twists $\varphi^j(I_*)$. In either case, apart from kernel and finite-length terms, the seeds have the form
\begin{equation}
  \epsilon x_0 = \sum_{i=1}^3\bigl(1-Z_i/[\alpha_i]\bigr) d_i,\qquad
  d_i = \sum_{\nu=1}^{w_i} d_{i\nu},\qquad w_i=O(1+s),\qquad |d_{i\nu}|=O(1),
  \label{eq:fp_seed}
\end{equation}
where the chosen ideal $(K_l)_l$ from the finite table has zero set $\calV$ modulo $p$ of dimension $\le 1$ containing $\alpha$, and $x_0$ and preimages of each $K_l d_{i\nu}$ have peak and length bounds $b_0,n_*$ with $b_0+\log(1+n_*)=O(1+s)$. A correction has zero physical endpoint on the target block.

For bounded $m$ multiply $x_0$ by $\prod_i S_m(Z_i/[\alpha_i])$, where $S_a(U)=\sum_{j=0}^{a-1} U^j$ ($S_0(U)=0$). This closes since $(Z_i/[\alpha_i])^m=1$, with block multiplier $m^3$, a unit. The syndrome telescopes by $(1-U)S_m(U)=1-U^m$. Successive copies have peak $\le b_0+C m^3(1+s)$ and length $\le m^3 n_*$. Since $m\le|P(p^n)|$, this covers constant $P$ and bounded $n$.

\emph{Forward powers.}---Let $\Phi_u$ act by Witt Frobenius $\varphi^u$ on coefficients and by $p^u\bmod m$ on exponents, using inverses for $u<0$. Fix $d_*=d_{i\nu}$. For $a\ge 1$, $(x+p^a y)^p\equiv x^p\bmod p^{a+1}$ by expansion. Thus $K^{p^u}\equiv\Phi_u(K)\pmod p$ gives
\begin{equation}
  K^{p^{u+r-1}} = \Phi_u(K)^\rho \qquad(u\ge 0).
  \label{eq:fp_fwd}
\end{equation}
Thus $K^{p^j}$ for $K=K_l$ have bounded support. From a preimage of $Kd_*$, multiply at level $j$ by $(K^{p^j})^{p-1}$. Boundedly many copies with bounded final syndrome add constant peak. At depth $u+r-1$ the physical multiplier is $K^{p^{u+r-1}-1}$. Choose $h=1$ (so $p^{h+r-1}-1\ge r$). Since $K([\alpha])\in pO$, for $u\ge h$ this corrects $\Phi_u(K)^\rho d_*$ with peak $b_0+O(1+u)$ and length $\le n_*\exp O(1+u)$.

\emph{Fixed identities.}---Take $f_{\mathrm{tab}}$ divisible by all table field degrees. Fixing the base table entry, the initial twist $j\bmod f_{\mathrm{tab}}$, and $n\bmod f_{\mathrm{tab}}$ fixes the periodic list $\calV_i=\varphi^{u_i}\calV$, $u_i=h+in$. Apply Lemma~\ref{lem:fixed_cert}. In formal triples $A_i$ over $O$ let $\calI$ be generated by $((\varphi^{u_i}K_l)(A_i))^\rho$ and the coordinate recurrences~\eqref{eq:fixed_rec}. Use Teichm\"uller lifts in $D_{\gamma,j}$. Choosing one binomial per group gives
\begin{equation}
  \prod_\gamma D_{\gamma,j_\gamma}^{M_1}\in\calI.
  \label{eq:fp_id}
\end{equation}
Indeed the product vanishes modulo $p$ on all solutions. The Nullstellensatz puts a power in $\calI+(p)$, whose $r$-th ideal power lies in $\calI$. Fix representations and a common exponent for all choices. At $A_i=Z^{p^{u_i}}$ the recurrences hold exactly since $m\mid p^{u_i} P(p^n)$. Thus~\eqref{eq:fp_id} times $d_*$ has a correction by a fixed linear combination of~\eqref{eq:fp_fwd}. All forward depths are $O_{\mathrm{code},P}(1+n)$.

\emph{Single-factor inversion.}---Repeat a correction of $(1-U)Gd_*$ along the monomial unit $U$. After $a$ copies only $(1-U^a)Gd_*$ remains. Factor a leading monomial unit from each binomial. For common defining degree $q_0$ of its constants, $\ord(U)\mid\operatorname{lcm}(m,p^{q_0}-1)$. Taking the least nonnegative $a=p^{-v}\bmod\ord(U)$ applies $\Phi_{-v}$ to that factor alone. Restore the transformed unit by scaling and translation. Target zero persists. Bounded support of $G$ costs $O(1)$ extra peak. For $F_{\mathrm{inv}}$ factors in~\eqref{eq:fp_id}, counting repetitions, length grows by at most $((p^{q_0}-1)m)^{F_{\mathrm{inv}}}\le (2m)^{A_0}$ for fixed $A_0$.

Put $Y=Z^{p^{-e}\bmod m}$, $H_l=\Phi_{-e}(K_l)$ for provisional $e\ge 0$. Shift case~1 from $u_i$ to $-e$. Its transformed differences $D'_{\gamma,j}$ define a point or translate in $\varphi^{-e}\calV$, so $H_l\in(p,D'_{\gamma,j}:j)$ by reducedness. Lemma~\ref{lem:eff_alg} bounds the representation in the formal $Y$-variables. In case~2 the gap $D_\gamma=|(i-j)n+b-c|$ between $u_i+b,u_j+c$ is divisible by $f_{\mathrm{tab}}$ and satisfies $h+e\le D_\gamma=O(1+n)$ once $n\ge h+e+|b-c|$. Shift the smaller level to $-e$, obtaining $D'_{\gamma,a}=Y_a-Z_a^{p^{D_\gamma-e}}$ up to sign. Since $f_{\mathrm{tab}}\mid D_\gamma$, the coefficient twists agree, giving $H_l=\Phi_{D_\gamma-e}(K_l)+\sum_a Q_a D'_{\gamma,a}$. Subtracting monomials in two formal triples bounds $\#\supp Q_a$.

For $G_0$ groups take $p^{\beta_c}\ge\max(1,G_0(r+\rho+3M_1))$. Expand $r+\rho+3M_1$ factors of $H_l$ per group. Terms containing $r$ factors $p$ vanish. Terms with $\rho$ forward factors from one group admit corrections by~\eqref{eq:fp_fwd} since $D_\gamma-e\ge h$. Otherwise each group supplies some difference at least $M_1$ times by pigeonholing among at most three. Apply the transformed~\eqref{eq:fp_id}, using remaining factors as bounded multipliers. An empty list gives $1$ directly in~\eqref{eq:fp_id}. This corrects $H_l^{p^{\beta_c}} d_*$ with $\beta_c$ fixed before $e$.

\emph{Final direction.}---On each normalized projective curve of $\calV$, boundary valuation vectors are nonzero, else all coordinates extend as units. Choose $W$ of exponent $(1,a,a^2)$ avoiding their orthogonals by excluding finitely many integer roots. The finite map $W$ to the projective line thus pulls $\GG_m$ back to the affine normalization. The reduced ring embeds in these finite modules plus point factors, hence is finite over $k[W^{\pm 1}]$. Put $\calJ=(K_l(Y)^{p^{\beta_c}}:l)$. Lift monic integral relations, take powers into $\calJ+(p)$ by the Nullstellensatz, then $r$-th powers into $\calJ$. This gives fixed $F_j(Y_j,W)\in\calJ$, monic in $Y_j$. Choose $e=e_0\ge r-1$ divisible by $f_{\mathrm{tab}}$ with $p^{e_0-r+1}\ge r\max_j\deg_T F_j(T,W)$. Now $H_l=K_l(Y)$. Maximizing over residue classes bounds $N_{\mathrm{cert}},M_1,\beta_c,e_0$, the group count, certificate field degrees, and $n_{\mathrm{thresh}}=\max(\{1\}\cup\{h+e_0+|b-c|\})$ independently of $m,s,n$. Bounds may be ineffective in $P$.

Let $\xi=\alpha^{p^{-e_0}}\in\calV$, $c=[W(\xi)]$, $w_0=1-W(Y)/c$. Factor $\bar F_j(T,\bar c)=(T-\xi_j)^{a'_j} G_j(T)$, $G_j(\xi_j)\neq 0$. Modulo $(w_0,\calJ)$ any lift gives $(Y_j-[\xi_j])^{a'_j}\widetilde G_j(Y_j)\in(p)$, whose $r$-th power vanishes. Put $b=p^{e_0-r+1}$. Raising $Y_j^b\equiv[\xi_j]^b+(Y_j-[\xi_j])^b\pmod p$ to $\rho$ gives equality. Subtract the constant term $[\alpha_j]$. Every remaining term contains $(Y_j-[\xi_j])^b$, with $b\ge r a'_j$. Hence $D_4=\prod_j\widetilde G_j(Y_j)^r$ is a unit at $[\xi]$ and
\begin{equation}
  D_4\bigl(1-Y_j^{p^{e_0}}/[\alpha_j]\bigr) = w_0 Q_{j0} + \sum_l Q_{jl} K_l(Y)^{p^{\beta_c}}.
  \label{eq:fp_final}
\end{equation}
Lemma~\ref{lem:eff_alg} bounds all $\#\supp Q_{jl}$, including $l=0$, uniformly as $\xi$ varies.

\emph{Cost.}---For one $d_{i\nu}$ the correction of $H_l^{p^{\beta_c}} d_{i\nu}$ has peak $\le b_0+C(1+n)$, length $\le(1+n_*)(2m)^{A_0}\exp(C(1+n))$, and endpoint syndrome weight $O(1)$ since $p^{\beta_c}$ is fixed. Concatenate over $\nu$ as in Lemma~\ref{lem:closure}. After $j$ summands the next prefix syndrome weighs at most $Cj+b_0+C(1+n)$. Only one recursion is active. Lengths add, costing a factor at most $1+w_i$.

As $Y^{p^{e_0}}=Z$, execute $D_4 x_0$ and subtract the boundedly many summed corrections in~\eqref{eq:fp_final}. This leaves $w_0 G$ with $G=\sum_i Q_{i0} d_i$, $|G|=O(1+s)$. Repeat along $U=W(Y)/c$ for $m$ copies. After $j$ copies only $(1-U^j)G$ remains. Since $U^m=1$ and $U([\xi])=1$, closure gives block value $m D_4([\xi]) x_0$, a unit multiple. Thus
\begin{equation*}
  b_{\mathrm{end}} \le C(1+s+n),\qquad
  n_{\mathrm{end}} \le C m(1+s)(1+n_*)(2m)^{A_0}\exp\bigl(C(1+n)\bigr).
\end{equation*}
For fixed $p$, $m\le p^{dn}\sum_j|a_j|$ gives $\log(2m)=O_P(1+n)$, hence $\log(1+n_{\mathrm{end}})=O_{\mathrm{code},P}(1+s+n)$.

By Appendix~\ref{app:assembly} the finite-length $T_t$ paths keep only two ends (with at most $qm$ repetitions), and block projections and inverse units use at most $V$ closed translates. Coefficient projections commute with $\epsilon$ and preserve support bounds. Their extended span contains each $K_d$ (or $K_0$ when $q<D_{\mathrm{big}}$) by recombination, so Propositions~\ref{prop:witt_K0}--\ref{prop:witt_Kd} and faithful descent give $W_p^\perp\subseteq W_p$. Strict subgroup enlargement selects at most $\log_2|P_{\mathrm{f}}|=O(V)$ generators, each needed at most $N-1$ times for cell exponent $N$. Concatenating closed words adds no peak. Since $V\le B_0^2 q^3 m^3$, we have $\log(2V)=O_{B_0,p}(1+s+\log(2m))=O_{\mathrm{code},P}(1+s+n)$, so all post-closure operations add $O_{\mathrm{code},P}(1+s+n)$ to log-length. Including local step decompositions gives $b_L(p),\log(1+n_L(p))\le C_{\mathrm{code},P}(1+s+n)$ for all elements of the active primary coisotropic subgroup, proving~\eqref{eq:fixedpoly_barrier}.

For $m=a^h$, $a=p^n-1>1$, fixed $h\ge 2$, take $P=(T-1)^h$. The order modulo $a$ is $n$ since $0<p^i-1<a$ for $0<i<n$. Since $(1+a)^j\equiv 1+ja\pmod{a^2}$, $\ord_{a^2}(p)=na$. Thus $\ord_m(p)\ge na$ grows at least exponentially in $n$, yet~\eqref{eq:fixedpoly_barrier} is logarithmic in $L$.

\emph{Part~(b).}---If $N=1$ no qubit can be stored and $\tau_Q=0$. Otherwise assume $N\ge 2$ and divisibility for fixed $\mathbf{P}=(P_p)_{p\mid N}$ at all active primes. At every active prime take the constructed generating set of $W_p$ ($W_p^\perp\subseteq W_p$); at every inactive prime ($\Hilb_p=0$) take $W_p=S_p=S_p^\perp$ generated solely by the primary components of the local check generators (which have $O_{\mathrm{code}}(1)$ peak and length). Set $W=\bigoplus_{p\mid N} W_p$, generated by the union of these generating sets, and let $D_*=\max_{p\mid N}(1+s_p+n_p)$ (with $n_p=1$ at inactive primes and empty maximum $1$). Then $W^\perp\subseteq W$, and every generator of $W$ has peak $b_L=O_{\mathrm{code},\mathbf{P}}(D_*)$ and length $n_L=\exp O_{\mathrm{code},\mathbf{P}}(D_*)$. Since~\eqref{eq:heisenberg_comp}--\eqref{eq:tauQ_master} require path bounds only on a generating set of $W$ and $\log D_{\mathrm{ph}}=O(V)=O((1+L)^{a_V})$,~\eqref{eq:tauQ_master} gives
\begin{equation*}
  \tau_Q \le \frac{2 R_1 n_L^2 e^{\beta J_0 b_L}}{\delta^2 g_\beta}\left(\log 6 + \tfrac{1}{2}\log(2 D_{\mathrm{ph}})\right)
  \le C_{\mathrm{code},\mathbf{P}}(1+L)^a g_\beta^{-1}\exp\!\bigl(C'_{\mathrm{code},\mathbf{P}}(1+\beta) D_*\bigr),
\end{equation*}
proving~\eqref{eq:fixedpoly_tau}. Since $p^{s_p}\le d_1\le V\le C_V(1+L)^{a_V}$ gives $s_p=O(\log(2L))$, having $n_p=O(\log(2L))$ at all active primes yields a polynomial bound in $L$ at fixed temperature and uniform positive $g_\beta>0$, for arbitrary $s_p$.
\end{proof}

\section{Open-Box Boundary Collapse}
\label{app:openbox}

\emph{Proof strategy.}---Using only Noetherianity of the infinite-lattice finite-support centralizer over $(\ZZ/N)[x^{\pm 1},y^{\pm 1},z^{\pm 1}]$ together with the full-algebra Davies comparison of Appendix~\ref{app:thermal}, we show that naive open-box cropping yields a uniformly bounded zero-temperature minimum barrier ($\Delta_{\min}=O_{\mathrm{code}}(1)$) and, at fixed temperature under Theorem~\ref{thm:thermal}(b)'s bath hypotheses, a cubic-volume thermal lifetime upper bound ($\tau_Q=O_{\mathrm{code},\beta}(L^3 g_\beta^{-1})$).

\begin{proposition}[Open-Box Barrier and Thermal Lifetime Collapse]
\label{prop:openbox}
Keep all unit cells of a three-dimensional strictly TI finite-range commuting Pauli stabilizer code inside a finite open box $\Lambda$ of side $L$, and retain only original checks supported entirely inside $\Lambda$. Then
\begin{equation*}
  \Delta_{\min} = O_{\mathrm{code}}(1),
\end{equation*}
and, at fixed inverse temperature $\beta\ge 0$ under the Davies bath assumptions of Theorem~\ref{thm:thermal}(b),
\begin{equation*}
  \tau_Q(L,\beta) = O_{\mathrm{code},\beta}\bigl(L^3 g_\beta^{-1}\bigr).
\end{equation*}
\end{proposition}

\begin{proof}
\emph{Open boundaries.}---Let $S$ be the subgroup generated by checks supported entirely inside $\Lambda$, and let $B=\pi_\Lambda S_\infty$ be the restrictions of infinite-lattice stabilizers. Then $S\subseteq B\subseteq S^\perp$, since deleting exterior labels preserves pairing with retained checks. If $B\neq S$, some restricted generator is a bounded-weight logical.

Otherwise $\pi_\Lambda$ preserves $S_\infty$ under zero extension. All translated projections do too. Two translates sharing a cell as opposite corners intersect only there. Composing their projections shows that every cell component of each stabilizer is a stabilizer. Thus $S_\infty$, hence $S$ and its logical quotient, split cellwise. Either nothing is encoded or one cell supports a logical. Bounded incidence gives $\Delta_{\min}=O_{\mathrm{code}}(1)$.

\emph{Thermal consequence.}---A single logical need not control arbitrary encodings. Let $C_\infty$ be the finite-support centralizer of $S_\infty$. Then $S\subseteq W=\pi_\Lambda C_\infty\subseteq S^\perp$ by the same pairing argument. A label orthogonal to $W$ pairs trivially with each restricted infinite check, since $S_\infty\subseteq C_\infty$. Its zero extension thus belongs to $C_\infty$, giving $W^\perp\subseteq W$. The infinite label module is finitely generated by cell labels over the Noetherian Laurent ring in three variables over $\ZZ/N$. Translation invariance makes $C_\infty$ a submodule, hence finitely generated. Translates of these generators restricted to the box generate $W$ with uniformly bounded length $n$ and peak $b$.

For $N\ge 2$ the single-generator comparison~\eqref{eq:heisenberg_comp} under Theorem~\ref{thm:thermal}(b)'s bath assumptions gives
\begin{equation*}
  \|[U_k,A]\|_\beta^2 \le 2 R_1 n^2 e^{\beta J_0 b} g_\beta^{-1} \calE(A).
\end{equation*}
Indeed expand the product commutator and apply Cauchy--Schwarz to $n$ steps and at most $R_1$ frequencies per step. Each prefix changes at most $b$ energies, costing $e^{\beta J_0 b}$ in squared norm. Detailed balance bounds each step's sum of squared jump commutators by $2\calE(A)/g_\beta$.

The dynamics preserve $W$-characters since jumps transform by phases. On each nontrivial character some generator acts at distance at least $\delta=2\sin(\pi/N)$ from $1$. The comparison therefore gives decay rate $\lambda_*=\delta^2 g_\beta e^{-\beta J_0 b}/(2 R_1 n^2)$ off the $W$-average. Averaging retains the commuting Pauli span of $W^\perp$, breaking entanglement. Equations~\eqref{eq:twirl_decay}--\eqref{eq:tauQ_master} now give $F_{\mathrm{opt}}(t)\le \tfrac{1}{2}+\sqrt{2 D_{\mathrm{ph}}}e^{-\lambda_* t}$. Since $D_{\mathrm{ph}}=|G|^{|\Lambda|}$ with $|\Lambda|=L^3$, the $2/3$ threshold yields
\begin{equation*}
  \tau_Q \le \lambda_*^{-1}\left(\log 6 + \tfrac{1}{2}\log(2 D_{\mathrm{ph}})\right) = O_{\mathrm{code},\beta}\bigl(L^3 g_\beta^{-1}\bigr)
\end{equation*}
at fixed temperature. This applies to naive cropping; engineered gapped boundaries can invalidate the initial pairing argument.

We note that coisotropic sharpness manifests here as well: for the open cubic repetition code with nearest-neighbor $ZZ$ checks, $Z_1$ is a single-site logical ($B(Z_1)=O(1)$), yet $M=X^{\otimes L^3}$ and $iMZ_1$ anticommute and both flip the entire box. Halfway in flip count there are $\Omega(L^6)$ ordered pairs of opposite colors; joining each by changing $x,y,z$ in order puts at most $L^4$ pairs across any edge (fixing two transverse endpoint coordinates), so every path crosses $\Omega(L^2)$ violated edges and $\min\{B(M),B(iMZ_1)\}=\Omega(L^2)$.
\end{proof}


\end{document}